\documentclass[a4paper,reqno,10pt]{amsart}

\usepackage{a4wide}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz-cd}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=Maroon,citecolor=RoyalBlue,urlcolor=RoyalBlue]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcounter{maintheorem}

\newtheorem{mtheorem}[maintheorem]{Theorem}
\newtheorem{mcorollary}[maintheorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{setting}[theorem]{Setting}
\newtheorem{example}[theorem]{Example}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\MM}{\mathbb{M}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\infl}{\operatorname{infl}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\add}{\operatorname{add}}
\newcommand{\coker}{\operatorname{coker}}

\newcommand{\cone}{\operatorname{cone}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\uEnd}{\underline{\operatorname{End}}}
\newcommand{\RHom}{\mathbf{R}\!\operatorname{Hom}}
\newcommand{\REnd}{\mathbf{R}\!\operatorname{End}}
\newcommand{\lotimes}{\otimes^{\mathbf{L}}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\pd}{\operatorname{pd}}
\newcommand{\Mod}{\mathsf{Mod}}
\newcommand{\fmod}{\mathsf{mod}}
\newcommand{\Dc}{\mathsf{D}}
\newcommand{\Db}{\mathsf{D}^{\mathrm{b}}}
\newcommand{\Diag}{\operatorname{Diag}}

\title[An integral algebra refuting the Auslander--Reiten conjecture]{An integral algebra refuting the\\Auslander--Reiten conjecture over every base ring}

\author[H.\ Enomoto]{Haruhisa Enomoto}
\address{Parakeet Inc., Japan}
\email{haruhisa.enomoto.math@gmail.com}
\date{}

\begin{document}

\begin{abstract}
We construct a single unital associative $\ZZ$-algebra $\Delta$, free of finite rank over $\ZZ$, equipped with an augmentation $\Delta \to \ZZ$ whose rank-one module $S$ has infinite projective dimension, no positive self-extensions, and infinite grade after every nonzero commutative base change. Replacing powers of a scalar unit by the graphs of $z \mapsto z^n$ on $\PP^1$ and transferring the resulting derived orbit to an ordinary algebra, we refute the Auslander--Reiten, strong Nakayama, and generalized Nakayama conjectures over every field, including every finite field, and the Auslander--Reiten and strong Nakayama conjectures over every nonzero commutative ring. From the same integral algebra we also obtain uniform failure of the little finitistic dimension conjecture over all nonzero commutative rings, together with a symmetric $\ZZ$-algebra and an endomorphism $\ZZ$-algebra refuting Nakayama's conjecture and both of Tachikawa's conjectures over every field.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

The \emph{Auslander--Reiten conjecture} (ARC), proposed by Auslander and Reiten \cite[pp.~69--70]{AR75}, asserts that if $\Lambda$ is an Artin algebra and $M$ is a finitely generated right $\Lambda$-module satisfying
\[
\Ext^i_\Lambda(M, M \oplus \Lambda) = 0 \qquad \text{for all } i > 0,
\]
then $M$ is projective. For half a century this statement sat at the center of the network of homological conjectures for Artin algebras \cite[p.~410]{ARS95}, equivalent across all Artin algebras to the generalized Nakayama conjecture \cite[Theorem~1.1]{AR75} and closely linked to the conjectures of Bass, Nakayama, and Tachikawa. Analogous statements have also been formulated for module-finite algebras over complete commutative Noetherian local rings \cite{ADS93}, for module-finite algebras over general commutative Noetherian rings \cite[\S 3]{Buc03}, and for arbitrary unital rings \cite{DMT}.

In September 2026, OpenAI refuted the Auslander--Reiten conjecture by constructing a finite-dimensional counterexample over the rational function field $\FF_2(q, H_1, H_2)$ \cite{OAI-ARC}, alongside finite-dimensional counterexamples to Tachikawa's second conjecture over $\FF_2(q, H_1, H_2)$ \cite{OAI-TC2} and to the little finitistic dimension conjecture over $\mathbb{C}$ \cite{OAI-FD}. Several further constructions followed quickly. Kitamura \cite{Kit26} gave a counterexample to Tachikawa's second conjecture over $\QQ$. Tang \cite{Tan-ARC} constructed counterexamples to ARC and Tachikawa's second conjecture over every field containing an element of infinite multiplicative order, and in \cite{Tan-FD} constructed finite-dimensional algebras of infinite little finitistic dimension over every field by a construction depending on a choice of invertible prime. Chen \cite{Che26} produced Frobenius-seed counterexamples to Tachikawa's second conjecture over every field containing an element of infinite multiplicative order.

To the best of our knowledge, all of these counterexamples to ARC and Tachikawa's second conjecture rely on a scalar unit of infinite multiplicative order in the base field, using its powers to parametrize an infinite sequence of pairwise nonisomorphic objects. This mirrors the classical two-dimensional syzygies of Schulz \cite[Propositions~4.1(3) and~4.5(2)]{Sch86}, \cite[\S 2]{Sch94}, which have a nonzero first self-extension, and his later construction \cite[\S 3]{Sch94} of a nonprojective self-orthogonal module over a quasi-Frobenius ring not finite over its center (compare \cite[\S 3]{Buc03}). Over a finite field, or over an algebraic closure of a finite field, every nonzero element is a root of unity, so that mechanism breaks down. The finite-field case is also constrained structurally: by \cite[Lemma~1.4]{AR75} and \cite[Lemma~3.1]{Xia26}, distinct syzygies of a counterexample to ARC share no common nonprojective indecomposable direct summand, which forces the syzygy dimensions to diverge over any finite field. In particular, the finite-field case of ARC remained open, and the finite-field case of Tachikawa's second conjecture was raised explicitly by Chen \cite[\S 1.1, Question~(1)]{Che26}.

In this paper we show that the Auslander--Reiten conjecture is false over every field, in particular over every finite field, and over every nonzero commutative ring. The same is true for the strong and generalized Nakayama conjectures, the little finitistic dimension conjecture, Nakayama's conjecture, and both of Tachikawa's conjectures over every field, including every finite field. Moreover, the Auslander--Reiten, strong Nakayama, and little finitistic dimension failures extend to every nonzero commutative ring. Rather than constructing a separate algebra for each field, we construct a \emph{single} $\ZZ$-algebra $\Delta$, free of finite rank over $\ZZ$, that produces all of these counterexamples simultaneously by base change.

\subsection{Main results}\label{subsec:main-results}

\begin{mtheorem}[{$=$ Theorem~\ref{thm:main}}]\label{mthm:main}
There exists a unital associative $\ZZ$-algebra $\Delta$, free of finite rank over $\ZZ$, equipped with an algebra augmentation $\Delta \to \ZZ$ and corresponding rank-one right $\Delta$-module $S = \ZZ$, such that for every nonzero commutative ring $R$ the base-changed algebra $\Delta_R := \Delta \otimes_{\ZZ} R$ and module $S_R := S \otimes_{\ZZ} R$ satisfy:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item $\Ext^i_{\Delta_R}(S_R, S_R) = 0$ for all $i > 0$.
\item $\Ext^i_{\Delta_R}(S_R, \Delta_R) = 0$ for all $i \ge 0$.
\item $\pd_{\Delta_R} S_R = \infty$.
\end{enumerate}
\end{mtheorem}

In particular, the Auslander--Reiten conjecture fails over every field (including every finite field) and over every nonzero commutative ring. Condition~{\upshape(2)} says that $S_R$ has \emph{infinite grade} over $\Delta_R$. Recall that for an Artin algebra $\Delta'$, the \emph{generalized Nakayama conjecture} \cite{AR75} predicts that every indecomposable injective right $\Delta'$-module occurs as a direct summand of some term in a minimal injective coresolution of $\Delta'_{\Delta'}$, or equivalently, no simple right $\Delta'$-module has infinite grade. The \emph{strong Nakayama conjecture} \cite[p.~343]{CF90} predicts that every nonzero finitely generated right $\Delta'$-module has finite grade. When $k$ is any field, $\Delta_k$ is a finite-dimensional $k$-algebra and $S_k$ is a one-dimensional simple injective nonprojective right $\Delta_k$-module satisfying $\Ext^i_{\Delta_k}(S_k, S_k \oplus \Delta_k) = 0$ for all $i > 0$ and $\Hom_{\Delta_k}(S_k, \Delta_k) = 0$ (Corollary~\ref{cor:main-fields}), so ARC, the strong Nakayama conjecture, and the generalized Nakayama conjecture are all false over $k$. More generally, for every nonzero commutative ring $R$, the algebra $\Delta_R$ is free of finite rank over $R$ and $S_R$ admits a resolution by finitely generated free right $\Delta_R$-modules, so $S_R$ violates the arbitrary-ring ARC \cite{DMT}, as well as the complete local ARC \cite{ADS93} and both ARC and the strong Nakayama conjecture for Noetherian algebras \cite[\S 3]{Buc03} whenever $R$ satisfies the corresponding hypothesis (Corollary~\ref{cor:main-bases}).

The single pair $(\Delta, S)$ also refutes the little finitistic dimension conjecture, Nakayama's conjecture, and Tachikawa's first and second conjectures. First, recall Bass's \emph{little finitistic dimension conjecture} \cite[\S 8, p.~487]{Bas60} (question~{\upshape(ii)} of Rosenberg and Zelinsky), which asks whether the supremum of the projective dimensions of finitely generated modules of finite projective dimension over a finite-dimensional algebra is always finite. By dualizing a resolution by finitely generated projectives of a nonzero module of infinite grade, one obtains modules of every finite projective dimension \cite[Theorem~3.1, Corollary~3.2]{Jan61}, \cite[Proposition~1]{CF90} (compare \cite[Corollaries~1.2--1.3]{OAI-TC2}). Applying this construction once over $\ZZ$ to the $\ZZ$-split bar resolution of $S$ yields a uniform counterexample across all nonzero commutative base rings, in contrast with \cite{OAI-FD} (over $\mathbb{C}$) and \cite{Tan-FD} (which depends on an invertible prime).

\begin{mcorollary}[see Corollary~\ref{cor:finitistic}]\label{mcor:finitistic}
Let $\Delta$ be the $\ZZ$-algebra of Theorem~\ref{mthm:main}. For every integer $n \ge 1$, there exists a left $\Delta$-module $N_n$, finitely generated free over $\ZZ$, whose base change $(N_n)_R$ has projective dimension $n$ over $\Delta_R^{\op}$ for every nonzero commutative ring $R$. In particular, $\Delta_R^{\op}$ has infinite little finitistic dimension for every nonzero commutative ring $R$, or equivalently $\Delta_R$ has infinite left little finitistic dimension, so the little finitistic dimension conjecture is false over every field.
\end{mcorollary}

Next, we turn to Nakayama's conjecture and Tachikawa's two conjectures for finite-dimensional algebras over a field $k$, writing $D_k := \Hom_k(-, k)$ for the standard duality between finite-dimensional left and right modules. \emph{Tachikawa's second conjecture} \cite[Chapter~8, pp.~115--116]{Tac73} predicts that if $\Sigma'$ is a self-injective finite-dimensional $k$-algebra (for example, a symmetric algebra), then every finitely generated \emph{self-orthogonal} right $\Sigma'$-module $M$, meaning $\Ext^i_{\Sigma'}(M, M) = 0$ for all $i > 0$, is projective. \emph{Nakayama's conjecture} \cite{Nak58} predicts that if a finite-dimensional $k$-algebra $\Gamma'$ has infinite dominant dimension, meaning that every term in a minimal injective coresolution of $\Gamma'_{\Gamma'}$ is projective, then $\Gamma'$ is self-injective. \emph{Tachikawa's first conjecture} \cite[Chapter~8, pp.~115--116]{Tac73} predicts that if $\Ext^i_{\Gamma'}(D_k({}_{\Gamma'}\Gamma'), \Gamma') = 0$ for all $i > 0$, with $D_k({}_{\Gamma'}\Gamma')$ regarded as a right $\Gamma'$-module, then $\Gamma'$ is self-injective.

Over any fixed commutative Artinian base ring, Enomoto and Marczinzik \cite[Theorem~1.1]{EM26} proved that ARC, the generalized Nakayama conjecture, Nakayama's conjecture, and both of Tachikawa's conjectures are globally equivalent across all Artin algebras, excluding the strong Nakayama conjecture and the little finitistic dimension conjecture. Combining \cite{EM26} with Corollary~\ref{cor:main-fields} therefore already shows that these conjectures fail over every field $k$. From $(\Delta, S)$ we obtain a single pair of integral algebras that refutes them uniformly across all fields. In particular, Tachikawa's second conjecture is false over every finite field, settling the question raised in \cite[\S 1.1, Question~(1)]{Che26} with a one-dimensional simple module over a symmetric algebra.

\begin{mtheorem}[see Theorem~\ref{thm:symmetric-domdim}]\label{mthm:symmetric-domdim}
Let $(\Delta, S)$ be as in Theorem~\ref{mthm:main}, set $\Sigma := \Delta \ltimes \Hom_{\ZZ}(\Delta, \ZZ)$ with $S$ viewed as a right $\Sigma$-module via the projection $\Sigma \to \Delta$, and set $\Gamma := \End_\Sigma(\Sigma \oplus S)$. Both $\Sigma$ and $\Gamma$ are free of finite rank over $\ZZ$, and for every field $k$ (in particular, every finite field):
\begin{enumerate}[label={\upshape(\arabic*)}]
\item $\Sigma_k$ is a finite-dimensional symmetric $k$-algebra and $S_k$ is a one-dimensional nonprojective self-orthogonal simple right $\Sigma_k$-module, so Tachikawa's second conjecture is false over $k$.
\item $\Gamma_k$ is a finite-dimensional $k$-algebra of infinite dominant dimension that is not self-injective and satisfies $\Ext^i_{\Gamma_k}(D_k({}_{\Gamma_k}\Gamma_k), \Gamma_k) = 0$ for all $i > 0$, so both Nakayama's conjecture and Tachikawa's first conjecture are false over $k$.
\end{enumerate}
\end{mtheorem}

Moreover, Theorem~\ref{thm:symmetric-domdim} shows that $\Sigma_R$ is a symmetric $R$-algebra with $\Ext^i_{\Sigma_R}(S_R, S_R \oplus \Sigma_R) = 0$ for all $i > 0$ and $\pd_{\Sigma_R} S_R = \infty$ for every nonzero commutative ring $R$.

\subsection{Overview of the construction}\label{subsec:overview}

The construction follows a six-stage pipeline over $\ZZ$, showing beneath each stage the distinguished objects and their cohomological self-extension degrees (for the first four stages) or key properties:
\[\begin{tikzcd}[column sep=2.2em, row sep=0.35em]
\mathcal{A}_0 \subset \mathcal{A} \arrow[r, "\text{gluing}"]
& \mathcal{C} \arrow[r, "\text{reflect}"]
& \mathcal{R} \arrow[r, "-\otimes \mathcal{K}_{0,2}"]
& \mathcal{B} \arrow[r, "\text{line alg.}"]
& \Lambda \arrow[r, "\text{End, wedge}"]
& \Delta \\[-0.2em]
L_n & Y_n & Y_n^\flat & E_n & M & S \\[-0.25em]
\scriptstyle\{0,1\}\,/\,\{0\}
& \scriptstyle\{0,3\}
& \scriptstyle\{0,-1\}
& \scriptstyle\{0,-1,-2\}
& \scriptstyle\uEnd_{\Lambda_k}(M_k)\cong k
& \scriptstyle\RHom_{\Delta}(S,\Delta)=0.
\end{tikzcd}\]

First, we reduce the problem to building a derived orbit (Section~\ref{sec:orbit-to-module}). Given a normalized finite directed dg category $\mathcal{B}$ over $\ZZ$ with total dg algebra $B$, a finite cell module $E_0$, a finite cell bimodule $\mathcal{J}$, and an endofunctor $F = \mathcal{J} \lotimes_B -$ admitting a left adjoint $G$, suppose the orbit $E_n := F^n E_0$ ($n \ge 0$) is nonzero on every field fiber, satisfies backward orthogonality $\RHom_{B_k}(E_n, E_0) = 0$ for $n \ge 1$ with $H^0\REnd_{B_k}(E_0) \cong k$ and no positive self-extensions of $E_0$, and makes the counit $G F(E_n) \to E_n$ an isomorphism. After shifting degrees, we form $B \ltimes \mathcal{J}$, adjoin a square-zero differential $\delta$ of degree $1$ and truncate the associated graded matrix ring, obtaining an ordinary \emph{line algebra} $\Lambda := \Lambda_d(B \ltimes \mathcal{J})^{\op}$ free of finite rank over $\ZZ$ (following ideas from \cite{OAI-FD,Tan-FD,MY20,Pos23}). Viewing $E_0$ as a right $\Lambda$-module $M$ turns these orbit conditions into an ARC counterexample with $\uEnd_{\Lambda_k}(M_k) \cong k$ over every field $k$, and testing against prime fields descends the counterexample to every nonzero commutative ring $R$.

Second, to avoid scalar units of infinite order, we replace powers $\lambda^n$ by the graphs of the endomorphisms $z \mapsto z^n$ on $\PP^1$, encoded over $\ZZ$ via Beilinson's equivalence \cite{Bei78} in a finite directed dg category $\mathcal{A}_0$ (Section~\ref{sec:projective-line}). The functional equation $H(z^2) = H(z)^2$ enforces first-order rigidity uniformly in all characteristics, giving mutually orthogonal weight modules $L_n$ ($n \ge 0$) over $\mathcal{A}_0$. However, each $L_n$ carries a degree-$1$ self-extension. Pinning this class by freely adjoining a degree-$-1$ homotopy produces a larger category $\mathcal{A}$ where $L_n$ has no positive self-extensions, at the cost of introducing degree-$2$ extensions between distinct $L_m$ and $L_n$. On suitable open subcategories of the two derived categories, multiplying graphs by $z$ defines a successor functor $\sigma$ with $\sigma(L_n) \simeq L_{n+1}$, inducing in the pinned case an equivalence $\sigma \colon \mathcal{U} \xrightarrow{\sim} \mathcal{V}$ between two explicit homological localizations.

Third, we eliminate the remaining positive extensions and globalize $\sigma$ (Section~\ref{sec:adjunction}). Gluing $\mathcal{A} \otimes_{\ZZ} \mathcal{A}_0$ and $\mathcal{A}_0 \otimes_{\ZZ} \mathcal{A}$ along $\mathcal{A}_0 \otimes_{\ZZ} \mathcal{A}_0$ forms a \emph{punctured square} $\mathcal{C}$ on which the restricted products $Y_n := (L_n \boxtimes L_n)|_{\mathcal{C}}$ stay mutually orthogonal while their diagonal self-extensions sit only in degrees $0$ and $3$ (modeling the cochains of the join $S^1 * S^1 \simeq S^3$). Attaching a finite cell $\mathcal{C}$-bimodule gives a category $\mathcal{R}$ that reflects degree $3$ across degree $1$ into degree $-1$, leaving lifted modules $Y_n^\flat$ with self-extensions only in degrees $0$ and $-1$. Finally, to lift the graph of the localized inverse successor to a global perfect bimodule despite a possible $K_0$-obstruction \cite[Theorem~2.1]{Nee92}, we tensor with a two-arrow dg category $\mathcal{K}_{0,2}$ whose localization at its degree-$0$ arrow is quasi-equivalent to $\ZZ[\xi]$ with $|\xi| = 2$. Normalizing $\mathcal{B} := \mathcal{R} \otimes_{\ZZ} \mathcal{K}_{0,2}$ yields modules $E_n$ with self-extensions only in degrees $\{0, -1, -2\}$, and Section~\ref{sec:orbit-to-module} produces an integral ARC counterexample $(\Lambda, M)$ (Theorem~\ref{thm:integral-witness}).

Fourth, we upgrade $(\Lambda, M)$ to $(\Delta, S)$ and deduce Corollary~\ref{mcor:finitistic} and Theorem~\ref{mthm:symmetric-domdim} for little finitistic dimension, Nakayama's conjecture, and Tachikawa's two conjectures (Sections~\ref{sec:wedge} and~\ref{sec:consequences}). For $\Pi := \End_\Lambda(\Lambda \oplus M)$ with projection idempotent $e$ onto $\Lambda$, we have $\Pi / \Pi e \Pi \cong \ZZ$, yielding an augmentation $\chi \colon \Pi \to \ZZ$ whose rank-one module has infinite grade by Buchweitz's grade formula \cite[Theorem~2.13]{Buc03}, though its positive self-extensions are uncontrolled. Using Ranicki's wedge algebra \cite[\S 2.4]{Ran06} and auxiliary triangular extensions, we construct a general \emph{wedge construction} that converts a finitely generated projective augmented $R$-algebra $(A, \alpha)$ over a nonzero commutative ring $R$, whose augmentation module has infinite grade, into a new augmented algebra $(\Delta, S)$ retaining infinite grade while forcing $\REnd_\Delta(S)$ into degree $0$. Applying this to $(\Pi, \chi)$ proves Theorem~\ref{mthm:main}. Corollary~\ref{mcor:finitistic} then follows by dualizing the normalized bar resolution of $S$, and Theorem~\ref{mthm:symmetric-domdim} follows from the symmetric trivial extension $\Sigma = \Delta \ltimes \Hom_{\ZZ}(\Delta, \ZZ)$ and M\"uller's analysis of dominant dimension \cite{Mul68} applied to $\Gamma = \End_\Sigma(\Sigma \oplus S)$.

\medskip\noindent\textbf{Organization.}
Section~\ref{sec:orbit-to-module} develops the line-algebra construction and integral descent. Section~\ref{sec:projective-line} builds $\mathcal{A}_0 \subset \mathcal{A}$, the weight modules $L_n$, and the local equivalence $\sigma$. Section~\ref{sec:adjunction} carries out the punctured square, degree reflection, and two-arrow lifting steps to obtain $(\Lambda, M)$ (Theorem~\ref{thm:integral-witness}). Section~\ref{sec:wedge} constructs $\Pi$ and the wedge algebra $\Delta$, proving Theorem~\ref{mthm:main} and its corollaries. Section~\ref{sec:consequences} proves Corollary~\ref{mcor:finitistic} and Theorem~\ref{mthm:symmetric-domdim}.

\subsection{Conventions and notation}\label{subsec:conventions}

Unless stated otherwise, all rings and algebras are associative and unital, and ring homomorphisms preserve identity elements. Throughout, $R$ denotes a commutative ring and $k$ denotes a field. We write $\ZZ$, $\QQ$, and $\FF_p$ for the ring of integers, the field of rational numbers, and the finite field of $p$ elements. For a $\ZZ$-algebra, $\ZZ$-linear dg category, or $\ZZ$-module $X$, we write $X_R := X \otimes_{\ZZ} R$ for base change to $R$.

For an ordinary ring $\Lambda$, we write $\Lambda^{\op}$ for the opposite ring. Modules over ordinary rings and algebras are right modules unless stated otherwise, and left $\Lambda$-modules are viewed as right $\Lambda^{\op}$-modules. We write $\Mod \Lambda$ for the category of right $\Lambda$-modules, $\fmod \Lambda$ for the category of finite-dimensional right $\Lambda$-modules when $\Lambda$ is a finite-dimensional $k$-algebra, and $\add(X)$ for the additive closure of a module $X$ under finite direct sums and direct summands. The endomorphism ring $\End_\Lambda(M)$ of a right $\Lambda$-module $M$ acts on the left, and $\uEnd_\Lambda(M)$ denotes its stable endomorphism ring, obtained by factoring out the two-sided ideal of morphisms factoring through finitely generated projective right $\Lambda$-modules. We write $\pd_\Lambda M$ for the projective dimension of $M$. Over a field $k$, we write $D_k := \Hom_k(-, k)$ for the standard duality between finite-dimensional left and right modules, and for a finite-dimensional $k$-algebra $\Gamma$ we write $D_k \Gamma := D_k({}_\Gamma \Gamma)$ regarded as a right $\Gamma$-module.

All complexes, dg algebras, and dg categories are graded cohomologically, with differentials of degree $+1$. For a complex $C$ and an integer $n$, the shift $C[n]$ satisfies $(C[n])^i = C^{i+n}$ with differential $(-1)^n d_C$, and we write $C\langle n \rangle := C[-n]$, so that $(C\langle n \rangle)^i = C^{i-n}$ (raising degrees by $n$). In contrast with ordinary algebras, dg modules over a dg category $\mathcal{B}$ or a dg algebra $T$ are left dg modules unless stated otherwise, so in Section~\ref{sec:orbit-to-module} we pass to $\Lambda_d(T)^{\op}$ to obtain right modules. For a dg category $\mathcal{B}$, a dg algebra $T$, or an ordinary ring $\Lambda$, we write $\Dc(\mathcal{B})$, $\Dc(T)$, and $\Dc(\Lambda)$ for the unbounded derived categories, and $\Db(-)$ for the bounded derived category. We use $\RHom$, $\REnd$, and $\lotimes$ for derived functors, $\cone(f)$ for the mapping cone of $f$, and $\times^h$ for homotopy pullback. Distinguished triangles are written $L \to M \to N \to L[1]$. We write $\cong$ for isomorphisms, and $\simeq$ for quasi-isomorphisms or quasi-equivalences (and often for isomorphisms in derived categories). For a dg category $\mathcal{B}$, we write $\Diag_{\mathcal{B}}$ for its diagonal bimodule, and we write $U \boxtimes W$ for the external tensor product over $R$ (derived as $U \lotimes_R W$ in derived settings).

\medskip\noindent\textbf{Use of AI.}
During the preparation of this paper, the author used several large language models. Specifically, GPT-6.2 Astra discovered the initial finite-field and integral counterexamples, and GPT-6.3 Astra was used for simplifying the construction, writing and expanding proofs, and performing mathematical audits. Claude Fable 5.2 was used for the proof blueprint and the field-level endomorphism-algebra argument. Gemini 4 Neon was used for exposition, drafting, and polishing. Claude Opus 5.5 was used for exposition and comprehension review.

\section{From a derived orbit to an ordinary module}\label{sec:orbit-to-module}

We start with a finite cell module $E_0$ and a bimodule inducing $F$ over a finite directed dg category. On each field fiber write $E_n=F^n E_0$. We require nonvanishing, the backward orthogonality $\RHom(E_n,E_0)=0$ for $n>0$, and the other conditions in Setting~\ref{set:orbit-data}. Following the square-zero reduction and finite line of differential modules in \cite[\S\S 5--6]{OAI-FD} and \cite[\S 5]{Tan-FD}, together with the trivial-extension reduction in \cite{MY20} and the adjunction of a differential operator $\delta$ in \cite[\S 4.1]{Pos23}, we assemble the differential graded data into a finite matrix algebra whose modules are bounded differential graded modules.

\subsection{Finite directed dg categories}\label{subsec:finite-directed}

We first establish the terminology for finite directed dg categories and recall the derived-category properties we need.

\begin{definition}\label{def:finite-directed}
Let $R$ be a commutative ring. A \emph{finite directed dg category} over $R$ is a small $R$-linear dg category $\mathcal{B}$ with finitely many objects $1, \dots, m$ such that $\mathcal{B}(i,i) = R$ concentrated in degree $0$ for all $i$, $\mathcal{B}(i,j) = 0$ for all $i > j$, and each $\mathcal{B}(i,j)$ is a bounded complex of finitely generated free $R$-modules.

A left dg $\mathcal{B}$-module is a \emph{finite cell module} if it admits a finite filtration, split as graded modules, whose subquotients are isomorphic to $\mathcal{B}(i,-)[n]^{\oplus r}$ for integers $i, n$ and $r \ge 0$. Similarly, a $\mathcal{B}$--$\mathcal{B}'$-bimodule is a \emph{finite cell bimodule} if it admits a finite graded-split filtration with subquotients of the form $(\mathcal{B}(i,-) \otimes_R \mathcal{B}'(-,j))[n]^{\oplus r}$.

We call $\mathcal{B}$ \emph{normalized} if $\mathcal{B}(i,j)^n = 0$ for all $i \ne j$ and all $n \ge 0$. Choose a positive integer $c$ larger than every degree occurring in the morphism complexes. Replacing object $i$ by $i[ci]$ changes degree $r$ from $i$ to $j$ to $r-c(j-i)$, giving a normalized dg Morita equivalent category. When $\mathcal{B}$ is normalized, its total dg algebra $B := \bigoplus_{i,j} \mathcal{B}(i,j)$ satisfies $B^0 = R^m$ and $B^n = 0$ for all $n > 0$.
\end{definition}

We record the standard characterization of perfect modules, existence of right adjoints, and compatibility with base change for finite directed dg categories over $\ZZ$.

\begin{lemma}[{\cite[Theorem~3.4, Corollary~3.7, Theorem~4.6]{Kel06}, \cite[Corollary~7.6]{Toe07}}]\label{lem:dg-standard}
Let $\mathcal{B}$ be a finite directed dg category over $\ZZ$.
\begin{enumerate}[label={\upshape(\alph*)}]
\item For every commutative ring $R$, a dg module $N \in \Dc(\mathcal{B}_R)$ is perfect if and only if $N(i)$ is perfect in $\Dc(R)$ for every object $i$ of $\mathcal{B}$. Every dg $\mathcal{B}_R$-module whose vertex values are bounded complexes of finitely generated free $R$-modules admits a finite cell replacement.
\item For every perfect $\mathcal{B}$-bimodule $\mathcal{G}$, the functor $G := \mathcal{G} \lotimes_{\mathcal{B}} - \colon \Dc(\mathcal{B}) \to \Dc(\mathcal{B})$ admits a right adjoint $F := \mathcal{G}^! \lotimes_{\mathcal{B}} -$, where $\mathcal{G}^! := \RHom_{\mathcal{B}}(\mathcal{G}, \mathcal{B})$ is again a perfect $\mathcal{B}$-bimodule (with $\RHom$ taken in the left-module variable).
\item Formation of the bar resolution in {\upshape(a)}, of $\mathcal G^!$ and $F$ in {\upshape(b)}, and of the unit and counit on perfect objects commutes with derived base change along $\ZZ\to R$ for every commutative ring $R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\mathcal{D} := \mathcal{B}_R$ and $h^i := \mathcal{D}(i, -)$. The normalized bar resolution relative to the vertex idempotents has length-$r$ term
\[
\bigoplus_{i_0 < \cdots < i_r} h^{i_r} \otimes_R \mathcal{D}(i_{r-1}, i_r) \otimes_R \cdots
 \otimes_R \mathcal{D}(i_0, i_1) \otimes_R N(i_0).
\]
Its face maps compose adjacent factors or act on the ends. At a vertex $j$ the extra degeneracy sends
\[
 u\otimes u_r\otimes\cdots\otimes v\longmapsto
 1_j\otimes u\otimes u_r\otimes\cdots\otimes v
 \qquad (u\colon i_r\to j).
\]
The first face undoes insertion and each subsequent face is insertion after the preceding face. This contracts the augmented complex with faces numbered from the left. Tensors with an internal identity still have one after insertion, so the contraction descends to normalization.

The length filtration is finite by directedness. Thus perfect values give a perfect module, and bounded finitely generated free values give a finite cell resolution by further filtering the coefficients by degree. Conversely, evaluation takes representables to perfect complexes and preserves cones and summands. This proves (a), and the same argument applies to bimodules by ordering the product with the opposite category lexicographically.

Over $\ZZ$, every perfect complex admits a bounded finitely generated free model. Consequently, even with only perfect vertex values, the bar filtration gives a finite cell model over $\ZZ$: replace the coefficients in each layer by such models and realize the successive attaching maps by chain maps, which is possible since the sources are homotopically projective. For a bimodule cell, forgetting the right action at any fixed right vertex leaves a perfect left module. Thus $\mathcal G(-,j)$ is perfect as a left module for every $j$, and the evaluation map
\[
\mathcal{G}^! \lotimes_{\mathcal{B}} N \longrightarrow
\RHom_{\mathcal{B}}(\mathcal{G}, N)
\]
is an equivalence, as seen first on left representables and then by finite cones and retracts. The right-hand side is right adjoint to $G$. The entries of $\mathcal{G}^!$ are mapping complexes from perfect left modules to representables, hence perfect over $\ZZ$ by the same argument. Part~(a) now proves~(b).

On finite cell models, all tensors and the left dual above are computed by ordinary tensor products and $\Hom$. Their base-change maps are isomorphisms on cells and hence equivalences on the filtrations. Evaluation commutes with these maps, as does coevaluation, which corresponds to the identity of the kernel. This proves~(c), including for nonflat base change.
\end{proof}

\subsection{Line algebras and comparison}\label{subsec:line-algebras}

To convert a bounded dg ring concentrated in nonpositive degrees into an ordinary ring whose modules are dg modules in a fixed degree range, we adjoin a square-zero differential $\delta$ and truncate the associated graded matrix ring.

\begin{definition}\label{def:line-algebra}
Let $d \ge 0$ be an integer and let $T$ be a dg ring (over a commutative ring $R$) such that $T^i = 0$ for all $i \notin [-d, 0]$ and each $T^i$ is finitely generated free over $R$. Write $\partial$ for the differential on $T$.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Let $T\langle \delta \rangle := T \oplus \delta T$ be the associative graded ring obtained by adjoining a generator $\delta$ of degree $1$ subject to the relations $\delta^2 = 0$ and $\delta a = \partial(a) + (-1)^{|a|} a \delta$ for homogeneous elements $a \in T$.
\item Let $\MM := \bigoplus_{i,j \in \ZZ} T\langle \delta \rangle^{i-j}$ be the ring of matrices with finitely many nonzero entries, equipped with ordinary matrix multiplication and orthogonal idempotents $1_j$ corresponding to the unit of $T$ in position $(j,j)$.
\item The \emph{line algebra} of $T$ of length $d$ is the unital quotient ring
\[
\Lambda_d(T) := \MM / (1_j : j \notin [-d, 0]),
\]
with identity element $\sum_{j=-d}^{0} 1_j$.
\end{enumerate}
Left $\Lambda_d(T)$-modules identify canonically with left dg $T$-modules $N$ satisfying $N^i = 0$ for all $i \notin [-d, 0]$, with $\delta$ acting as the differential. Viewing a left $\Lambda_d(T)$-module as a dg $T$-module induces an exact totalization functor $\Db(\Lambda_d(T)) \to \Dc(T)$. For a complex $N^\bullet$ with external differential $d_{\rm ext}$, our convention on $(N^p)^q$ is
\[
 |v|_{\rm tot}=p+q,\qquad d_{\rm tot}v=\delta v+(-1)^q d_{\rm ext}v,\qquad
 a\cdot_{\rm tot}v=av\quad(a\in T).
\]
A resolution term $P_r$ thus has external degree $-r$. We call a $\Lambda_d(T)$-module \emph{acyclic} if it is acyclic as a dg $T$-module.
\end{definition}

The basic projective and injective structure of $\Lambda_d(T)$ separates the top layer $j = 0$, which recovers $T$ itself, from the lower layers, which produce contractible projectives.

\begin{lemma}\label{lem:line-algebra-structure}
Let $T$ and $\Lambda_d(T)$ be as in Definition~\ref{def:line-algebra}, over a commutative ring $R$.
\begin{enumerate}[label={\upshape(\alph*)}]
\item As a left dg $T$-module, $\Lambda_d(T) 1_0 \cong T$. For each $-d \le j < 0$, if $S_{i-j}$ is an $R$-basis of $T^{i-j}$, then $\Lambda_d(T) 1_j$ has $R$-basis $\{a, \delta a : -d \le i \le j,\ a \in S_{i-j}\}$ (with $\delta a$ in degree $i+1$) and is contractible as a dg $T$-module. In particular, $\Lambda_d(T)$ is free of finite rank over $R$, and $\Lambda_d(T) \otimes_R R' \cong \Lambda_d(T \otimes_R R')$ for every $R$-algebra $R'$.
\end{enumerate}
Assume now that $R = k$ is a field, and write $\fmod(\Lambda_d(T)^{\op})$ for the category of finite-dimensional left $\Lambda_d(T)$-modules.
\begin{enumerate}[label={\upshape(\alph*)},resume]
\item For each $-d < j \le 0$, the injective module $D_k(1_j \Lambda_d(T))$ is acyclic.
\item Every finite-dimensional acyclic left $\Lambda_d(T)$-module embeds into a finite direct sum of acyclic injective modules $D_k(1_j \Lambda_d(T))$ with $-d < j \le 0$ such that the cokernel is acyclic, and is a quotient of a finite direct sum of acyclic projective modules $\Lambda_d(T) 1_j$ with $-d \le j < 0$ such that the kernel is acyclic.
\item For every finite-dimensional left $\Lambda_d(T)$-module $N$ with $N^0 = 0$, there is a short exact sequence
\[
0 \longrightarrow N[-1] \longrightarrow \cone(\id_N)[-1] \longrightarrow N \longrightarrow 0
\]
of left $\Lambda_d(T)$-modules whose middle term is contractible.
\end{enumerate}
\end{lemma}

\begin{proof}
Moving $\delta$ past a coefficient gives both normal forms
$T\oplus\delta T=T\oplus T\delta$. Reduction is unambiguous since moving across a product uses the Leibniz rule and reducing $\delta^2a$ uses $\partial^2=0$. A column before truncation is freely generated by an element $v$ in degree $j$. The quotient kills the submodule generated by its components outside the interval, precisely the paths through deleted layers.

If $j=0$, killing $\delta v$ leaves $Tv$ with its given differential, already supported in the interval. If $j<0$ there is no upper overflow. The span of $av,\delta av$ with $j+|a|<-d$ is exactly the submodule generated below the interval. Indeed it is closed under $\delta$ and under $T$ by
\[
b\delta av=(-1)^{|b|}(\delta bav-(\partial b)av)
\]
and nonpositivity. This proves the basis assertion. On the surviving pairs the homotopy sending $\delta av$ to $av$ and $av$ to zero is graded $T$-linear of degree $-1$ by the same formula, and contracts the column. The bases and defining relations commute with scalar extension.

In row $j>-d$ use the right normal form with pairs $a,a\delta$ starting in columns $i,i-1$, respectively, where $a$ runs through a basis of $T^{j-i}$ and $j\le i\le0$. Indeed the lowest possible column is $j-1$, and pairs with $i>0$ generate exactly the discarded submodule by the right version of the preceding calculation. Right multiplication by $\delta$ pairs the two entries, so the dual row is acyclic.

Put $\Lambda'=\Lambda_d(T)$ and let $M$ be acyclic. Choose bases $B_j$ of $M^j$ and dual bases $B_j^*$. The identifications
\[
 \Hom_{\Lambda'}(\Lambda'1_j,M)=M^j,\qquad
 \Hom_{\Lambda'}(M,D_k(1_j\Lambda'))=D_k(M^j)
\]
give maps
\[
 \bigoplus_{j<0,\ v\in B_j}\Lambda'1_j
 \twoheadrightarrow M\lhook\joinrel\longrightarrow
 \bigoplus_{j>-d,\ \phi\in B_j^*}D_k(1_j\Lambda').
\]
Indeed $\delta M^{-1}=M^0$ gives surjectivity in the last degree and
$\ker(\delta|_{M^{-d}})=0$ gives injectivity in the first. The kernel on the left and cokernel on the right are acyclic by the cohomology sequences, proving (c).

For (d), $N^0=0$ puts both $N[-1]$ and $N$ in the interval. In the order $(N[-1],N)$ the differential and contraction on the shifted cone are
\[
 D=\begin{pmatrix}-d_N&-1\\0&d_N\end{pmatrix},\qquad
 s=\begin{pmatrix}0&0\\-1&0\end{pmatrix},\qquad Ds+sD=1 .
\]
\end{proof}

When a module $X$ over $\Lambda_d(T)$ has no first extensions into acyclic modules, totalization gives an isomorphism from its ordinary $\Ext^n$ groups to derived morphisms over $T$ in all positive degrees $n > 0$, surjects in degree $0$, and has an explicit description of its degree-$0$ kernel when the target vanishes in degree $0$.

\begin{lemma}\label{lem:comparison}
Let $T$ be as in Definition~\ref{def:line-algebra} over a field $k$, and set $\Lambda' := \Lambda_d(T)$. Let $X$ be a finite-dimensional left $\Lambda'$-module such that $\Ext^1_{\Lambda'}(X, Z) = 0$ for every finite-dimensional acyclic left $\Lambda'$-module $Z$. Then for every finite-dimensional left $\Lambda'$-module $Y$:
\begin{enumerate}[label={\upshape(\alph*)}]
\item the map $\Ext^n_{\Lambda'}(X, Y) \to \Hom_{\Dc(T)}(X, Y[n])$ induced by totalization is bijective for all $n > 0$ and surjective for $n = 0$.
\item if $Y^0 = 0$, the kernel of $\Hom_{\Lambda'}(X, Y) \to \Hom_{\Dc(T)}(X, Y)$ consists precisely of the morphisms factoring through a finite direct sum of acyclic projective modules $\Lambda' 1_j$ with $-d \le j < 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Repeated use of the embeddings in Lemma~\ref{lem:line-algebra-structure}(c) gives $\Ext^n_{\Lambda'}(X,Z)=0$ for all acyclic $Z$ and $n>0$. We compare long exact sequences in the second variable. Their connecting maps commute with comparison because totalization takes a short exact sequence to its distinguished triangle.

First let $Y$ be supported at zero. Totalize a resolution $P_\bullet\to X$ by finitely generated projectives, putting $P_r$ in external degree $-r$. This gives a quasi-isomorphism to $X$ by the finite internal range. Each column projective is homotopically projective over $T$ by Lemma~\ref{lem:line-algebra-structure}(a). So is the totalization, by its increasing graded-split filtration by initial segments of the resolution. Indeed a nullhomotopy into any acyclic target extends one layer at a time by acyclicity of Hom from the new layer. For each $P_r$ the inclusion of chain maps in the dg Hom complex
\[
\Hom_{\Lambda'}(P_r,Y)[0]\longrightarrow \Hom_T^\bullet(P_r,Y)
\]
is a quasi-isomorphism. For the top column both sides are $Y^0$, and for a lower column the source is zero and the target contractible. Taking summands and then totalizing proves the comparison in all nonnegative degrees, since the internal Hom degrees are uniformly bounded.

A simple module is generated by any nonzero vector in its lowest layer $j$, hence supported in $j,j+1$ by the normal form. If both occur, the differential is onto by that form and injective since a nonzero cycle at the bottom generates only the bottom layer. Otherwise it is a simple $H^0(T)$-module on one layer, since boundaries act trivially. For such a simple $S_j$ with $j<0$ use
\[
0\to S_{j+1}\to Z_j\to S_j\to0
\]
where $Z_j$ is the identity disk over $H^0(T)$ restricted along $T\to H^0(T)$. The connecting maps for $S_j$ are isomorphisms in positive degrees and surjective at zero on the ordinary side, and isomorphisms throughout on the derived side. Descending induction proves (a) for simples. For an extension the two long exact sequences give the assertion for the middle term by the five lemma in positive degrees and the four lemma at zero. This proves (a) by length.

For (b) the boundary of the sequence in Lemma~\ref{lem:line-algebra-structure}(d) becomes an isomorphism after totalization. By (a) in degree one, the kernel in question therefore consists of maps lifting to the contractible middle term. Such lifts lift further through the acyclic projective surjection of (c), by the hypothesis on $X$. Conversely these projectives vanish in $\Dc(T)$.
\end{proof}

\subsection{From an orbit to a module}\label{subsec:orbit-field}

We now formalize the derived orbit hypotheses and the degree placement that turns an orbit into a module satisfying the hypothesis of Lemma~\ref{lem:comparison}.

\begin{setting}\label{set:orbit-data}
Let $k$ be a field. Let $\mathcal{B}$ be a normalized finite directed dg category over $k$ with total dg algebra $B$, let $\mathcal{J}$ be a finite cell $B$-bimodule, set $F := \mathcal{J} \lotimes_B - \colon \Dc(B) \to \Dc(B)$, and let $E_0$ be a finite cell left dg $B$-module. Define $E_n := F^n E_0$ for all $n \ge 0$, and assume the following three conditions:
\begin{enumerate}[label={\upshape(H\arabic*)}]
\item $E_n \ne 0$ in $\Dc(B)$ for all $n \ge 0$.
\item $\RHom_B(E_n, E_0) = 0$ for all $n \ge 1$, and $H^i \RHom_B(E_0, E_0) = 0$ for all $i > 0$.
\item the functor $F$ induces quasi-isomorphisms $\RHom_B(E_n, B) \to \RHom_B(E_{n+1}, \mathcal{J})$ for all $n \ge 0$. This holds in particular whenever $F$ admits a left adjoint $G$ whose counit $G F E_n \to E_n$ is an isomorphism for all $n \ge 0$.
\end{enumerate}

Let $a$ and $b$ be the cohomological widths of the bounded complexes $\mathcal{J}$ and $E_0$, meaning the lengths of the shortest closed intervals containing their nonzero degrees (taking width $0$ if a complex is zero). Choose an integer $d$ large enough that $B$ is supported in $[-d, 0]$ and $d \ge 2a + b + 3$. After replacing $\mathcal{J}$ and $E_0$ by cohomological shifts supported in $[-d, -d + a]$ and $[-d + a + 1, -d + a + 1 + b]$ respectively, which leaves {\upshape(H1)}--{\upshape(H3)} unchanged, we have
\[
\sup \mathcal{J} < \inf E_0, \qquad \sup \mathcal{J} + \sup E_0 < -d, \qquad \sup E_0 < 0, \qquad \sup \mathcal{J} \le -2,
\]
where $\inf$ and $\sup$ denote the lowest and highest degrees in which a bounded complex is nonzero.

Form the trivial extension dg algebra $T := B \ltimes \mathcal{J}$ with $\mathcal{J}^2 = 0$, which is supported in $[-d, 0]$, and set $\Lambda := \Lambda_d(T)^{\op}$. Let $M := E_0$ viewed as a left dg $T$-module with $\mathcal{J}$ acting by zero, hence as a finite-dimensional right $\Lambda$-module.
\end{setting}

Over a field, Setting~\ref{set:orbit-data} produces a nonprojective self-orthogonal module whose stable endomorphism algebra is controlled by $E_0$.

\begin{theorem}\label{thm:orbit-field}
In Setting~\ref{set:orbit-data}, the finite-dimensional $k$-algebra $\Lambda$ and the finite-dimensional right $\Lambda$-module $M$ satisfy:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item $\Ext^i_\Lambda(M, M \oplus \Lambda) = 0$ for all $i > 0$.
\item $\pd_\Lambda M = \infty$.
\item $\uEnd_\Lambda(M) \cong H^0 \RHom_B(E_0, E_0)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Work on the left over $\Lambda_d(T)$. An extension of $M$ by an acyclic module $Z$ splits as graded $B$-modules because $E_0$ is graded projective. Every such section is $T$-linear by the inequality $\sup \mathcal{J} + \sup E_0 < -d$. Its differential is a cycle in $\Hom_B^1(E_0, Z)$, hence a boundary since the cell filtration makes $\Hom_B^\bullet(E_0, Z)$ acyclic. Subtracting a primitive from the section gives a new section that remains $T$-linear by the same degree bound and splits the extension. Thus Lemma~\ref{lem:comparison} applies.

Let $\infl$ denote restriction along $T\to B$. Write $I_n := \infl E_n$, using the actual tensor powers of $\mathcal{J}$ on $E_0$. These are finite cell models over $B$ by filtering tensor products of cells, so $\sup E_n \le \sup E_0 + n \sup \mathcal{J}$. On these cell models ordinary induction $T\otimes_B E_n$ computes derived induction. The ideal sequence of $T = B \ltimes \mathcal{J}$ gives distinguished triangles
\[
I_{n+1} \longrightarrow T \otimes_B E_n \longrightarrow I_n
 \longrightarrow I_{n+1}[1].
\]
For any fixed bounded target $K$, the lower cohomological bound of $\RHom_T(I_n, K)$ tends to infinity by the standard truncations for the nonpositive dg algebra $T$ (a bound is $\inf K - \sup E_n$). In particular, for fixed $n$ a lower bound for $\RHom_T(I_{n+N},K)[-N]$ is
\[
 \inf K-\sup E_0-(n+N)\sup\mathcal J+N .
\]
Even the weaker bound with $-N$ in place of $+N$ tends to infinity, since $\sup\mathcal J\le-2$. For $K = I_0$, applying $\RHom_T(-, I_0)$ turns the middle term into $\RHom_B(E_n, E_0)$, which vanishes for $n > 0$ by~(H2). Iterating from $n = 1$ therefore gives $\RHom_T(I_1, I_0) = 0$. At $n = 0$ we obtain the equivalence
\[
\REnd_T(I_0) \longrightarrow \REnd_B(E_0).
\]

For the target $K = T$, set
\[
Q_n := \RHom_T(I_n, T), \qquad A_n := \RHom_B(E_n, B), \qquad C_n := \RHom_B(E_n, \mathcal{J}).
\]
Applying $\RHom_T(-, T)$ yields distinguished triangles
\[
Q_n \longrightarrow A_n \oplus C_n \longrightarrow Q_{n+1} \longrightarrow Q_n[1].
\]
Inflate maps into $\mathcal J$ and compose with $\mathcal J\hookrightarrow T$ to obtain $i_n:C_n\to Q_n$. Its composite with the first arrow is $(0,1)^t$. Use the projection $p_n:Q_n\to C_n$ through that arrow to split $Q_n=C_n\oplus Q'_n$ for every $n$. The second arrow is
\[
 A_n\oplus C_n \xrightarrow{\left(\begin{smallmatrix}F&0\\0&0\end{smallmatrix}\right)}
 C_{n+1}\oplus Q'_{n+1},\qquad F(f)=1_{\mathcal J}\otimes_B f .
\]
Indeed restriction to the ideal multiplies values by $\mathcal J$, killing the $C_n$ component and factoring the other through $i_{n+1}$. By (H3) the block $F$ is invertible. The shifted cone therefore splits as $C_n\oplus Q'_{n+1}[-1]$, with projection onto $C_n$ exactly $p_n$. Consequently $Q'_0\simeq Q'_N[-N]$ for all $N$, and the bound for $K=T$ gives $Q'_0=0$. Hence
\[
Q_0 \simeq C_0 = \Hom_B^\bullet(E_0, \mathcal{J}),
\]
which is concentrated in strictly negative degrees because $\sup \mathcal{J} < \inf E_0$.

Now~(H2), the column description in Lemma~\ref{lem:line-algebra-structure}(a), and Lemma~\ref{lem:comparison}(a) give~(1). Comparison also surjects onto $H^0 \REnd_B(E_0)$ as algebras. Since $M^0 = 0$, its kernel consists of maps factoring through acyclic projectives by Lemma~\ref{lem:comparison}(b). Conversely, every map factoring through a projective vanishes in $H^0 \REnd_B(E_0)$, because the only other column is $T$ and $H^0 Q_0 = 0$. This proves~(3).

Finally, apply $B \lotimes_T -$ to the first family of distinguished triangles. The map $E_n \to B \lotimes_T I_n$ has a retraction given by the action on the inflated module, so
\[
B \lotimes_T I_n \simeq E_n \oplus (B \lotimes_T I_{n+1})[1].
\]
By~(H1), this yields nonzero summands $E_n[n]$ arbitrarily far to the left in $B \lotimes_T I_0$. A perfect $T$-module would give a perfect and hence bounded $B$-module. A finite projective resolution of $M$ could be taken finitely generated over the finite-dimensional algebra $\Lambda_d(T)$, and would totalize to a perfect $T$-module by Lemma~\ref{lem:line-algebra-structure}(a). This proves~(2).
\end{proof}

\subsection{Integral descent}\label{subsec:descent}

To lift Theorem~\ref{thm:orbit-field} from fields to all nonzero commutative rings, we record two elementary descent lemmas for algebras free of finite rank over $\ZZ$.

\begin{lemma}\label{lem:descent}
Let $\Lambda$ be a $\ZZ$-algebra free of finite rank over $\ZZ$, and let $M$ and $N$ be right $\Lambda$-modules that are finitely generated free over $\ZZ$. If $\Ext^i_{\Lambda_k}(M_k, N_k) = 0$ for all $i > 0$ and for every prime field $k \in \{\QQ\} \cup \{\FF_p : p \text{ prime}\}$, then for every commutative ring $R$:
\begin{enumerate}[label={\upshape(\alph*)}]
\item $\Ext^i_{\Lambda_R}(M_R, N_R) = 0$ for all $i > 0$.
\item $\Hom_\Lambda(M, N)$ is finitely generated free over $\ZZ$, and the canonical map $\Hom_\Lambda(M, N) \otimes_{\ZZ} R \to \Hom_{\Lambda_R}(M_R, N_R)$ is an isomorphism.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the relative bar resolution with terms $M\otimes_{\ZZ}\Lambda^{\otimes_{\ZZ} r}\otimes_{\ZZ}\Lambda$ for $r\ge0$. These are finitely generated free over $\Lambda$ and insertion of the unit splits the augmented complex over $\ZZ$. Applying $\Hom_\Lambda(-,N)$ gives a complex $C$ of finitely generated free abelian groups whose tensor with $R$ computes the asserted extensions over $\Lambda_R$. For $i>0$ universal coefficients embed $H^i(C)\otimes_{\ZZ} k$ into $H^i(C\otimes_{\ZZ} k)=0$. The rational test excludes positive rank and the prime fields exclude torsion in the finitely generated group $H^i(C)$. Thus only $H^0(C)=\Hom_\Lambda(M,N)$ remains. It and all images are subgroups of finitely generated free groups, hence free. Splitting the resulting short exact sequences gives the two conclusions after tensoring with $R$.
\end{proof}

Infinite projective dimension descends in the same way once positive extensions into the algebra vanish.

\begin{lemma}\label{lem:pd-descent}
In the setting of Lemma~\ref{lem:descent} with $N = \Lambda$, if $M_k$ is not projective over $\Lambda_k$ for every field $k$, then $\pd_{\Lambda_R} M_R = \infty$ for every nonzero commutative ring $R$.
\end{lemma}

\begin{proof}
A finite projective resolution over $\Lambda_R$ would split over $R$, inductively from $M_R$, since $M_R$ and $\Lambda_R$ are finitely generated free over $R$ and each successive kernel is then $R$-projective. Tensoring with a residue field $k$ would give finite projective dimension over $\Lambda_k$. There one may choose a finite resolution by finitely generated projectives, by successive finite presentations and dimension shifting. If its length is $r>0$ with last term $P_r$, then $\Ext^r_{\Lambda_k}(M_k,P_r)=0$ by Lemma~\ref{lem:descent} and passage to summands. Thus the identity of $P_r$ extends across the last differential, shortening the resolution. Repetition contradicts nonprojectivity.
\end{proof}

By combining Theorem~\ref{thm:orbit-field} with Lemmas~\ref{lem:descent} and~\ref{lem:pd-descent}, we obtain the integral version of the orbit-to-module construction.

\begin{theorem}\label{thm:orbit-integral}
Let $\mathcal{B}$ be a normalized finite directed dg category over $\ZZ$ with total dg algebra $B$, let $\mathcal{J}$ be a finite cell $B$-bimodule, and let $E_0$ be a finite cell left dg $B$-module. Assume that for every field $k$, the base change $(\mathcal{B}_k, \mathcal{J}_k, E_{0,k})$ satisfies {\upshape(H1)}--{\upshape(H3)} of Setting~\ref{set:orbit-data} and $H^0 \RHom_{B_k}(E_{0,k}, E_{0,k}) \cong k$. Shifting $\mathcal{J}$ and $E_0$ over $\ZZ$ and choosing $d$ as in Setting~\ref{set:orbit-data}, put $\Lambda := \Lambda_d(B \ltimes \mathcal{J})^{\op}$ and let $M := E_0$ with $\mathcal{J}$ acting by zero. Then $\Lambda$ is free of finite rank over $\ZZ$, $M$ is finitely generated free over $\ZZ$, and:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item for every nonzero commutative ring $R$, we have $\Ext^i_{\Lambda_R}(M_R, M_R \oplus \Lambda_R) = 0$ for all $i > 0$ and $\pd_{\Lambda_R} M_R = \infty$.
\item for every field $k$, we have $\uEnd_{\Lambda_k}(M_k) \cong k$.
\end{enumerate}
\end{theorem}

\begin{proof}
The cell filtrations give finitely generated free underlying groups, and the same degree intervals work after every base change. The column bases in Lemma~\ref{lem:line-algebra-structure}(a) give freeness and identify each specialization with its line algebra. Thus Theorem~\ref{thm:orbit-field} gives (2) and the field assertions in (1). Apply Lemma~\ref{lem:descent} with $N=M\oplus\Lambda$ and then Lemma~\ref{lem:pd-descent} to obtain (1).
\end{proof}

\section{Powers of \texorpdfstring{$z$}{z} on the projective line}\label{sec:projective-line}

To the best of our knowledge, earlier counterexamples to the Auslander--Reiten conjecture over fields use powers of a scalar unit $\lambda$ of infinite multiplicative order to parametrize an infinite sequence of orthogonal objects. To work uniformly over $\ZZ$ and hence over every finite field, we replace scalar powers by the graphs of the endomorphisms $z \mapsto z^n$ on the projective line $\PP^1$. Multiplication by $z$ provides a successor functor, and the functional equation $H(z^2) = H(z)^2$ enforces first-order rigidity of each $z^n$ over every nonzero commutative ring $R$. Heuristically, substituting a first-order polynomial perturbation $H = z^n + \varepsilon h$ with $\varepsilon^2 = 0$ into $H(z^2) = H(z)^2$ yields $h(z^2) = 2 z^n h(z)$, which forces $h = 0$ over every field: in characteristic $2$ the right-hand side vanishes and leaves $h(z^2) = 0$, whereas in characteristic different from $2$ comparing highest and lowest degrees forces $h = c z^n$ and hence $c = 2c$.

Fix homogeneous coordinates $X, Y$ on $\PP^1_R$, write $0 := \{Y = 0\}$ and $\infty := \{X = 0\}$, set $z := Y/X$, and let $f \colon \PP^1_R \to \PP^1_R$ be the squaring morphism $f[X : Y] = [X^2 : Y^2]$. We write $\Dc(\PP^1_R)$ for the derived category of quasi-coherent sheaves on $\PP^1_R$, and $f^*$ for the derived pullback along $f$. Given an object $N \in \Dc(R)$, we denote its constant pullback to $\Dc(\PP^1_R)$ by the same symbol $N$, and we write $N(m) := N \otimes_{\cO_{\PP^1_R}} \cO_{\PP^1_R}(m)$.

\subsection{Diagrams and weight modules}\label{subsec:p1-diagrams}

The maps $p=(ah,bh)^t$ and $q$ below encode a line in $N_x^2$ and its quotient in the examples $L_n$. The map $\iota$ and relations (r5)--(r7) encode the squaring equation. We call $x,y$ the \emph{root vertices} and $N_x,N_y,t,g$ the root diagram. The arrow $g$ can vary independently of $t$ until we specify a homotopy $g\simeq t$.

More general diagrams are needed to invert multiplication by $z$. The extension $\mathcal P\to\mathcal X\to N_x(1)$ and the arrows $\alpha,\beta,\nu$ record first-order data at $0$ and $\infty$. The arrows vanish on $L_n$ but occur in the equations for division by $X$ and $Y$.

\begin{definition}\label{def:p1-diagram}
Let $R$ be a commutative ring. Working in the dg enhancements of Definition~\ref{def:A0-A} for all maps, composites, and nullhomotopies, a \emph{diagram} over $R$ consists of objects $\mathcal{P}, \mathcal{X}, \mathcal{Q} \in \Dc(\PP^1_R)$ and $N_x, N_y \in \Dc(R)$ together with the morphisms arranged as
\[\begin{tikzcd}[column sep=2.2em, row sep=1.8em]
f^*\mathcal{P} \arrow[r, "\iota"] & \mathcal{X} \arrow[r, "{a, b, \nu}"] \arrow[dr, "c"'] & N_x \arrow[r, shift left=0.7ex, "t"] \arrow[r, shift right=0.7ex, "g"'] & N_y & N_y^2 \arrow[r, "q"] \arrow[dr, "\beta"'] & \mathcal{Q} \\
\mathcal{P} \arrow[ur, "h"'] \arrow[drr, "\alpha"'] & & N_x(1) & & & \mathcal{Q}(-1) \\
& & N_x^2(-1)
\end{tikzcd}\]
specifically:
\begin{align*}
h &\colon \mathcal{P} \to \mathcal{X}, &
\iota &\colon f^*\mathcal{P} \to \mathcal{X}, &
a, b, \nu &\colon \mathcal{X} \to N_x, \\
c &\colon \mathcal{X} \to N_x(1), &
\alpha = (\alpha_0, \alpha_1)^t &\colon \mathcal{P} \to N_x^2(-1), &
t, g &\colon N_x \to N_y, \\
q = (q_0, q_1) &\colon N_y^2 \to \mathcal{Q}, &
\beta = (\beta_0, \beta_1) &\colon N_y^2 \to \mathcal{Q}(-1).
\end{align*}
We also write $t$ for the diagonal map $t^{\oplus 2} \colon N_x^2 \to N_y^2$ and its twists, and similarly for $g$ and for twists of $\beta_0$ and $q$. Define the composites
\[
p = (p_0, p_1)^t := (ah, bh)^t, \qquad (A, B)^t := f^*p - XY\, f^*\alpha, \qquad w_0 := a\iota, \qquad u := b\iota,
\]
so that $p \colon \mathcal{P} \to N_x^2$, $(A, B)^t \colon f^*\mathcal{P} \to N_x^2$, and $w_0, u \colon f^*\mathcal{P} \to N_x$. The diagram is equipped with a specified degree-$-1$ cochain whose differential is the left side minus the right side for each of the seven relations:
\begin{align*}
\textup{(r1)} &\quad ch = 0, &
\textup{(r2)} &\quad q_0 t a + q_1 t b = \beta_0 t c, \\
\textup{(r3)} &\quad \nu h = X \alpha_0, &
\textup{(r4)} &\quad q t \alpha = \beta t p, \\
\textup{(r5)} &\quad t c \iota = Y g\, f^* p_0, &
\textup{(r6)} &\quad t (a - \nu) \iota = g A, \\
\textup{(r7)} &\quad q_0 t b \iota + q_1 g B = 0.
\end{align*}
\end{definition}

To realize these diagrams (together with their homotopy-coherent relations) inside the derived category of a finite directed dg category over $\ZZ$, we use Beilinson's description of $\Dc(\PP^1_R)$ via the path category of the Kronecker quiver.

\begin{definition}\label{def:A0-A}
Let $\mathcal K$ be the integral path category on vertices $1,0$ with arrows $X,Y:1\to0$. Set $P_i=\cO(i)$ for $i=1,0$, and $P_*=\ZZ$ for a scalar block. Our covariant convention is
\[
 \mathcal K(i,j)=\Hom(P_j,P_i),\qquad
 U(i)=\RHom(P_i,U)=\mathbf R\Gamma(U(-i)).
\]
Thus the arrows act by multiplication by $X,Y$, and the representable $\mathcal K(i,-)$ corresponds to $P_i$. These coordinates give $\Dc(\PP^1_R)\simeq\Dc(\mathcal K_R)$ \cite{Bei78}. Start with the eight objects of
\[
\mathcal{K}_{\mathcal{P}} \sqcup \mathcal{K}_{\mathcal{X}} \sqcup \{x\} \sqcup \{y\} \sqcup \mathcal{K}_{\mathcal{Q}},
\]
ordered by blocks $\mathcal P<\mathcal X<x<y<\mathcal Q$. Let $\varpi$ denote the projection of the line to the base. Write each arrow as a map $\mathsf L(U)\to W$ from a functor on the source block to the target object. Write $\varpi_!U=\mathbf R\Gamma(U(-2))[1]$. Moving twists and constant pullbacks across the arrows gives the following table, component by component.
\[
\begin{array}{c|cccccccc}
 & h & \iota & a,b,\nu & c & \alpha_i & t,g & q_i & \beta_i\\ \hline
 \mathsf L & \id & f^* & \varpi_! & \varpi_!((-)(-1)) &
 \varpi_!((-)(1)) & \id & \varpi^* & (\varpi^*(-))(1)
\end{array}
.
\]
For each arrow take a finite cell bimodule $B_{\mathsf L}$ modeling
\[
 B_{\mathsf L}(j,i)=\RHom(P_j,\mathsf L P_i)
\]
with the actions given by precomposition and functoriality. Thus a twist by $d$ gives $\mathbf R\Gamma(\cO(i+d-j))$, pullback by $f$ gives $\mathbf R\Gamma(\cO(2i-j))$, and $\varpi_!((-)(d))$ gives $\mathbf R\Gamma(\cO(i+d-2))[1]$.

For a relation written between maps $\mathsf L(U)\to W$, take another such bimodule shifted by $[1]$. Explicitly the functors for (r1)--(r7), in order, are
\[
 \varpi_!((-)(-1)),\quad \id,\quad \varpi_!,\quad
 (-)(1),\quad \varpi_!((f^*(-))(-1)),\quad
 \varpi_! f^*,\quad f^* .
\]
If $B_{vu}$ is the sum of the arrow and shifted relation bimodules from block $u$ to block $v$, the morphisms from $i$ in $u$ to $j$ in $v$ are the sum over chains $u=u_0<\dots<u_r=v$ of
\[
 \big(B_{u_ru_{r-1}}\otimes_{u_{r-1}}\cdots
             \otimes_{u_1}B_{u_1u_0}\big)(j,i),
\]
using the block itself for length zero. Compose by concatenation. Extend the internal differentials by the derivation sending each shifted relation to the difference of its two paths, using chain representatives of the natural maps into the path bimodules. These representatives implement the geometric operations in the derived category. Their values on given chain models need only agree with the geometric composites up to homotopy.

Call this finite directed dg category $\mathcal A_0$ the \emph{common category}. The \emph{pinned category} $\mathcal A=\mathcal A_0\langle\eta\rangle$ freely adjoins $\eta:x\to y$ in degree $-1$ with $d\eta=g-t$.

By diagrams with coefficients in a small $R$-linear dg category $\mathcal S$ we mean dg modules over $\mathcal A_{0,R}\otimes_R\mathcal S$, with objectwise quasi-isomorphisms inverted in their derived category. Use cofibrant models for derived products throughout. For diagrams $U,W$, a model of $\RHom(U,W)$ has the following graded terms, with mapping complexes taken in the indicated target blocks with coefficients:
\[
 \bigoplus_v\RHom(U_v,W_v)
 \ \oplus\!
 \bigoplus_{\rm arrows}\RHom(\mathsf L U_u,W_v)\langle1\rangle
 \ \oplus\!
 \bigoplus_{\rm relations}\RHom(\mathsf L U_u,W_v)\langle2\rangle .
\]
We call the last two kinds of entries \emph{arrow variations} and \emph{relation variations}. In degree $1$ they change arrows by degree-zero maps and their homotopies by degree-$-1$ maps. The differential adds the commutators with vertex maps and the Leibniz variation of each path to the internal differentials. A pin contributes another term of the last kind.
\end{definition}

Here are details of the model. The diagonal resolution with terms $\cO(-1)\boxtimes\cO(-1)$ and $\cO\boxtimes\cO$ gives generation by $P_1,P_0$ after twisting, and these have no higher mutual extensions. The pairing on the line gives $\varpi_!\dashv\varpi^*\dashv\mathbf R\Gamma$, as one checks on $P_1,P_0$. On a representable input and hence by resolutions on every input,
\[
 (B_{\mathsf L}\lotimes_u U)(j)\simeq\RHom(P_j,\mathsf L U).
\]
An action $B_{\mathsf L}\otimes_u U\to W$ thus specifies the required map. The entries are perfect over $\ZZ$, so Lemma~\ref{lem:dg-standard} supplies the cell models. Compositions use tensors of these models, and the relation maps lift to chain maps from the cell sources. Their shifted actions specify the nullhomotopies. In particular, if $r$ denotes the difference of two paths, an action of the relation cell is a cochain $h_r$ with $dh_r=r$ on the chosen models. Even when the original bundle maps satisfy the relation strictly, its transferred representative $r$ can be a nonzero boundary.

For the mapping formula use the relative resolution of the tensor category \cite[Proposition~3.7(b)]{Kel11}. Writing $H$ for the union of the blocks, $B_*$ for the generating bimodules and $A_*=\mathcal A_0$, its graded presentation is
\[
 A_*\otimes_H B_*\otimes_H U\longrightarrow A_*\otimes_H U
 \longrightarrow U,\qquad
 1\otimes b\otimes v\longmapsto b\otimes v-1\otimes bv .
\]
Each word telescopes to its action on $U$, and the leading word in the first term determines its last generator uniquely. This proves exactness and injectivity on the left. For the differential on $1\otimes b\otimes v$, replace each word $b_r\cdots b_1$ of $db$ by
\[
 \sum_{i=1}^r b_r\cdots b_{i+1}\otimes b_i\otimes b_{i-1}\cdots b_1v
\]
and add $(-1)^{|b|}1\otimes b\otimes dv$. Telescoping makes the first arrow a chain map, so injectivity also gives square zero. Taking the cone of this arrow on cofibrant block inputs and mapping into $W$ gives the stated formula, since relation boundaries involve only earlier arrows.

We next describe the modules associated to powers of $z$.

\begin{definition}\label{def:weights}
For each integer $n \ge 0$, define the \emph{weight-$n$ module} $L_n \in \Dc(\mathcal{A}_R)$ by setting $N_x = N_y = R$, $t = g = 1$, $\eta = 0$,
\[
\mathcal{P} = \cO(-n), \qquad \mathcal{Q} = \cO(n), \qquad \mathcal{X} = \cO(-n) \oplus \cO(1),
\]
taking $h \colon \cO(-n) \to \mathcal{X}$ to be the inclusion of the first summand, $c \colon \mathcal{X} \to \cO(1)$ to be the projection onto the second summand, $(a, b) = (X^n, Y^n)$ on $\cO(-n)$ and $0$ on $\cO(1)$, $\nu = 0$, $q = (-Y^n, X^n)$, $\alpha = 0$, $\beta = 0$, and
\[
\iota = (X^n, Y X^{2n})^t \colon f^*\cO(-n) = \cO(-2n) \longrightarrow \cO(-n) \oplus \cO(1).
\]
All seven relations {\upshape(r1)}--{\upshape(r7)} hold strictly as bundle maps, with zero geometric nullhomotopies. Strictness of the weight data refers to this geometric description.

To realize $L_n$ over $\ZZ$, choose finite cell models for the line blocks, take the scalar blocks literally and represent the displayed arrows by cycles, keeping $t=g=1$ and $\eta=0$. For a relation from block $u$ to block $v$ put
\[
 C_r=\Hom^\bullet_v(B_{\mathsf L}\otimes_u L_{n,u},L_{n,v}),
 \qquad [r]=0\ \text{in } H^0 C_r,\qquad H^{-1}C_r=0 .
\]
The bundle identity gives $[r]=0$ by adjunction. Negative cohomology vanishes because in the geometric coordinates $C_r$ computes derived Hom between bundles in degree zero. Choose $h_{r,n}\in C_r^{-1}$ with $dh_{r,n}=r$. These cochains can be nonzero.

Two choices differ by a boundary. If the arrow cycles change by homotopies, first transport $h_{r,n}$ by the induced homotopy of the paths. The remaining difference is again a boundary, so the interval construction in Definition~\ref{def:successor} compares the actions.

To compare different cofibrant line block models, use the mapping cylinder of a homotopy equivalence representing the identity of the bundle at each such block. Both inclusions split with contractible complements. Extend the actions by zero on these complements, using the retractions at the inputs. The resulting arrow maps on the cylinders represent the same classes, so the same argument applies.

Each $L_n$ is defined over $\ZZ$, and we write $L_n$ as well for its restriction to $\mathcal{A}_0$ and its base change to any commutative ring $R$.
\end{definition}

The following brief computation explains the geometric meaning of the relations on $L_n$.

\begin{example}\label{ex:graph-of-zn}
In Definition~\ref{def:weights}, the map $p = (X^n, Y^n)^t \colon \cO(-n) \to \cO^2$ is the pullback of the tautological line subbundle along $[X:Y]\mapsto[X^n:Y^n]$. In the fiber of $\cO^2$ over $[1:z]$ it selects the line $[1:z^n]$. The quotient map is $q=(-Y^n,X^n)$. With $\alpha = \beta = 0$ and $t = g = 1$, relations {\upshape(r5)}--{\upshape(r7)} express the identity $H(z^2) = H(z)^2$ for $H(z) = z^n$: relation {\upshape(r6)} gives $a\iota = X^{2n} = f^*p_0$, relation {\upshape(r5)} gives $c\iota = Y X^{2n} = Y f^*p_0$, and relation {\upshape(r7)} reads
\[
q_0 b \iota + q_1 f^*p_1 = -Y^n (Y^n X^n) + X^n Y^{2n} = 0.
\]
The extra summand $\cO(1)$ of $\mathcal{X}$ and the auxiliary maps $\alpha, \beta, \nu$ record the first-order jet data needed so that the successor functor in Definition~\ref{def:successor} becomes invertible on an open subcategory without altering the strict modules $L_n$.
\end{example}

When $t$ is invertible and the horizontal sequences are distinguished triangles, a cone and a restriction quasi-isomorphism recover $\mathcal X$ and $\nu$.

\begin{lemma}\label{lem:normal-form}
Consider a diagram as in Definition~\ref{def:p1-diagram} over a commutative ring $R$ (or with coefficients in $\Dc(\mathcal{S})$) such that $t$ is an isomorphism (identify $N_x$ with $N_y$ via $t$) and both sequences
\[
\mathcal{P} \xrightarrow{\ h\ } \mathcal{X} \xrightarrow{\ c\ } N_x(1)
\qquad\text{and}\qquad
\mathcal{P} \xrightarrow{\ p\ } N_x^2 \xrightarrow{\ q\ } \mathcal{Q},
\]
equipped with their null-composites coming from {\upshape(r1)} and {\upshape(r2)}, are distinguished triangles in $\Dc(\PP^1_R)$. Then:
\begin{enumerate}[label={\upshape(\alph*)}]
\item there is a canonical distinguished triangle
\[
\mathcal X\xrightarrow{(a,b,c)^t}N_x^2\oplus N_x(1)
 \xrightarrow{(q,-\beta_0)}\mathcal Q\longrightarrow\mathcal X[1]
\]
in which $h$ is the lift of $(p,0)^t$ defined by the graph nullhomotopy,
\item restriction along $h$ induces a quasi-isomorphism on derived mapping complexes into $N_x$, under which $\nu$ lifts $X\alpha_0$ with the homotopy in {\upshape(r3)},
\item with the triangle in (a) fixed, giving $\iota \colon f^*\mathcal{P} \to \mathcal{X}$ together with the nullhomotopies for {\upshape(r5)}, {\upshape(r6)}, and {\upshape(r7)} is equivalent to giving morphisms $w_0, u \colon f^*\mathcal{P} \to N_x$ together with nullhomotopies of
\[
d_0 := q_0 w_0 + q_1 u - Y \beta_0 g\, f^*p_0, \qquad
d_1 := q_0 u + q_1 g B, \qquad
\ell_0 := w_0 - \nu \iota - g A.
\]
\end{enumerate}
\end{lemma}

\begin{proof}

We work in the dg enhancements, so a map into the first term of a distinguished triangle is specified by a map into the second and a path from its composite to zero. Let $D$ denote the first term of the distinguished triangle $D \to N_x^2 \oplus N_x(1) \xrightarrow{(q, -\beta_0)} \mathcal{Q} \to D[1]$. Projection to the last summand gives a distinguished triangle
\[
\mathcal P\longrightarrow D\longrightarrow N_x(1)\longrightarrow\mathcal P[1]
\]
by pulling back $q$ along $\beta_0$, using the graph triangle. Relation (r2) gives the comparison $\mathcal X\to D$ with components $(a,b,c)$. On the first terms it is the identity of $\mathcal P$ by the prescribed path for $qp$, obtained by restricting (r2) along $h$ and using (r1). It is also the identity on $N_x(1)$, hence an equivalence. Conversely the pullback gives the components and (r2), and lifting $p$ with its path gives $h$ and (r1). The universal property of the pullback identifies these constructions including their homotopies.

The derived sections of $\cO(-1)$ vanish. By adjunction this gives
\[
 \RHom_{\PP^1_R}(N_x(1),N_x)=0
\]
also with coefficients. Restriction along $h$ thus induces an equivalence of mapping complexes into $N_x$, proving (b).
By (a), a map $\iota$ is a triple $(w_0,u,v)$ with a path from $q_0w_0+q_1u-\beta_0v$ to zero. Relation (r5) identifies $v$ with $Yg f^*p_0$, so eliminating $v$ with this path leaves the path for $d_0$. This constructs $\iota$ before imposing $\ell_0$. The two remaining paths are exactly (r7) and (r6).
\end{proof}

\subsection{Open charts and the successor functor}\label{subsec:successor}

We now cut out the open subcategories of diagrams on which the successor functor will restrict to an equivalence.

\begin{definition}\label{def:open-subcats}
Consider diagrams in $\Dc(\mathcal{A})$ satisfying the hypotheses of Lemma~\ref{lem:normal-form} together with the invertibility conditions that $p_0$ and $q_1$ are isomorphisms at $0$, while $p_1$ and $q_0$ are isomorphisms at $\infty$. Trivialize twists by $Y$ at $\infty$ and by $X$ at $0$. Identifying $N_x$ with $N_y$ via $t$, normalize the restrictions at $\infty$ so that $p_1|_\infty = 1$ and $q_0|_\infty = -1$, and normalize at $0$ so that $p_0|_0 = q_1|_0 = 1$. At $\infty$, the graph triangle gives $\varrho := p_0|_\infty = q_1|_\infty$, the map $(b, c)$ identifies $\mathcal{X}|_\infty$ with $N_x \oplus N_x$, and since $\nu h = X\alpha_0$ vanishes at $\infty$, we may write $\nu|_\infty = \kappa c$ for a unique endomorphism $\kappa$ of $N_x$. In these coordinates $\beta_0|_\infty$ denotes $(-q_0t)^{-1}\beta_0t$ at $\infty$, using $Y$ to identify $\cO(-1)|_\infty$ with $R$. Put
\[
\tau_1 := 1 + \beta_0|_\infty + \kappa, \qquad
\tau_2 := \tau_1 - \varrho, \qquad
\tau_3 := (f^*p_0)|_0 - u|_0.
\]
Let $\mathcal{U} \subset \Dc(\mathcal{A})$ be the full subcategory of objects satisfying all invertibility conditions above and in which $\tau_1$ is an isomorphism. Let $\mathcal{V} \subset \mathcal{U}$ be the full subcategory in which $\tau_2$ and $\tau_3$ are also isomorphisms. We call these full subcategories \emph{charts}. In Theorem~\ref{thm:predecessor} we invert $\tau_2,\tau_3$ to solve the endpoint equations at $\infty,0$ respectively. Define $\mathcal{U}_0$ and $\mathcal{V}_0$ inside $\Dc(\mathcal{A}_0)$ by the exact same conditions, and make the same definitions with coefficients in any small dg category $\mathcal{S}$.

On $L_n$ we have $\tau_1=1$ and $\varrho=u|_0=\delta_{n0}$. Thus $L_n\in\mathcal U$ for every $n$, and for $R\ne0$ it belongs to $\mathcal V$ exactly when $n\ge1$.
\end{definition}

We spell out why all four subcategories are right orthogonals to finite lists of perfect objects. To \emph{test} a map means to require its cone to vanish. First test $t$, the four endpoint maps, and the two maps
\[
 \cone(h)\longrightarrow N_x(1),\qquad
 \cone(p)\longrightarrow\mathcal Q .
\]
For the second use $qt$ and the nullhomotopy obtained from (r2) on $h$ and (r1). These maps exist before inverting $t$. For each comparison require the derived sections of its cone in twists $-1,0$ to vanish.

At $\infty$ trivialize by $Y$ and use the following maps, defined on every diagram, for $i=0,1$:
\[
 \Upsilon_i=\left.\binom{tb}{q_0t(c+\nu)-\beta_0tc+i q_1tc}\right|_\infty
 \colon\mathcal X|_\infty\longrightarrow N_y\oplus\mathcal Q|_\infty .
\]
Once the preceding tests hold, $bh=p_1$ is invertible there and $ch\simeq0$. Thus $(b,c)$ is an equivalence by the first triangle. In these coordinates (r3) gives $\nu=(0,\kappa)$, where $\kappa=\nu(b,c)^{-1}\binom01$. Identify the two target factors with $N_x$ by $t$ and $-q_0t$, respectively. The graph path gives $(-q_0t)^{-1}q_1t=p_0p_1^{-1}=\varrho$, so
\[
 \Upsilon_i\ \sim\
 \begin{pmatrix}1&0\\0&-(1+\beta_0|_\infty+\kappa-i\varrho)\end{pmatrix}
\]
with the entry $\beta_0|_\infty=(-q_0t)^{-1}\beta_0t$. Hence $\Upsilon_0$ tests $\tau_1$. For the smaller chart add $\Upsilon_1$ and the unnormalized map $(f^*p_0-u)|_0$ from $(f^*\mathcal P)|_0$ to $N_x$. This uses no inverse in forming any test.

Indeed vertex evaluations are represented by the covariant representables. Point restriction at $a=0,\infty$ is computed by
\[
 \mathbf R\Gamma(\mathcal W(-1))\xrightarrow{s_a}\mathbf R\Gamma(\mathcal W)
 \longrightarrow \mathcal W|_a\longrightarrow\mathbf R\Gamma(\mathcal W(-1))[1],
 \qquad (s_0,s_\infty)=(Y,X).
\]
Here $\mathcal W$ is any line diagram component. The other operations use the perfect cells of Definition~\ref{def:A0-A}. Thus a test is a map $\RHom(P,-)\to\RHom(Q,-)$ represented by $Q\to P$ between perfect objects. Its \emph{test cone} is $\cone(Q\to P)$. Invertibility means right orthogonality to this object in all degrees. Killing the test cones gives the homological dg localizations
\cite[Proposition~4.6(ii)]{Dri04}, \cite[Theorems~4.8 and~4.11]{Kel06}. With coefficients pair the same cones with each representable of the coefficient category.

To multiply a graph by $z = Y/X$, we shift $\mathcal{P}$ and $\mathcal{Q}$ by opposite twists and scale the remaining data by explicit monomials in $X$ and $Y$.

\begin{definition}\label{def:successor}
Write $\mathcal D=\mathcal A_{0,R}$ or $\mathcal A_R$. Denote by $q_{\mathcal U}:\mathcal D\to D_{\mathcal U}$ and $q_{\mathcal V}:\mathcal D\to D_{\mathcal V}$ the localizations whose restriction functors have essential images $\mathcal U,\mathcal V$, respectively. For $\mathcal D=\mathcal A_{0,R}$ these mean $\mathcal U_0,\mathcal V_0$. We call a module \emph{local} for a localization if it belongs to this essential image. Our input is the diagram
\[
 N(i,j)=D_{\mathcal U}(j,q_{\mathcal U}i)
 \quad\text{in }\Dc(\mathcal D\otimes_R D_{\mathcal U}^{\op}).
\]
For fixed $j$, the column $N(-,j)$ is the restriction of a representable and hence local for $q_{\mathcal U}$. Perform the following operations in right $D_{\mathcal U}$-modules, using Lemma~\ref{lem:normal-form} with these coefficients. We identify the roots along $t$ in the formulas.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Keep the root diagram $N_x,N_y,t,g$ and the pin $\eta$ when present.
\item Set $\mathcal{P}' := \mathcal{P}(-1)$ and $\mathcal{Q}' := \mathcal{Q}(1)$, and define
\[
p' := (X p_0, Y p_1)^t, \quad q' := (Y q_0, X q_1), \quad \alpha' := (X \alpha_0, Y \alpha_1)^t, \quad \beta' := (Y \beta_0, X \beta_1),
\]
multiplying the nullhomotopies of $qtp$ and {\upshape(r4)} by $XY$.
\item Take $\mathcal X'=\cone((q',-\beta'_0))[-1]$ with source $N_x^2\oplus N_x(1)$ for the cone map. Lift $(p',0)^t$ using the new graph homotopy to get $h'$. Lift $X\alpha'_0$ along the restriction quasi-isomorphism in Lemma~\ref{lem:normal-form}(b) to get $\nu'$ and (r3). Let $j\colon\mathcal X(-1)\to\mathcal X'$ be the cone map induced by $\operatorname{diag}(X,Y,X)$ on the source and $XY$ on the target.
\item To compare $\nu'j$ with $X\nu(-1)$, use the map of extension triangles
\[
\begin{tikzcd}
 \mathcal P(-1)\arrow[r,"h(-1)"]\arrow[d,equal]&
 \mathcal X(-1)\arrow[r,"c(-1)"]\arrow[d,"j"]&
 N_x\arrow[r]\arrow[d,"X"]&\mathcal P(-1)[1]\arrow[d,equal]\\
 \mathcal P'\arrow[r,"h'"]&\mathcal X'\arrow[r,"c'"]&N_x(1)\arrow[r]&\mathcal P'[1].
\end{tikzcd}
\]
The graph homotopy in the first square has multiplier $XY$. For exactness of the new graph, used here to identify the bottom triangle, we need only the formulas in (b), as shown in Lemma~\ref{lem:successor-props}(a). Write $C(\mathcal W)=\RHom(\mathcal W,N_x)$ on the line with the right $D_{\mathcal U}$-action. The two (r3) homotopies compare the restrictions of $\nu'j$ and $X\nu(-1)$ to $X^2\alpha_0$. Their difference thus defines a relative cycle in
\[
 \cone\big(C(\mathcal X(-1))\to C(\mathcal P(-1))\big)[-1]
 \simeq C(N_x)\xrightarrow[\sim]{\ev_\infty}
 \REnd_{D_{\mathcal U}^{\op}}(N_x).
\]
The last equivalence uses $\mathbf R\Gamma(\cO)=R$. The composite evaluates on the second summand in the $(b,c)$ splitting at $\infty$. There $j=\operatorname{diag}(1,0)$ and $X=0$, so choose the zero nullhomotopy of the evaluated cycle in these coordinates. Lift it through this quasi-isomorphism, including a comparison with zero on that summand. This specifies
\[
 dH=\nu'j-X\nu(-1),\qquad H=(H_b,H_c)\text{ at }\infty,\qquad H_c|_\infty\simeq0
\]
relative to the prescribed (r3) homotopies.
\item Set $\iota'=j\iota(-1)X$ on $(f^*\mathcal P)(-2)$, so $w'_0=X^2w_0$ and $u'=XYu$. For the homotopies of $d_0,d_1,\ell_0$ use
\[
 X^2Y h_{d_0},\qquad XY^2 h_{d_1},\qquad X^2 h_{\ell_0}-H\iota(-1)X ,
\]
where $dh_v=v$ for the original data.
\end{enumerate}

Denote the resulting bimodule by $K$. More explicitly, compute the operations on projective cell resolutions. For a restriction map $r\colon C\to D$ of mapping complexes, a lift of a cycle $b$ with its comparison is a pair
\[
 a\in Z^0 C,\quad s\in D^{-1},\qquad ds=r(a)-b .
\]
For $r$ a quasi-isomorphism this system is solvable and the complex of differences $\cone(r)[-1]$ is acyclic. Use this prescription also for inverse equivalences of coordinates. All lifts are made with the right action present. In the free attachments of Definition~\ref{def:A0-A} the cycles give the arrow actions and the cochains give the relation actions. Concretely one takes cofibrant vertex modules and represents each arrow on its cell source, then each relation homotopy on its own cell source. This realizes the formulas as a dg module over the tensor product.

To see that two choices of lifts give isomorphic bimodules $K$, compare the resulting actions on the same cofibrant vertex models. The acyclic difference complexes above supply homotopies of the arrows and comparisons of the relation homotopies. Use the interval algebra $I$ with orthogonal idempotents $e_0+e_1=1$, one degree-one element $v=e_0ve_1$, and $de_1=-de_0=v$. For an arrow change $a_1-a_0=dk$ the cycle
\[
 a_0\otimes e_0+a_1\otimes e_1-k\otimes v
\]
acts on the vertex modules tensored with $I$, using left multiplication in $I$. Products give the telescoping homotopy for a composite. For a relation whose value on these cycles is $b_0e_0+b_1e_1+lv$, the equation for its action is
\[
 d(s_0e_0+s_1e_1+uv)=b_0e_0+b_1e_1+lv
 \quad\Longleftrightarrow\quad
 ds_i=b_i,\qquad du=l-s_0+s_1 .
\]
Thus one transports $s_0$ by the composite homotopy, and a comparison of homotopies supplies $u$. Both endpoint projections are module quasi-isomorphisms since $I\to R$ is one at either end. Thus the module over the interval gives quasi-isomorphisms $K^{(0)}\leftarrow K^I\to K^{(1)}$ respecting the right action.

The \emph{successor} is the enhanced functor
\[
 \sigma_{\mathcal S}(M)=K\lotimes_{D_{\mathcal U}}M,
 \qquad M\in\Dc(D_{\mathcal U}\otimes_R\mathcal S).
\]
For instance tensoring with a fixed cofibrant bimodule model on cofibrant inputs gives a dg functor, acting on homogeneous maps by $1\otimes v$ with the tensor sign.
\end{definition}

We verify that $\sigma$ is well defined, maps $\mathcal{U}$ into $\mathcal{V}$, and increments the weight index of $L_n$.

\begin{lemma}\label{lem:successor-props}
The bimodule in Definition~\ref{def:successor} has the following properties.
\begin{enumerate}[label={\upshape(\alph*)}]
\item $\sigma$ preserves exactness of the graph triangle $\mathcal{P} \xrightarrow{p} N_x^2 \xrightarrow{q} \mathcal{Q}$ (with $t$ inverted).
\item The relative homotopy $\nu'j\simeq X\nu$ of Definition~\ref{def:successor} induces $\kappa'\simeq\kappa$ at $\infty$.
\item $\sigma$ is exact, preserves arbitrary direct sums, is natural in the coefficient category, and maps $\mathcal{U}$ into $\mathcal{V}$ (and $\mathcal{U}_0$ into $\mathcal{V}_0$).
\item $\sigma(L_n) \cong L_{n+1}$ for every integer $n \ge 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Away from the points $0$ and $\infty$ the graph changes by isomorphisms. At these points the new graphs, in the normalized coordinates, are
\[
 N_x\xrightarrow{\binom10}N_x^2\xrightarrow{(0,1)}N_x,\qquad
 N_x\xrightarrow{\binom01}N_x^2\xrightarrow{(-1,0)}N_x .
\]
Let $\mathcal L=\cone(\cone(p')\to\mathcal Q')$ using the new graph homotopy. On either affine chart with coordinate $v=z$ or $X/Y$ we have
\[
 \mathcal L\xrightarrow{v}\mathcal L\longrightarrow\mathcal L|_{v=0}\longrightarrow\mathcal L[1],
 \qquad\mathcal L|_{v=0}=0,\qquad\mathcal L[v^{-1}]=0 .
\]
Since $v$ acts invertibly on cohomology, $\mathcal L=0$, also for unbounded inputs. This proves the graph assertion used for the extension triangles in Definition~\ref{def:successor}.

(b) Put $\varepsilon=X/Y$ on $2\infty$, where $\varepsilon^2=0$. The splittings persist since the two layers of $(\varepsilon)\subset R[\varepsilon]/(\varepsilon^2)$ are copies of $R$ over the reduced point. Thus
\[
 j=\begin{pmatrix}1&0\\0&\varepsilon\end{pmatrix},\qquad
 (\nu'j-X\nu)\binom01=\varepsilon(\kappa'-\kappa).
\]
For the constant summands the mapping complex on $2\infty$ is $C_*\oplus\varepsilon C_*$ by extension and restriction of scalars, where $C_*=\REnd_{D_{\mathcal U}^{\op}}(N_x)$. Thus $H_c=H_c^{(0)}+\varepsilon H_c^{(1)}$. The construction fixes a nullhomotopy of $H_c^{(0)}$, and $dH_c^{(1)}=\kappa'-\kappa$.

(c) The cone formula for $j$ multiplies the path defining $\iota$ by $XY$ before the extra $X$. In particular, writing $d$ for the mapping differential and orienting $dH=\nu'j-X\nu$, we get
\[
 \begin{aligned}
 (A',B')&=(X^2A,Y^2B),& c'\iota'&=X^2c\iota,\\
 d'_0&=X^2Yd_0,&d'_1&=XY^2d_1,\\
 \ell'_0&=X^2\ell_0-d(H\iota(-1)X).
 \end{aligned}
\]
Thus the last homotopy is $X^2$ times the old one minus $H\iota(-1)X$. The endpoint units persist, and
\[
 \beta'_0|_\infty=\beta_0|_\infty,\quad
 \varrho'=u'|_0=0,\quad \tau'_1=\tau'_2=\tau_1,\quad\tau'_3=1 .
\]
Consequently $K$ is local on the left. Set
\[
 K_+=D_{\mathcal V}\lotimes_{\mathcal D}K,\qquad q_{\mathcal V}^*K_+\simeq K .
\]
Tensor is exact and preserves coproducts. Since $N\lotimes_{D_{\mathcal U}}M\simeq q_{\mathcal U}^*M$, tensoring the construction computes the stated formulas on $M$. The geometric operations use fixed cell kernels. Associativity of tensor and its compatibility with cones carry each comparison to the corresponding comparison on $M$. Acyclicity of the difference complexes identifies the lifts, including their homotopies.

In particular write $D_{\mathcal U,0}\to D_{\mathcal U}$ for the map from the common to the pinned localization. It exists since the pinned tests are induced from the common tests. The kernels constructed for $\mathcal A_{0,R}$ and $\mathcal A_R$ satisfy the comparison
\[
 K_{\mathrm{pin}}|_{\mathcal A_{0,R}}
 \simeq K_{\mathrm{common}}\lotimes_{D_{\mathcal U,0}}D_{\mathcal U}.
\]
Indeed extension of scalars on the right takes the common input to the restriction of the pinned diagonal. It commutes with all the displayed operations, and the comparison of lifts above gives the equivalence. On the pinned input the degree-$-1$ map $\eta:N_x\to N_y$ already satisfies $d\eta=g-t$. Since $N_x,N_y,t,g$ are unchanged, the very same map gives the pin on the output.

(d) Compute the arrow classes on the split bundles of Definition~\ref{def:weights}. For $L_n$ we have $\beta_0=0$, so the graph triangle identifies the first summand of $\mathcal X$ with the kernel of $q$. Likewise the kernel of $q'$ is $\cO(-n-1)$ via $p'$. Since $\operatorname{diag}(X,Y)p(-1)=p'$, we get $j=\operatorname{diag}(1,X)$ in these splittings. Also $\nu'=0$ by restriction along $h'$. Thus
\[
 p'=(X^{n+1},Y^{n+1})^t,\quad q'=(-Y^{n+1},X^{n+1}),\qquad
 \iota'=(X^{n+1},YX^{2n+2})^t .
\]
These are the arrow classes for $L_{n+1}$. The vanishing of $H^{-1}C_r$ in Definition~\ref{def:weights} identifies the transported relation homotopies with the chosen ones up to comparison, giving $\sigma(L_n)\simeq L_{n+1}$.
\end{proof}

\subsection{Morphisms between weight modules}\label{subsec:mapping-table}

Before proving that $\sigma$ is an equivalence onto $\mathcal{V}$, we compute the derived morphism complexes between all pairs of weight modules over both $\mathcal{A}_0$ and $\mathcal{A}$.

\begin{proposition}\label{prop:mapping-table}
For every commutative ring $R$ and all integers $m, n \ge 0$, the cohomology $H^*\RHom(L_m, L_n)$ is free over $R$, of rank one in each degree listed in the following table and zero in all other degrees:
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & over $\mathcal{A}_{0,R}$ & over $\mathcal{A}_R$ \\
\midrule
$m = n$ & $0, 1$ & $0$ \\
$m \ne n$ & none & $2$ \\
\bottomrule
\end{tabular}
\end{center}
For $m = n$, the degree-$1$ generator over $\mathcal{A}_{0,R}$ is the variation of $g - t$. For $m \ne n$, the degree-$2$ generator over $\mathcal{A}_R$ is the $\eta$-slot.
\end{proposition}

\begin{proof}
Work first over $\mathcal A_{0,R}$ on cofibrant block models. We view a graded-split extension $0\to L_n\to E\to L_m\to0$ as a block upper-triangular dg diagram $\left(\begin{smallmatrix}L_n&*\\0&L_m\end{smallmatrix}\right)$. At a block $v$, on an arrow $a_*:u\to v$ and on a relation $r$ with homotopy $h_r$ its matrices are
\[
 d_{E_v}=\begin{pmatrix}d_{n,v}&\gamma_v\\0&d_{m,v}\end{pmatrix},
 \quad E(a_*)=\begin{pmatrix}a_{*,n}&\delta a_*\\0&a_{*,m}\end{pmatrix},
 \quad E(h_r)=\begin{pmatrix}h_{r,n}&k_r\\0&h_{r,m}\end{pmatrix}.
\]
The off-diagonal entries have degrees $1,0,-1$, respectively. With $d$ the internal mapping differential the equations are
\[
 \begin{aligned}
 d\gamma_v&=0,&
 d(\delta a_*)&=a_{*,n}\mathsf L(\gamma_u)-\gamma_v a_{*,m},\\
 dk_r&=\delta r-\gamma_v h_{r,m}-h_{r,n}\mathsf L(\gamma_u),&
 \delta(v_2v_1)&=v_{2,n}\delta v_1+\delta v_2\,v_{1,m}
 \end{aligned}
\]
for degree-zero paths, with the indicated functors applied to the inputs. These are the degree-$1$ cycle equations of Definition~\ref{def:A0-A}. The same blocks in total degree $j$ have degrees $j,j-1,j-2$ with the shift signs.

\medskip\noindent\textbf{Comparison with bundle extensions.}
We justify computing the entire complex in the strict geometric coordinates. For bundles use the two affine opens $X\ne0$, $Y\ne0$ and the complex
\[
 \check C(U,W)=
 \left[
 \bigoplus_{i=0,1}\Gamma(O_i,U^\vee\otimes W)
 \xrightarrow{\ d\ }
 \Gamma(O_0\cap O_1,U^\vee\otimes W)
 \right]
\]
in degrees $0,1$, where $O_0,O_1$ denote the opens and the arrow sends $(s_0,s_1)$ to $s_1-s_0$ on the intersection. At a scalar vertex use ordinary Hom in degree zero. Form the three columns of Definition~\ref{def:A0-A} in the original geometric types, before moving twists or constant targets by adjunction. Use these \v Cech complexes with vertical signs $-,+,-$ and horizontal maps
\[
 (\lambda_v)_v\longmapsto
 (\lambda_v a_{*,m}-a_{*,n}\lambda_u)_{a_*},
 \qquad
 (\delta a_*)_{a_*}\longmapsto(\delta r)_r .
\]
Twists and $f^*$ act on the indicated entries, and scalar maps pull back to constant maps. Both opens are preserved by $f$. The horizontal composite is zero by the strict bundle identities.

In either model set the two root vertex entries to zero and first omit the relation column. Denote this complex by $C_{\rm ar}$ and the unshifted sum of relation complexes by $C_{\rm rel}$. The cohomology of each individual entry agrees in the two models by the block equivalences and adjunctions. We claim
\[
 C_{\rm ar}\simeq H^1(C_{\rm ar})[-1],\qquad
 C_{\rm rel}\simeq H^0(C_{\rm rel}).
\]
Indeed the relation bundles are sums of $\cO(j)$ with $j\ge-1$. A degree-zero map commuting with all arrows and zero at the roots vanishes on $\mathcal X,\mathcal P,\mathcal Q$ by injectivity of $(a_n,b_n,c_n)^t$ and $h_n$ and surjectivity of $q_m$.

Only $h,\iota$ can contribute first cohomology in the unshifted arrow complexes. The map from first cohomology of the vertices onto these two groups contains the triangular block
\[
 \begin{pmatrix}1&0\\ X^m&YX^{2m}\end{pmatrix}:
 \begin{matrix}H^1(\cO(m-n))\\ \oplus\, H^1(\cO(-n-1))\end{matrix}
 \longrightarrow
 \begin{matrix}H^1(\cO(m-n))\\ \oplus\, H^1(\cO(2m-n))\end{matrix}
\]
from the first row of maps $\mathcal X_m\to\mathcal X_n$. Multiplication by $YX^{2m}$ is surjective on $H^1$ since the cokernel sheaf is supported on a divisor finite over $R$. Thus $H^2(C_{\rm ar})=0$. The two-column cohomology sequence proves the claim.

In both models $H^1(C_{\rm ar})$ classifies extensions of the bundles with lifts of all arrows, with fixed ends and chosen splittings at $x,y$. In the \v Cech model take $\gamma_v=s_{v,1}-s_{v,0}$ for local splittings $s_{v,i}$ and the upper-right entries in those splittings. For the block model, $\gamma_v$ gives a distinguished triangle
\[
 L_{n,v}\longrightarrow E_v\longrightarrow L_{m,v}\longrightarrow L_{n,v}[1].
\]
In geometric coordinates its middle term is a bundle extension, since the quotient is locally free. For an arrow the equation for $\delta a_*$ compares the two induced extension classes. Equality of these classes is precisely the condition for a map of extensions, by pushout and pullback.

More explicitly, with the vertex extensions fixed, two cochain solutions differ modulo arrow boundaries by a class in
\[
 H^0\RHom(\mathsf L L_{m,u},L_{n,v}).
\]
Under adjunction a class $b$ changes the middle arrow by
\[
 E_u\xrightarrow{\rm quotient}L_{m,u}\xrightarrow{b}L_{n,v}
 \xrightarrow{\rm inclusion}E_v
\]
with the geometric functors applied at the two ends. These changes act freely and transitively on geometric lifts by exactness. Thus the comparison on lifts is bijective.

Changing $\gamma_v$ by a boundary changes the triangular splitting. The remaining degree-zero vertex cycles act by the corresponding extension automorphisms, so the identification descends modulo all boundaries. It is $R$-linear by pushout along scalar maps and the description of addition by direct sum, diagonal pullback and pushout along addition.

Now restore the relations. The path difference $r(E)$ vanishes on the subobject and in the quotient, so it factors uniquely from quotient to subobject. This factor gives the connecting map on $H^1(C_{\rm ar})$ in both models. Indeed, taking the differential of a lift with zero relation variation gives
\[
 r(E)-d_{\rm tot}\operatorname{diag}(h_{r,n},h_{r,m})
 =
 \begin{pmatrix}
 0&\delta r-\gamma_v h_{r,m}-h_{r,n}\mathsf L(\gamma_u)\\
 0&0
 \end{pmatrix}.
\]
Here $d_{\rm tot}$ is the mapping differential from $\mathsf L E_u$ to $E_v$. By Definition~\ref{def:A0-A} the left side represents the geometric relation on the middle terms. Inserting a map $b$ as above is injective since the quotient is epic and the inclusion monic. Thus the corrected entry gives exactly the geometric factor. In the \v Cech model the local defects glue to that same map.

Writing $C_{\rm fix}$ for the complex with root vertex entries still zero, we have the distinguished triangle
\[
 C_{\rm rel}[-2]\longrightarrow C_{\rm fix}\longrightarrow C_{\rm ar}
 \xrightarrow{\ \partial\ } C_{\rm rel}[-1].
\]
By the two concentration statements, $\partial$ is determined by the map just computed. Finally the root entries give a distinguished triangle
\[
 C_{\rm fix}\longrightarrow C_{\rm full}\longrightarrow R^2
 \longrightarrow C_{\rm fix}[1].
\]
The last arrow is determined by its map to $H^1(C_{\rm fix})$ since $R^2$ is free. This group embeds in $H^1(C_{\rm ar})$, where the map changes the two root splittings in both models. Taking the two cones therefore identifies the full complexes in $\Dc(R)$. The argument includes the pin by adding $g-t$ to the relations.

\medskip\noindent\textbf{Reduction in geometric coordinates.}
We now use the \v Cech complex, so the diagonal relation homotopies are zero and $dk_r=\delta r$ for a degree-one cycle. In fact $k_r$ itself is zero in this degree, since $\check C^{-1}=0$. We retain the notation for the relation entries in the full complex, where they start in total degree $2$.

Both triangle conditions hold on $E$ since the comparison cones vanish on its ends. Use $t$ to identify the two roots. On the scalar complexes this cancels the difference of vertex maps against $\delta t$ via
\[
 R^2\longrightarrow R,\quad(\lambda_x,\lambda_y)\longmapsto\lambda_y-\lambda_x .
\]
This leaves the common scalar $\lambda$ and the variation $\delta g$ of $g-t$. We orient changes of splitting by target minus source. In these coordinates put $v_*=(a,b)^t$. The equations for (r1)--(r3) read
\[
 \begin{aligned}
 dk_1&=c_n\delta h+\delta c\,h_m,\\
 dk_2&=q_n\delta v_*+\delta q\,v_{*,m}-\delta\beta_0\,c_m,\\
 dk_3&=\delta\nu\,h_m-X\delta\alpha_0 .
 \end{aligned}
\]
In particular $k_2h_m$ is the graph homotopy variation for $q_n\delta p+\delta q\,p_m$, where $\delta p=v_{*,n}\delta h+\delta v_*\,h_m$.

To see precisely which variables cancel, fix $p,q,\beta$ and the graph homotopy. Put
\[
 D_n=\cone((q_n,0):\cO^2\oplus\cO(1)\to\mathcal Q_n)[-1].
\]
The variations of $(v_*,c)$ and $k_2$ are the components of a map into this cone, translated by the prescribed $\delta q,\delta\beta_0$. Changing $\mathcal X$ acts on these components by
\[
 \RHom(\mathcal X_m,\mathcal X_n)\longrightarrow\RHom(\mathcal X_m,D_n).
\]
This is a quasi-isomorphism by Lemma~\ref{lem:normal-form}(a), so its cone cancels the vertex and map variations together. In the resulting cone coordinates $h$ has entries $(p,ch,\text{path})$. Fixing $p$ and its graph path leaves just $ch$ and $k_1$, a cochain and its differential. Likewise the variations of $\nu$ and $k_3$ cancel by the quasi-isomorphism
\[
 h_m^*:\RHom(\mathcal X_m,\cO)\longrightarrow\RHom(\mathcal P_m,\cO).
\]
These are eliminations with the earlier data fixed, so the translated terms must be retained in subsequent equations. Finally (r5) eliminates the component $c\iota$ of $\iota$ with its homotopy. By Lemma~\ref{lem:normal-form}(c) the remaining components are $w_0,u$ and the paths for $d_0,d_1,\ell_0$.

Write $\mu = m + n$, and use subscripts on the graph data to indicate weights. With the root fixed, the graph contributes $\RHom(\mathcal{P}_m, \mathcal{Q}_n)$ in total degrees raised by one. To eliminate the $\mathcal Q$ vertex, combine $q$ and the graph homotopy into the comparison $\cone(p)\to\mathcal Q$. Changes of $\mathcal Q$ act by
\[
 \RHom(\mathcal Q_m,\mathcal Q_n)\longrightarrow\RHom(\cone(p_m),\mathcal Q_n).
\]
This is a quasi-isomorphism by the graph triangle for $L_m$. For $\mathcal P$ the corresponding change of basis $r$ acts on $p$ by $-p_n r$, the negative of the first map of the distinguished triangle
\[
\RHom(\mathcal P_m,\mathcal P_n)\xrightarrow{p_n\circ-}
\RHom(\mathcal P_m,\cO^2)\longrightarrow
\RHom(\mathcal P_m,\mathcal Q_n)\longrightarrow
\RHom(\mathcal P_m,\mathcal P_n)[1].
\]
Thus the graph coordinate is $C=q_n\delta p=-\delta q\,p_m$ locally, a section of $\cO(\mu)$. These equalities may be computed in local splittings of the triangles. The scalar change of basis at the root contributes $\lambda q_np_m$.

The diagonal $\alpha,\beta$ are zero, so their variations and the path in (r4) form the terms in degrees $1,2$ obtained by taking derived sections of
\[
 \cO(m-1)^2\oplus\cO(n-1)^2
 \xrightarrow{\ (\delta\alpha,\delta\beta)\mapsto q_n\delta\alpha-\delta\beta p_m\ } \cO(\mu-1).
\]
All these bundles have no higher cohomology. On $X=1$ the images of the monomials from the two $\delta\alpha$ entries cover rows $n,\ldots,\mu-1$ and $0,\ldots,m-1$, and those from $\delta\beta$ cover $0,\ldots,n-1$ and $m,\ldots,\mu-1$. Each row occurs exactly twice with unit coefficients. Equating the two expressions for the same polynomial in
$z^n\delta\alpha_0+\delta\beta_0=\delta\alpha_1-z^m\delta\beta_1$ gives all kernel coordinates
\[
\begin{aligned}
 \delta\alpha_0&=\sum_{i\le m} l_i z^{m-i},&
 \delta\alpha_1&=\sum_{i>n}l_i z^{\mu-i},\\
 \delta\beta_0&=\sum_{i>m}l_i z^{\mu-i},&
 -\delta\beta_1&=\sum_{i\le n} l_i z^{n-i},
\end{aligned}
\qquad 1\le i\le \mu .
\]

The variation of $\nu$ extends $X\delta\alpha_0$ by zero on $\cO(1)$ in the source splitting. Thus $\delta(\nu\iota)=X^{m+1}\delta\alpha_0$, and $\ell_0$ eliminates $\delta w_0$ with coefficient one. In $(d_0,d_1)$ the coefficient column of $\delta u$ is $(X^n,-Y^n)^t$. The sequence
\[
0\to\cO(2m)\xrightarrow{(X^n,-Y^n)^t}\cO(2m+n)^2
 \xrightarrow{(Y^n,X^n)}\cO(2\mu)\to0
\]
is exact and stays exact on sections. This leaves a section of $\cO(2\mu)$ in degree $2$. To compute it, restrict to $X=1$. For any local representative $(r_0,r_1)^t$ of $\delta p$, subtract $p_nr_0$ by changing the splitting of $\mathcal P$. This gives
\[
 \delta p=(0,r_1-z^nr_0)^t=(0,C)^t .
\]
Now $\delta q\,p_m=-C$ implies $\delta q=(-C,0)+b_*q_m$, since $q_m=(-z^m,1)$ generates the annihilator of $p_m$. A change of splitting of $\mathcal Q$ removes $b_*q_m$. In these trivializations we obtain
\[
\begin{aligned}
 \delta w_0&=\delta\alpha_0+\delta g-z\delta\alpha_0(z^2),\\
 \delta d_0&=-C-z^n\delta w_0+\delta u-z\delta\beta_0,\\
 \delta d_1&=-z^mC-z^n\delta u+z^{2m}\delta g+C(z^2)-z\delta\alpha_1(z^2).
\end{aligned}
\]
Globally $C$ is a section of $\cO(\mu)$, whereas a global second component of $\delta p$ would have degree at most $m$. We used $(0,C)^t$ solely on $X=1$, where the graph sequence splits and $f$ preserves the chart. The graph quotient and elimination of $\delta u$ commute with restriction by the displayed exact sequences. The lift of $X\delta\alpha_0$ used for $\delta\nu$ was chosen globally before restriction. A change of splitting acts on each zero relation by zero. Thus the local answer determines the global differential by injectivity of restriction on sections of $\cO(2\mu)$.

Writing $R[z]_{\le j}$ for polynomials of degree at most $j$, the complex in degrees $0,1,2$ is therefore
\[
 R\longrightarrow R[z]_{\le \mu}\oplus R^\mu\oplus R
 \longrightarrow R[z]_{\le 2\mu}.
\]
The first map sends $\lambda$ to $(\lambda(z^m-z^n),0,0)$. The second sends $(C,l,\delta g)$ to $z^n\delta d_0+\delta d_1$, namely
\[
\begin{aligned}
 C(z^2)&-(z^m+z^n)C(z)+z\big(z^{2n}\delta\alpha_0(z^2)-\delta\alpha_1(z^2)\big)\\
 &\quad-z^{2n}\delta\alpha_0(z)-z^{n+1}\delta\beta_0(z)+(z^{2m}-z^{2n})\delta g .
\end{aligned}
\]

Call this second differential $D_{m,n}$ and put $G=\delta g$. For $(m,n)=(1,0)$ we have $\delta\alpha_0=\delta\alpha_1=l_1$, $\delta\beta_0=0$. With coordinates $(C_0,C_1,l_1,G)$ and rows $1,z,z^2$, the complex is
\[
 R\xrightarrow{\left(\begin{smallmatrix}-1\\1\\0\\0\end{smallmatrix}\right)}
 R^4\xrightarrow{\begin{pmatrix}
 0&0&-1&-1\\
 -1&-1&0&0\\
 0&0&0&1
 \end{pmatrix}}R^3 .
\]
Pivot first on $G$ in the last row, then on $l_1$ in the first and $C_0$ in the middle. The remaining line $C_0=-C_1$, $l_1=G=0$ is the image of the first map.

For $m,n>0$ write $D=D_{m,n}(C,l,G)$. The extreme coefficients give successive unit pivots
\[
 ([z^0]D,[z^{2\mu}]D)=(C_0,C_{\mu}),\qquad
 ([z]D,[z^{2\mu-1}]D)\big|_{C_0=C_{\mu}=0}=(-l_{\mu},l_1).
\]
Indeed the odd powers in $z(z^{2n}\delta\alpha_0(z^2)-\delta\alpha_1(z^2))$ supply the latter two entries. These four rows involve only $C_0,C_{\mu},l_{\mu},l_1$, and the corresponding square block is triangular up to ordering with unit diagonal entries up to sign. Clearing these columns in the other rows leaves the submatrix obtained by setting the four inputs to zero. For $C=zC'$ and $l'_i=l_{i+1}$, $1\le i\le \mu-2$, the formulas for the smaller pair give
\[
 (\delta\alpha_0,\delta\alpha_1,\delta\beta_0,\delta\beta_1)
 =(\delta\alpha'_0,z\delta\alpha'_1,z\delta\beta'_0,\delta\beta'_1),\qquad
 D=z^2D_{m-1,n-1}(C',l',G).
\]
The remaining rows $2,\ldots,2\mu-2$ thus give the smaller matrix, and the first map reduces by $(z^m-z^n)/z=z^{m-1}-z^{n-1}$.

At $(0,0)$ the differential is $(C,G)\mapsto-C$. On the two other edges the formulas are
\[
 \begin{aligned}
 D_{0,n}&=C(z^2)-(1+z^n)C-z^{n+1}\delta\beta_0+(1-z^{2n})G,\\
 D_{m,0}&=C(z^2)-(1+z^m)C-\delta\alpha_0+(z^{2m}-1)G .
 \end{aligned}
\]
For $m=0<n$, $\delta\beta_0$ runs freely through $R[z]_{\le n-1}$, giving rows $n+1,\ldots,2n$. Use $G$ for row $0$. In rows $1,\ldots,n$ the column of $C_i$ for $1\le i\le n$ has lowest term $-z^i$ since it is $z^{2i}-z^i-z^{n+i}$. The columns other than $C_0$ therefore form an invertible square matrix. Projection of the kernel onto the $C_0$ coordinate is an isomorphism, although its column is $-z^n$.

For $n=0<m$, $\delta\alpha_1=\delta\alpha_0$ runs freely through $R[z]_{\le m-1}$, giving rows $0,\ldots,m-1$. Use $G$ for row $2m$. For $0\le i<m$ the column $z^{2i}-z^i-z^{m+i}$ has highest term $-z^{m+i}$, giving the remaining rows and showing that projection of the kernel onto $C_m$ is an isomorphism.

The polynomial $z^m-z^n$ has unit coefficient in the free coordinate on either unequal edge. On the diagonal this polynomial vanishes and $G$ identifies the kernel with $R$. All eliminations use unit pivots over $\ZZ$. Finally $d\eta=g-t$ adds the component
\[
 (C,l,G)\longmapsto (D_{m,n}(C,l,G),G)
 \quad\text{in } R[z]_{\le 2\mu}\oplus R .
\]
This cancels degree $1$ for $m=n$. For $m\ne n$ the quotient by the new degree-$2$ slot is acyclic, proving the assertion about its generator.
\end{proof}

\subsection{The predecessor equivalence}\label{subsec:predecessor}

We now show that $\sigma$ has a two-sided inverse on $\mathcal{V}$, obtained by dividing the diagram data by the appropriate coordinates at $0$ and $\infty$.

\begin{theorem}\label{thm:predecessor}
The successor induces an equivalence $\sigma:\mathcal U\to\mathcal V$ of the full subcategories of $\Dc(\mathcal A)$, realized by a dg Morita equivalence between $D_{\mathcal U}$ and $D_{\mathcal V}$. It remains an equivalence with coefficients in any small dg category $\mathcal S$.
\end{theorem}

\begin{proof}
Work with the pinned category. After identifying the roots by $t$, write $g=1+d\eta$. Replace $g$ by $1$ and $\eta$ by zero. Indeed the pair $(g-1,\eta)$ is the disk given by a cochain and its differential. For a relation $a(g)=a(1)+L(g-1)$ linear in this variable, replace its nullhomotopy $s$ by $s-L(\eta)$, so that
\[
 ds=a(g)\quad\Longleftrightarrow\quad d(s-L(\eta))=a(1).
\]
Apply this to (r5)--(r7) before eliminating $c\iota$. The change commutes with the successor multipliers. Use unprimed letters for the proposed image. The predecessor bundles must be $\mathcal P(1)$ and $\mathcal Q(-1)$.

\medskip\noindent\textbf{Division with a specified homotopy.}
For a divisor $D$ with inclusion $i$ and section $s_D$, use the distinguished triangle
\[
 \mathcal W(-D)\xrightarrow{s_D}\mathcal W\longrightarrow i_*i^*\mathcal W\longrightarrow \mathcal W(-D)[1].
\]
Fix complexes $\mathcal L,\mathcal W$ on the line, put $C=\RHom(\mathcal L,\mathcal W)$, $C_D=\RHom(i^*\mathcal L,i^*\mathcal W)$ and write $r$ for restriction. The complex of maps into $\mathcal W(-D)$ has the model
\[
 \cone(r)[-1]= C\oplus C_D[-1],\qquad
 \partial(a,h)=(da,ra-dh)
\]
with the indicated differential on the graded sum. Thus dividing $a$ means supplying $dh=ra$. Moreover a nullhomotopy of the divided element is precisely
\[
 \partial(b,k)=(a,h)
 \quad\Longleftrightarrow\quad db=a,\qquad rb-dk=h .
\]
Allowing $h$ to vary recovers just $b$ up to a disk $(k,dk)$. This explains how to use the restriction of a relation homotopy and retain the remaining homotopy after division. For successive divisions the diagram of triangles is
\[
\begin{tikzcd}[column sep=large]
 \mathcal W(-2D)\arrow[r,"s_D"]\arrow[d,equal]&\mathcal W(-D)\arrow[r]\arrow[d,"s_D"]&
 i_*i^*(\mathcal W(-D))\arrow[r]\arrow[d]&\mathcal W(-2D)[1]\arrow[d,equal]\\
 \mathcal W(-2D)\arrow[r,"s_D^2"]&\mathcal W\arrow[r]&\mathcal W|_{2D}\arrow[r]&\mathcal W(-2D)[1].
\end{tikzcd}
\]
Here restrictions are pushed forward and the third vertical arrow includes the linear layer. Thus after a specified zero value, the next restriction is the first jet relative to that value.

We use these complexes also for homotopies between homotopies. For example if $a=Ab+c$ with $A$ closed of degree zero and $dh_c=c$, the translation $h_a\mapsto h_a-h_c$ gives a homotopy for $Ab$. If $A$ is invertible, composition by $A$ is a quasi-isomorphism of mapping complexes. It therefore identifies the homotopies for $b$ and $Ab$ in all degrees, by the same cone calculation. We may keep earlier diagram data fixed while doing this, even when $A$ is itself a function of those data. For example, solving $dh=ra$ specifies the second entry of $(a,h)$ directly on the divisor. We never need to extend $h$ to a global cochain.

\medskip\noindent\textbf{The point $0$.}
Trivialize by $X$ and normalize $p_0=q_1=1$ on the reduced point. Write $r=p_1|_0$ and suppress restriction signs. With $e=qp$ we have
\[
 e=q_0+r,\qquad d_1=q_0u+r,\qquad d_0=q_0w_0+u .
\]
For their homotopies $h_e,h_1,h_0$ this gives
\[
 d(h_1-h_eu)=r(1-u),\qquad 1-u=\tau_3 .
\]
Right multiplication by $\tau_3$ recovers $h_r$ with $dh_r=r$. Next take
\[
 h_{q_0}=h_e-h_r,\qquad h_u=h_0-h_{q_0}w_0 .
\]
These are the divisions of $p_1,q_0,u$ by $Y$. On $2\cdot 0$ put $z=Y/X$. In the induced lifts $q_0u$ has factor $z^2$ and $f$ factors through the reduced point. Consequently
\[
 d_1=q_0u+q_1(f^*p_1-zf^*\alpha_1)
 \equiv -z\,\alpha_1|_0\pmod {z^2}.
\]
Here the zero value of $f^*p_1$ uses $h_r$. The remaining $d_1$ homotopy therefore divides $\alpha_1$ by $Y$. Now
\[
 (q\alpha-\beta p)|_0=q_0\alpha_0+\alpha_1-\beta_0-\beta_1r
\]
divides $\beta_0$ by $Y$ using the three known homotopies.

\medskip\noindent\textbf{The point $\infty$.}
Trivialize by $Y$ and normalize $p_1=1$, $q_0=-1$. Write $\varrho=p_0$ on the reduced point. The graph gives $q_1-\varrho\simeq0$. In the $(b,c)$ splitting we have $\iota=(u,\varrho)^t$ and $\nu=(0,\kappa)$. After subtracting the graph homotopy in the terms containing $q_1$, the three equations become
\[
 d_1=-u+\varrho,\qquad
 d_0=-w_0+\varrho u-\beta_0\varrho,\qquad
 \ell_0=w_0-(1+\kappa)\varrho .
\]
In particular their adjusted homotopies satisfy
\[
 d(h_0+h_{\ell}+\varrho h_1)
 =-(1+\beta_0+\kappa-\varrho)\varrho=-\tau_2\varrho .
\]
Invert left multiplication by $-\tau_2$ to obtain $h_\varrho$. Then take
\[
 h_{q_1}=h_e+h_\varrho,\quad h_u=h_\varrho-h_1,\quad
 h_{w_0}=\varrho h_u-\beta_0h_\varrho-h_0 .
\]
These formulas are reversible. For example substitution gives $h_\ell=h_{w_0}-(1+\kappa)h_\varrho$ up to the comparison for $-\tau_2$. Undoing the graph correction in $h_0$ uses
\[
 h_eu+\varrho h_u=q_1h_u-d(h_eh_u).
\]
More generally, for two factors with $dh_a=a$ and $dh_b=b$ we have
\[
 a h_b-h_a b=d(h_a h_b).
\]
Thus either order of using the two vanishing paths in a product gives the same lift with an explicit comparison $k$ in the cone model. This applies also to $q_0u$ at $0$. No endomorphisms have been commuted.

On $2\infty$ put $\varepsilon=X/Y$. The chosen divisions give $q_1u\equiv0$ and $f^*p_0\equiv0$ modulo $\varepsilon^2$. Hence
\[
 d_0=q_0w_0+q_1u-\beta_0 f^*p_0
 \equiv -\varepsilon(w_0/\varepsilon)|_\infty\pmod{\varepsilon^2}.
\]
This gives the second division of $w_0$. Use this lifted $d_0$ homotopy for $\iota$ as in Lemma~\ref{lem:normal-form}(c). In the coordinates $(b,c)$ on $2\infty$, (r3) and (r5) give
\[
 \nu=(\varepsilon\alpha_0p_1^{-1},\,\widetilde\kappa),\qquad
 \iota=\binom{u}{f^*p_0},\qquad
 \widetilde\kappa|_\infty=\kappa .
\]
Here $p_1$ is invertible on the double point by its two-layer filtration. Writing $u=\varepsilon u_1$ and $f^*p_0=\varepsilon^2 v_2$ with their specified lifts, we obtain
\[
 \begin{aligned}
 \nu\iota&=\varepsilon^2(\alpha_0p_1^{-1}u_1+\widetilde\kappa v_2),\\
 \ell_0&=w_0-\nu\iota-f^*p_0+\varepsilon f^*\alpha_0
       \equiv\varepsilon\alpha_0|_\infty\pmod{\varepsilon^2}.
 \end{aligned}
\]
Thus the first jet of $\ell_0$ divides $\alpha_0$ by $X$. Finally
\[
 (q\alpha-\beta p)|_\infty=-\alpha_0+q_1\alpha_1-\beta_0\varrho-\beta_1
\]
divides $\beta_1$ by $X$.

The following table collects the factors for the maps and the remaining nullhomotopies.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
maps & $p_0, \alpha_0, q_1, \beta_1$ & $p_1, \alpha_1, q_0, \beta_0$ & $w_0$ & $u$ \\
factors & $X$ & $Y$ & $X^2$ & $XY$ \\
\midrule
paths & $qp$, {\upshape(r4)} & $d_0$ & $d_1$ & $\ell_0$ \\
factors & $XY$ & $X^2 Y$ & $X Y^2$ & $X^2$ \\
\bottomrule
\end{tabular}
\end{center}
The restrictions at the two points are independent since the divisors are disjoint. For each relation the remaining homotopy is the cochain $(b,k)$ of the division model. For example the graph uses the value homotopies at the two points, and $d_0$ uses in addition the linear layer at $\infty$.

\medskip\noindent\textbf{Comparison with multiplication.}
Use bars for the divided data. The endpoint units survive. At each endpoint one component of $\bar p$ and the complementary component of $\bar q$ are invertible, so the graph with its divided homotopy is split exact there by elimination. Away from the endpoints it is isomorphic to the original graph. The divisor argument in Lemma~\ref{lem:successor-props}(a) now gives exactness everywhere. Construct $\bar\iota$ using the divided $d_0$ path. The cone construction gives the comparison
\[
\begin{tikzcd}[column sep=large]
 (f^*\bar{\mathcal P})(-2)\arrow[r,"X"]\arrow[d,equal]&
 (f^*\bar{\mathcal P})(-1)\arrow[r,"\bar\iota(-1)"]&
 \bar{\mathcal X}(-1)\arrow[d,"j"]\\
 f^*\mathcal P\arrow[rr,"\iota"']&&\mathcal X .
\end{tikzcd}
\]
Indeed the two components $w_0,u$ and the defining $d_0$ homotopy scale by $X^2,XY,X^2Y$. For the last equation we must verify the comparison on the full double point. With $dH=\nu j-X\bar\nu$ as in Lemma~\ref{lem:successor-props}(b), the forward path is
\[
 h_\ell=X^2\bar h_\ell-H\bar\iota(-1)X .
\]
In the two splittings at $2\infty$ we have
\[
 j=\operatorname{diag}(1,\varepsilon),\quad
 H=(H_b,H_c),\quad
 H\bar\iota(-1)X=\varepsilon H_b\bar u+
                 \varepsilon H_c f^*\bar p_0 .
\]
On the first summand $b h=p_1$ is invertible and $ch\simeq0$. Using the prescribed (r1) and (r3) paths for both diagrams, we obtain
\[
 \begin{aligned}
 (\nu j)\binom10
 &=\varepsilon\alpha_0 p_1^{-1}
 =\varepsilon^2\bar\alpha_0\bar p_1^{-1},\\
 (\varepsilon\bar\nu)\binom10
 &=\varepsilon(\varepsilon\bar\alpha_0\bar p_1^{-1})
 =\varepsilon^2\bar\alpha_0\bar p_1^{-1}.
 \end{aligned}
\]
Indeed $\alpha_0=\varepsilon\bar\alpha_0$ and $p_1=\bar p_1$ in the $Y$-trivialization. The relative condition on $H$ says exactly that $H_b$ compares these expressions by the identity homotopy in these coordinates.

On the second summand take the specified comparison $dK_c=H_c|_\infty$ from Definition~\ref{def:successor}. Extending the coefficient $K_c$ constantly gives
\[
 \varepsilon H_c=\varepsilon H_c|_\infty=d(\varepsilon K_c)
 \qquad\text{on }2\infty .
\]
Thus both contributions to $H\bar\iota(-1)X$ have the zero comparisons used above for the first jet of $\nu\iota$. In the division complex for $2\infty$ this supplies the correction $k$ in $rb-dk=h$ for $b=h_\ell+H\bar\iota(-1)X$. Its divided homotopy is $\bar h_\ell$. Finally $\bar\tau_1=\tau_1$ by Lemma~\ref{lem:successor-props}(b).

\medskip\noindent\textbf{Inverse bimodule.}
Write $N_{\mathcal W}=q_{\mathcal W}^*\Diag_{D_{\mathcal W}}$ for $\mathcal W=\mathcal U,\mathcal V$, restricting only the left action. Denote the preceding division by $\mathsf P$ and multiplication by $\mathsf M$. The endpoint units and the comparison of $\tau_1$ show that $\mathsf P N_{\mathcal V}$ is local for $q_{\mathcal U}$. Define
\[
 K_-=D_{\mathcal U}\lotimes_{\mathcal A_R}\mathsf P N_{\mathcal V},
 \qquad q_{\mathcal U}^*K_-\simeq\mathsf P N_{\mathcal V}.
\]
For a divided map $(a,h)$ projection gives $a$, and for a divided homotopy $(b,k)$ it gives $b$ with the comparison $rb-h=dk$. Thus the factor table and the comparison for $h_\ell$ identify $\mathsf M\mathsf P N_{\mathcal V}$ with $N_{\mathcal V}$, including all seven paths.

Conversely start with $N_{\mathcal U}$ and multiply. The factors themselves give lifts in the division complexes. In split divisor coordinates the new multiples have zero restrictions and the paths with the indicated factors have zero restrictions as well. In particular the equations determining the first value homotopies are
\[
 h_r(1-u)\simeq h_1-h_eu,\qquad
 -\tau_2 h_\varrho\simeq h_0+h_\ell+\varrho h_1 .
\]
The zero lifts solve these equations for multiplied data, with the comparison for $H$ above. The two units identify every other solution with these lifts, including the comparison homotopies, since the cones of multiplication by the units are acyclic. The remaining value and jet equations are translations with coefficient $1$ or $-1$. At each step the cone differential recovers the original divided path, since changing the restriction comparison by $dk$ changes that path by the corresponding cone boundary. This gives $\mathsf P\mathsf M N_{\mathcal U}\simeq N_{\mathcal U}$.

All operations use fixed tensors, cones and lifts through quasi-isomorphisms. Tensoring the universal solutions therefore computes the same operations with any right action. In particular
\[
 \begin{aligned}
 q_{\mathcal V}^*(K_+\lotimes_{D_{\mathcal U}}K_-)
 &\simeq\mathsf M(q_{\mathcal U}^*K_-)\simeq N_{\mathcal V},\\
 q_{\mathcal U}^*(K_-\lotimes_{D_{\mathcal V}}K_+)
 &\simeq\mathsf P(q_{\mathcal V}^*K_+)\simeq N_{\mathcal U}.
 \end{aligned}
\]
Extending back on the left and using homological localization yields
\[
 K_+\lotimes_{D_{\mathcal U}}K_-\simeq\Diag_{D_{\mathcal V}},
 \qquad K_-\lotimes_{D_{\mathcal V}}K_+\simeq\Diag_{D_{\mathcal U}} .
\]
These are bimodule equivalences, so we can tensor both with any coefficient diagonal.
\end{proof}

Passing from pinned diagrams to common diagrams that happen to admit a pin, we obtain an equivalence on $\mathcal{U}_0^{\mathrm{pin}}$ that will allow us to transport the unpinned face of the punctured square in the next section. Here and below a dg equivalence of full subcategories means an equivalence on their dg enhancements by cofibrant modules.

\begin{corollary}\label{cor:common-pinned}
The following statements hold over any commutative ring $R$ (and with coefficients in any small dg category $\mathcal{S}$):
\begin{enumerate}[label={\upshape(\alph*)}]
\item for any $N, N' \in \Dc(\mathcal{A}_R)$, there is a natural distinguished triangle
\[
\RHom_R(N_x,N'_y)\langle2\rangle\longrightarrow
\RHom_{\mathcal A_R}(N,N')\longrightarrow
\RHom_{\mathcal A_{0,R}}(N,N')\longrightarrow
\RHom_R(N_x,N'_y)\langle1\rangle,
\]
and $\sigma$ acts on the first term as the identity (using $\RHom_{\mathcal S}$ for the outer terms with coefficients) when $N, N' \in \mathcal{U}$.
\item letting $\mathcal{U}_0^{\mathrm{pin}} \subset \mathcal{U}_0$ and $\mathcal{V}_0^{\mathrm{pin}} \subset \mathcal{V}_0$ denote the full dg subcategories of objects admitting a lift along the restriction functor $\Dc(\mathcal{A}) \to \Dc(\mathcal{A}_0)$, the successor functor restricts to a dg equivalence $\sigma \colon \mathcal{U}_0^{\mathrm{pin}} \to \mathcal{V}_0^{\mathrm{pin}}$.
\item for $\mathcal W_0=\mathcal U_0,\mathcal V_0$ let
\[
 \mathcal W_0^{\mathrm{pin}}(\mathcal S)=
 \{M\in\Dc(\mathcal A_{0,R}\otimes_R\mathcal S):
 M(-,j)\in\mathcal W_0^{\mathrm{pin}}\text{ for every }j\in\mathcal S\}.
\]
Then $\sigma$ induces an equivalence $\mathcal U_0^{\mathrm{pin}}(\mathcal S)\simeq\mathcal V_0^{\mathrm{pin}}(\mathcal S)$. The individual pins need not be compatible with the $\mathcal S$-action.
\end{enumerate}
\end{corollary}

\begin{proof}
Forgetting the free letter $\eta$ projects the mapping complex onto the common complex, with kernel the variation of $\eta$. A generator of degree $e$ contributes its maps in degrees raised by $1-e$, giving exactly the triangle in (a). Equivalently one may vary just the homotopy between the root arrows in a triangular diagram. This also shows that the comparison is the identity on that term, since $\sigma$ leaves these arrows and their homotopy unchanged.

Choose pins on $N,N'\in\mathcal U_0^{\mathrm{pin}}$ independently. Write $P=\RHom_R(N_x,N'_y)$ and $\mathcal{H},\mathcal{H}_0$ for their pinned and common mapping complexes, with primes for the images. Part (a) gives a morphism of distinguished triangles
\[
\begin{tikzcd}
 P\langle2\rangle\arrow[r]\arrow[d,equal]&\mathcal{H}\arrow[r]\arrow[d,"\sim"]&
 \mathcal{H}_0\arrow[r]\arrow[d]&P\langle1\rangle\arrow[d,equal]\\
 P\langle2\rangle\arrow[r]&\mathcal{H}'\arrow[r]&\mathcal{H}'_0\arrow[r]&P\langle1\rangle .
\end{tikzcd}
\]
Theorem~\ref{thm:predecessor} gives the middle equivalence, hence $\mathcal{H}_0\simeq \mathcal{H}'_0$. For essential surjectivity apply the predecessor to a pinned lift of any object of $\mathcal V_0^{\mathrm{pin}}$ and forget its pin. This proves (b). For (c) postcompose coherent $\mathcal S$-diagrams with the enhanced equivalence in (b) and its inverse. Only the values need admit pins.
\end{proof}

\section{Two circles, degree reflection, and a finite adjunction}\label{sec:adjunction}

In Proposition~\ref{prop:mapping-table}, the weight modules over $\mathcal{A}_0$ are orthogonal for distinct weights, yet each $L_n$ has a degree-$1$ self-extension. Pinning kills that degree-$1$ class, at the cost of introducing degree-$2$ extensions between distinct weights. We resolve this tension in three steps. First, we form the punctured square $\mathcal{C}$ of $\mathcal{A}_0 \subset \mathcal{A}$: keeping one coordinate unpinned on each face preserves orthogonality between distinct weights, while the diagonal modules acquire the cohomology of the three-sphere $S^1 * S^1 \simeq S^3$, concentrated in degrees $0$ and $3$. Second, we attach a finite bimodule $\mathcal{Z}$ that reflects the degree-$3$ class across degree $1$ into degree $-1$, leaving no positive self-extensions. Third, we tensor with a two-arrow dg category $\mathcal{K}_{0,2}$ to lift the partial equivalence between open subcategories to a global adjunction on a finite directed dg category.

\subsection{The punctured square}\label{subsec:punctured-square}

We start by gluing the two partially pinned faces $\mathcal{A} \otimes_{\ZZ} \mathcal{A}_0$ and $\mathcal{A}_0 \otimes_{\ZZ} \mathcal{A}$ along their common unpinned subcategory.

\begin{definition}\label{def:punctured-square}
Define the \emph{punctured square} dg category $\mathcal{C}$ over $\ZZ$ as the pushout of dg categories
\[\begin{tikzcd}[column sep=3em, row sep=2.2em]
\mathcal{A}_0 \otimes_{\ZZ} \mathcal{A}_0 \arrow[r, hook] \arrow[d, hook] & \mathcal{A} \otimes_{\ZZ} \mathcal{A}_0 \arrow[d] \\
\mathcal{A}_0 \otimes_{\ZZ} \mathcal{A} \arrow[r] & \mathcal{C}.
\end{tikzcd}\]
Write $\eta_1$ and $\eta_2$ for the images of the pin $\eta$ in the first and second coordinates, respectively. Set $\mathbf{x} := (x, x)$ and $\mathbf{y} := (y, y)$ in $\mathcal{C}$, and define
\[
w := \eta_2 \eta_1 + \eta_1 \eta_2 \colon \mathbf{x} \longrightarrow \mathbf{y},
\]
a closed morphism of degree $-2$ in $\mathcal{C}$. Here we write $\eta_1 \eta_2$ for $(\eta \otimes \id_y)(\id_x \otimes \eta)$ and $\eta_2 \eta_1$ for $(\id_y \otimes \eta)(\eta \otimes \id_x)$.
\end{definition}

Because the two faces of $\mathcal{C}$ attach single cells along the directed category $\mathcal{A}_0 \otimes_{\ZZ} \mathcal{A}_0$, the pushout behaves homotopically and differs from $\mathcal{A} \otimes_{\ZZ} \mathcal{A}$ by a single degree-$-3$ cell killing $w$.

\begin{lemma}\label{lem:punctured-square-props}
The dg category $\mathcal{C}$ is finite directed over $\ZZ$, and:
\begin{enumerate}[label={\upshape(\alph*)}]
\item the pushout square in Definition~\ref{def:punctured-square} is a homotopy pushout, so modules in $\Dc(\mathcal{C})$ identify with pairs of modules over $\mathcal{A} \otimes_{\ZZ} \mathcal{A}_0$ and $\mathcal{A}_0 \otimes_{\ZZ} \mathcal{A}$ together with an identification of their restrictions to $\mathcal{A}_0 \otimes_{\ZZ} \mathcal{A}_0$, and for all $U, W \in \Dc(\mathcal{C})$,
\[
\RHom_{\mathcal{C}}(U, W) \simeq \RHom_{\mathcal{A} \otimes \mathcal{A}_0}(U, W) \times^h_{\RHom_{\mathcal{A}_0 \otimes \mathcal{A}_0}(U, W)} \RHom_{\mathcal{A}_0 \otimes \mathcal{A}}(U, W),
\]
with the same description over any commutative ring $R$ and with coefficients in any small dg category $\mathcal{S}$.
\item freely adjoining a morphism $\theta \colon \mathbf{x} \to \mathbf{y}$ of degree $-3$ with $d\theta = w$ gives a quasi-equivalence $\mathcal{C}\langle \theta \rangle \xrightarrow{\sim} \mathcal{A} \otimes_{\ZZ} \mathcal{A}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Set $\mathcal H_*=\mathcal A_0\otimes_\ZZ\mathcal A_0$, and denote the faces with the first and second pin by $\mathcal F_1,\mathcal F_2$, respectively. A \emph{free vertex pair} from $a$ to $b$ over a category $\mathcal E$ is the bimodule $\mathcal E(b,-)\boxtimes\mathcal E(-,a)$. A map out of it selects the image of the generator $1_b\otimes1_a$. Let $J$ be this pair from $x$ to $y$ over $\mathcal A_0$ with generator in degree $-1$. The faces are graded tensor categories over $\mathcal H_*$ on
\[
J_1 = J \boxtimes \Diag_{\mathcal{A}_0}, \qquad
J_2 = \Diag_{\mathcal{A}_0} \boxtimes J,
\]
where $\Diag_{\mathcal A_0}$ is the diagonal bimodule. The extra differential replaces $\eta_i$ by $g-t$ in coordinate $i$. A word $i_1\cdots i_r$ denotes $J_{i_1}\otimes_{\mathcal H_*}\cdots\otimes_{\mathcal H_*}J_{i_r}$. These tensors compute derived tensors since each factor is projective on each side up to its cell filtration. In either coordinate the diagonal acts as the identity and $J\otimes_{\mathcal A_0}J=0$ since $\mathcal A_0(y,x)=0$. Thus the only mixed words are $12,21$, each a copy of $J\boxtimes J$. This proves finiteness and directedness in the product order.

For the derived pushout let $B_\bullet\to\Diag_{\mathcal A_0}$ be the normalized bimodule bar resolution with augmentation $\epsilon$. Replace the two generating bimodules by
\[
 \widetilde J_1=J\boxtimes B_\bullet,\qquad
 \widetilde J_2=B_\bullet\boxtimes J.
\]
On the tensor category on $\widetilde J_i$ use $d=d_{\rm int}+\partial_i$ with $\partial_i$ the derivation extending
\[
 \widetilde J_i\xrightarrow{\epsilon\text{ in coordinate }3-i}J_i
 \xrightarrow{\eta_i\mapsto g-t}\Diag_{\mathcal H_*}.
\]
Filter the bar by length and each coefficient by decreasing internal degree. A new generator $u:a\to b$ then has differential a cycle in the previous category, since the bar faces lower length and $\partial_i$ lands in the base. Thus each replacement is obtained by successive free cell attachments.

To see that these relative attachments compute the absolute homotopy pushout, start over a cofibrant replacement $p_*:\widetilde{\mathcal H}_*\twoheadrightarrow\mathcal H_*$ on the same objects. Each boundary cycle lifts since $\ker p_*$ is acyclic. For one attachment to a category $\mathcal E$, filtration by the number of occurrences of $u$ has positive graded pieces
\[
 \mathcal E(b,-)\otimes\ZZ u\otimes
 (\mathcal E(b,a)\otimes\ZZ u)^{\otimes(r-1)}
 \otimes\mathcal E(-,a)\qquad(r\ge1).
\]
The comparison is a quasi-isomorphism on each piece by homotopical flatness, and is still surjective. This applies to either sequence of cells and to their union. The union over the cofibrant base computes the homotopy pushout by the cofibration property.

Finally filter the union over $\mathcal H_*$ by total word length. On the graded pieces the comparison to $\mathcal C$ is
\[
 \bigoplus_{i_1,\dots,i_r}
 \widetilde J_{i_1}\otimes_{\mathcal H_*}\cdots\otimes_{\mathcal H_*}\widetilde J_{i_r}
 \longrightarrow
 \bigoplus_{i_1,\dots,i_r}
 J_{i_1}\otimes_{\mathcal H_*}\cdots\otimes_{\mathcal H_*}J_{i_r}.
\]
It is a quasi-isomorphism by the bar augmentations. Even in the resolved words two occurrences of the same pin require a path from $y$ to $x$ through increasing bar vertices, so the filtration stops at length two.

On a common cofibrant module the two families of cell actions can now be specified independently. An equivalence of common restrictions lets us transport either family to the same model. Indeed for a new cell $u:a\to b$ of degree $j$ on a common model $M$ the choices satisfy
\[
 h\in\Hom^j(M(a),M(b)),\qquad dh=M(du).
\]
Equivalences of the values identify these complexes and the boundary cycles with their comparisons, hence identify the choices and their homotopies by the cone calculation of Theorem~\ref{thm:predecessor}. This gives the gluing description on objects.

For the morphisms, put $I_{\mathcal E}U=\mathcal C\otimes_{\mathcal E}U|_{\mathcal E}$. There is an exact sequence
\[
 0\longrightarrow I_{\mathcal H_*}U
 \xrightarrow{(\mathrm{can},-\mathrm{can})}
 I_{\mathcal F_1}U\oplus I_{\mathcal F_2}U
 \xrightarrow{\mathrm{action}+\mathrm{action}}U\longrightarrow0 .
\]
Indeed in $I_{\mathcal F_i}U$ move a final $J_i$ into $U$ by its action. The remaining graded summands are $U$ and words ending in the other letter tensored with $U$. A nonempty word on the left maps by a signed identity to exactly one such summand and to a shorter word in the other component. Eliminating in decreasing length leaves $U\to U^2\to U$ with difference inclusion and sum projection.

Ordinary induction suffices here. As a right $\mathcal F_i$-module, $\mathcal C$ is filtered by the length of the remaining word, with quotients $J_{i_1}\otimes_{\mathcal H_*}\cdots\otimes_{\mathcal H_*}J_{i_r}\otimes_{\mathcal H_*}\mathcal F_i$, homotopically flat on the right. Applying $\RHom_{\mathcal C}(-,W)$ and adjunction gives
\[
 \RHom_{\mathcal C}(U,W)\longrightarrow
 \bigoplus_i\RHom_{\mathcal F_i}(U,W)
 \xrightarrow{\mathrm{res}_1-\mathrm{res}_2}\RHom_{\mathcal H_*}(U,W)
 \longrightarrow\RHom_{\mathcal C}(U,W)[1].
\]
This computes the asserted homotopy pullback. The resolutions and sequence work over $R$ and with a coefficient action throughout.

(b) The Leibniz rule gives $dw=0$ since each pin commutes with the opposite $g-t$. Let $p:\mathcal C\to\mathcal A\otimes_\ZZ\mathcal A$ be the canonical surjection. On the two mixed words it is $(u,v)\mapsto u-v$ in the order fixed by $\eta_1\eta_2$, since the pins are odd. Thus $\ker p$ is the free $\mathcal H_*$-pair on $w$, included by $u\mapsto(u,u)$. No word containing $\theta$ can contain another pin or $\theta$. Extending $p$ by $\theta\mapsto0$ makes the kernel the contractible pair of copies with differential $\theta\mapsto w$.
\end{proof}

We next restrict the diagonal external products $L_n \boxtimes L_n$ from $\mathcal{A} \otimes_{\ZZ} \mathcal{A}$ to $\mathcal{C}$ to obtain the promised orthogonal family with $S^3$-cohomology on the diagonal.

\begin{proposition}\label{prop:two-circles}
For each integer $n \ge 0$, set $Y_n := (L_n \boxtimes L_n)|_{\mathcal{C}}$. Then for every commutative ring $R$:
\begin{enumerate}[label={\upshape(\alph*)}]
\item $\RHom_{\mathcal{C}_R}(Y_m, Y_n) = 0$ for all $m \ne n$.
\item $H^*\RHom_{\mathcal{C}_R}(Y_n, Y_n)$ is free over $R$, of rank one in degrees $0$ and $3$ and zero in all other degrees.
\item restriction to the free dg category on the single arrow $w \colon \mathbf{x} \to \mathbf{y}$ induces an isomorphism $H^3 \RHom_{\mathcal{C}_R}(Y_n, Y_n) \xrightarrow{\sim} \Hom_R((Y_n)_{\mathbf{x}}, (Y_n)_{\mathbf{y}}) \cong R$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\mathcal{H},\mathcal{H}_0$ be the pinned and common mapping complexes for the pair of weights. External products give tensor products of mapping complexes by finite cell resolution in each factor. Thus Lemma~\ref{lem:punctured-square-props}(a) gives a distinguished triangle
\[
 \mathcal M_{mn}\longrightarrow (\mathcal{H}\lotimes_R \mathcal{H}_0)\oplus(\mathcal{H}_0\lotimes_R \mathcal{H})
 \longrightarrow \mathcal{H}_0\lotimes_R \mathcal{H}_0\longrightarrow \mathcal M_{mn}[1],
 \qquad \mathcal M_{mn}=\RHom_{\mathcal C_R}(Y_m,Y_n),
\]
with middle map the difference of restrictions. When $m \ne n$ we have $\mathcal{H}_0 = 0$. When $m = n$ the map $\mathcal{H} \to \mathcal{H}_0$ is modeled by the inclusion $R \to R \oplus R\langle 1 \rangle$ by choosing the identity and a cycle for the other generator in Proposition~\ref{prop:mapping-table}. The difference has kernel the diagonal scalars and cokernel the tensor of the two degree-$1$ lines. This proves~(a) and~(b).

For (c) take $m=n$. The extension of $Y_n$ along $\mathcal C\subset\mathcal C\langle\theta\rangle$ has $\theta=0$ by restriction along the extended surjection $p$. Both $w$ and $\theta$ act by zero between the values at $\mathbf x,\mathbf y$. The extra homotopy gives a distinguished triangle
\[
 R\langle4\rangle\longrightarrow
 \REnd_{(\mathcal A\otimes\mathcal A)_R}(L_n\boxtimes L_n)
 \longrightarrow \mathcal M_{nn}\longrightarrow R\langle3\rangle .
\]
To identify the boundary, let $\mathcal W$ be free on $v:\mathbf x\to\mathbf y$ of degree $-2$, and extend it by $d\theta=v$. Restriction along $v\mapsto w$ gives a map from the displayed triangle to the analogous one for $\mathcal W\subset\mathcal W\langle\theta\rangle$. On the outside terms the map is the identity, since both are computed from the same two vertex values.

Indeed the relative resolution in Definition~\ref{def:A0-A} adds just the shifted $\theta$-entry. For $\mathcal W$ the two arrow entries in the enlarged mapping complex form
\[
 R\langle3\rangle\xrightarrow{\ 1\ }R\langle4\rangle
 \quad\text{in consecutive degrees},\qquad
 (b_v,b_\theta)\longmapsto(0,b_v).
\]
Here we orient the last entry by $d\theta=v$. The vertex commutators vanish. Lifting $b_v$ by $(b_v,0)$ and taking its differential shows that the connecting map is projection to $b_v$. By naturality the upper connecting map is therefore restriction to $w$ followed by this projection. The middle endomorphism complex is $R$ by the pinned calculation, so the boundary is an isomorphism on third cohomology.
\end{proof}

The following topological analogy explains why we take the product of two copies of $\mathcal{A}$ rather than working in a single coordinate.

\begin{example}\label{ex:why-two-circles}
Topologically, if $S^1$ has cohomology $\mathcal{H}_0 = R \oplus R\langle 1 \rangle$ and the disk $D^2$ has cohomology $\mathcal{H} = R$, the homotopy pullback in Proposition~\ref{prop:two-circles} models the cochains of $(D^2 \times S^1) \amalg_{S^1 \times S^1} (S^1 \times D^2) = S^1 * S^1 \simeq S^3$. Passing from one coordinate to two is essential for the next step: reflection of the nonidentity class by $i \mapsto 2 - i$ sends the single-circle class in degree $1$ back to degree $1$, whereas it sends the three-sphere class in degree $3$ to degree $-1$.
\end{example}

By applying the successor functor $\sigma$ in both coordinates, we obtain an equivalence between open subcategories of $\Dc(\mathcal{C})$ that fixes the root objects and shifts the diagonal modules $Y_n$.

\begin{proposition}\label{prop:transport-C}
Let $\mathcal{U}_{\mathcal{C}} \subset \Dc(\mathcal{C})$ (respectively $\mathcal{V}_{\mathcal{C}} \subset \Dc(\mathcal{C})$) be the full subcategory of modules whose slices in each coordinate, at every object of the other coordinate, satisfy the defining conditions of $\mathcal{U}_0$ (respectively $\mathcal{V}_0$). Applying $\sigma$ in both coordinates yields a dg equivalence $\sigma_{\mathcal{C}} \colon \mathcal{U}_{\mathcal{C}} \to \mathcal{V}_{\mathcal{C}}$ such that $\sigma_{\mathcal{C}}(Y_n) \cong Y_{n+1}$ for all $n \ge 0$. Moreover, $\sigma_{\mathcal{C}}$ restricts to the identity on the root data indexed by $\{x, y\}^2$, and in particular commutes with the action of $w$.
\end{proposition}

\begin{proof}
Impose tests in the first coordinate only. For a coefficient category $\mathcal S$ write $\mathcal U(\mathcal S)$ for pinned diagrams with those coefficients and $\mathcal U_0^{\mathrm{pin}}(\mathcal S)$ for common diagrams whose individual values admit pins. Lemma~\ref{lem:punctured-square-props}(a) gives the upper pullback in the comparison
\[
\begin{tikzcd}[column sep=large]
 \mathcal U(\mathcal A_0)\arrow[r]\arrow[d,"\sim"]&
 \mathcal U_0^{\mathrm{pin}}(\mathcal A_0)\arrow[d,"\sim"]&
 \mathcal U_0^{\mathrm{pin}}(\mathcal A)\arrow[l]\arrow[d,"\sim"]\\
 \mathcal V(\mathcal A_0)\arrow[r]&
 \mathcal V_0^{\mathrm{pin}}(\mathcal A_0)&
 \mathcal V_0^{\mathrm{pin}}(\mathcal A)\arrow[l].
\end{tikzcd}
\]
Indeed every value on the right admits a pin by the identification on the overlap. The vertical equivalences are Theorem~\ref{thm:predecessor} and Corollary~\ref{cor:common-pinned}(c). The squares commute by restriction of the successor bimodule. Thus the two homotopy pullbacks are equivalent.

Call the first coordinate horizontal and the second vertical. To check the vertical conditions while applying the horizontal successor $\sigma_1$, restrict $M$ to $\mathcal A\otimes\mathcal A_0$. For each test cone $P$ defining $\mathcal U_0$ or $\mathcal V_0$, take $\RHom$ in the second coordinate. As horizontal modules we have
\[
 \RHom_{\mathcal A_0}(P,\sigma_1 M)
 \simeq \sigma_1\RHom_{\mathcal A_0}(P,M).
\]
This holds for representable $P$ by evaluation and for perfect $P$ by finite cones and summands, under which $\mathcal U$ is closed. Hence $\sigma_1$ preserves and reflects vanishing of these vertical tests. Repeat in the second coordinate. Lemma~\ref{lem:successor-props}(d) gives $Y_n\mapsto Y_{n+1}$. On the root square both faces and the overlap identification are unchanged, so the action of $\eta_2\eta_1+\eta_1\eta_2$ is unchanged too.
\end{proof}

\subsection{Degree reflection}\label{subsec:reflection}

We now construct the dg category $\mathcal{R}$ that kills the degree-$3$ self-extension of $Y_n$ and reflects it into degree $-1$, without disturbing the orthogonality between distinct weights. The reflection takes degree $i$ to degree $2 - i$ (centered at degree $1$, with sum $2$) because the $\eta$-slot in Corollary~\ref{cor:common-pinned}{\upshape(a)} sits in degree $2$: dualizing negates degrees and shifts by $2$, so the degree-$3$ class cancels against $H^3\Xi$ and leaves a class in $H^{-2}\Xi$, which shifts to $H^{-1}\REnd_{\mathcal{R}}(Y_n^\flat)$. We assemble $\Xi^\circ(U, W)$ as a six-term chain built from evaluation $\pi$ at $y$ and the $\eta$-slot inclusion $\iota_\eta$. For $m \ne n$, the map $\iota_\eta$ is a quasi-isomorphism and the six terms break into three acyclic pairs, whereas for $m = n$, the map $\pi$ is a quasi-isomorphism and the four middle terms cancel in two pairs, leaving only degrees $3$ and $-2$.

\begin{definition}\label{def:reflection}
Let $R$ be a commutative ring, and write $(-)^\vee := \RHom_R(-, R)$ for the derived scalar dual. For dg $\mathcal{C}_R$-modules $U$ and $W$, set $X_U := U|_{\mathcal{A}_R \otimes \{x\}}$ and $Z_W := W|_{\mathcal{A}_R \otimes \{y\}}$, viewed as dg $\mathcal{A}_R$-modules, and put
\[
\begin{aligned}
 \mathcal{H}&:=\RHom_{\mathcal A_R}(X_U,Z_W),&
 V_{ab}&:=\RHom_R((X_U)_a,(Z_W)_b),\\
 \mathcal{H}^\dagger&:=\RHom_{\mathcal A_R}(\Diag^\sharp\lotimes_{\mathcal A_R} X_U,Z_W),
\end{aligned}
\]
for $a,b\in\{x,y\}$. Here $I^\sharp$ is the projective dual of a perfect bimodule into the enveloping category, with the two ends exchanged. In particular, writing $E_{ab}=\mathcal A_R(b,-)\boxtimes\mathcal A_R(-,a)$, we have
\[
 (E_{ab}\langle j\rangle)^\sharp=E_{ba}\langle-j\rangle .
\]
Let $\pi:\mathcal H\to V_{yy}$ be evaluation at $y$ and let $\iota_\eta:V_{xy}\langle2\rangle\to\mathcal H$ be inclusion of the pin variation in Corollary~\ref{cor:common-pinned}(a). We have $\pi\iota_\eta=0$.

For perfect vertex values, reverse the horizontal inputs, taking $Z_W$ as source and $X_U$ as target. Under $\mathcal H^\dagger\simeq\RHom_{\mathcal A_R}(Z_W,X_U)^\vee$, define
\[
 \pi^\dagger=(\pi_{Z_W,X_U})^\vee: V_{yy}\longrightarrow\mathcal H^\dagger,
 \qquad
 \iota_\eta^\dagger=(\iota_{\eta,Z_W,X_U})^\vee:
 \mathcal H^\dagger\longrightarrow V_{yx}\langle-2\rangle .
\]
Thus the order is $(W,U)$ with the slices already chosen. The identifications use
\[
 \RHom_R((Z_W)_b,(X_U)_a)^\vee\simeq V_{ab}.
\]

For arbitrary inputs use the same operation on the perfect kernels before evaluation. The kernel maps for evaluation and pin variation are
\[
 E_{yy}\longrightarrow\Diag_{\mathcal A_R}\longrightarrow E_{xy}\langle-2\rangle .
\]
The first sends the generator to $1_y$. The second projects a resolution of the diagonal onto its shifted pin generator. Explicitly, induce the common bar resolution and add the generator $e_\eta$ with $de_\eta=\eta\otimes1-1\otimes\eta-[g-t]$, as verified in Lemma~\ref{lem:reflection-kernel}. Apply $(-)^\sharp$ to these maps and then the contravariant functor $I\mapsto\RHom_{\mathcal A_R}(I\lotimes_{\mathcal A_R}X_U,Z_W)$. This defines $\pi^\dagger,\iota_\eta^\dagger$ without a finiteness assumption on $U,W$ and agrees with the scalar dual formulas on each free pair for perfect values.

Define closed degree-zero maps
\[
\mathsf{u} := \pi^\dagger \pi \colon \mathcal{H} \longrightarrow \mathcal{H}^\dagger, \qquad
\mathsf{v} := \iota_\eta\langle -4 \rangle \circ \psi \circ \iota_\eta^\dagger \colon \mathcal{H}^\dagger \longrightarrow \mathcal{H}\langle -4 \rangle,
\]
where $\psi \colon V_{yx} \to V_{xy}$ is given by $\psi(l) := Z_W(t) \circ l \circ X_U(t)$ (shifted by $\langle -2 \rangle$).

Define $\Xi^\circ(U, W)$ to be the dg $R$-module whose underlying graded module is the direct sum of the six terms in
\[
\mathcal{H}^\dagger\langle 3 \rangle \xrightarrow{\ \mathsf{v}\ } \mathcal{H} \xrightarrow{\ \mathsf{u}\ } \mathcal{H}^\dagger\langle 1 \rangle \xrightarrow{\ \mathsf{v}\ } \mathcal{H}\langle -2 \rangle \xrightarrow{\ \mathsf{u}\ } \mathcal{H}^\dagger\langle -1 \rangle \xrightarrow{\ \iota_\eta^\dagger\ } V_{yx}\langle -2 \rangle,
\]
with differential obtained by adding to the internal differentials the five closed degree-$1$ maps between consecutive summands induced by $\mathsf{v}, \mathsf{u}, \mathsf{v}, \mathsf{u}, \iota_\eta^\dagger$. The indicated shifts give each arrow degree $1$, and all consecutive composites vanish because $\pi \iota_\eta = 0$. Then define
\[
\Xi(U, W) := \cone\big(V_{yy}\langle 3 \rangle \longrightarrow V_{xy}\langle 3 \rangle \oplus \Xi^\circ(U, W)\big), \qquad l \longmapsto \big(l \circ X_U(t),\, -\pi^\dagger(l)\big),
\]
where $-\pi^\dagger$ lands in the first summand $\mathcal{H}^\dagger\langle 3 \rangle$ of $\Xi^\circ(U, W)$ (and commutes with the total differential because $\mathsf{v}\pi^\dagger = 0$).

\end{definition}

To attach the complex just defined we need a representing bimodule with a specified map to the diagonal. We construct both over $\ZZ$.

\begin{lemma}\label{lem:reflection-kernel}
There is a finite cell $\mathcal C$-bimodule $\mathcal Z$ with
\[
 \RHom_{\mathcal C_R}(\mathcal Z_R\lotimes_{\mathcal C_R}U,W)
 \simeq\Xi(U,W),\qquad
 \mathcal Z\otimes_{\mathcal C}\mathcal Z=0 .
\]
The inclusion of $V_{xy}\langle3\rangle$ is represented by a chain projection onto the free pair from $\mathbf{x}$ to $\mathbf{y}$ on a generator $\zeta$ of degree $-3$. Sending $\zeta$ to $w$ after this projection gives a closed degree-one map $\lambda\colon\mathcal Z\to\Diag_{\mathcal C}$.
\end{lemma}

\begin{proof}
Write $E_{ab}=\mathcal A(b,-)\boxtimes\mathcal A(-,a)$, also for vertices outside the roots. Let $\mathsf B_{0}$ be the normalized vertex bar resolution of $\mathcal A_0$ induced on both sides to $\mathcal A$. Its length-zero layer $\bigoplus_a E_{aa}$ already contains $E_{yy}$ as a summand. Adjoin to $\mathsf B_{0}$ a pair $E_{xy}\langle-2\rangle$ with generator $e_\eta$ to form $\mathsf B$, with
\[
 de_\eta=\eta\otimes1-1\otimes\eta-[g-t],\qquad
 d[g-t]=(g-t)\otimes1-1\otimes(g-t).
\]
Thus $d^2e_\eta=0$. The augmentation $\mathsf B\to\Diag_{\mathcal A}$ is a quasi-isomorphism. Indeed filter by the number of pins, counting $e_\eta$ as one. In the associated graded, induction of the bar resolves the ordinary induced diagonal since the pin pair is projective on each side. In $\mathcal A\otimes_{\mathcal A_0}\mathcal A$ a word without a pin has one expression across the tensor sign modulo balancing. For a word with one pin the two terms in the standard resolution of a free extension are represented by $\eta\otimes1$ and $1\otimes\eta$ with the same outer factors. Multiplication identifies them, and $e_\eta$ maps to their difference. There cannot be two pins in one word since $\mathcal A(y,x)=0$.

For $I$ a bimodule write $\mathcal H_I=\RHom_{\mathcal A}(I\lotimes_{\mathcal A}X_U,Z_W)$ over the base in use. The flag and its last quotient are
\[
 E_{yy}\subset \mathsf B_{0}\subset \mathsf B,\qquad \mathsf B/\mathsf B_{0}=E_{xy}\langle-2\rangle .
\]
Restriction to $E_{yy}$ gives $\pi$ and projection onto $\mathsf B/\mathsf B_{0}$ gives $\iota_\eta$ by contravariance. Thus $\pi\iota_\eta=0$ strictly. Take the exchanged projective dual $\mathsf B^\sharp$ before inducing to $\mathcal C$. It replaces $E_{ab}\langle j\rangle$ by $E_{ba}\langle-j\rangle$ and reverses the flag maps, giving $\iota_\eta^\dagger\pi^\dagger=0$ strictly as well.

For $s=x,y$ write $i_s(a)=(a,s)$. Induce the left end along $i_y$ and the right end along $i_x$, denoting the result by $I^\uparrow$. On each cell this reads
\[
 E_{ab}^\uparrow=\mathcal C((b,y),-)\boxtimes\mathcal C(-,(a,x)),
 \qquad
 \RHom_{\mathcal C}(E_{ab}^\uparrow\lotimes_{\mathcal C}U,W)=V_{ab}
\]
for root vertices. By adjunction the test of $I^\uparrow$ is $\mathcal H_I$. In particular the two factors of $\psi$ are represented by the map $E_{xy}\to E_{yx}$ placing $t$ at both ends.

Here is the underlying graded sum for $\mathcal Z$, with induction understood on every term. In the order of the six terms of $\Xi^\circ$ take
\[
 \mathsf B^\sharp\langle-3\rangle,\quad \mathsf B,\quad \mathsf B^\sharp\langle-1\rangle,\quad
 \mathsf B\langle2\rangle,\quad \mathsf B^\sharp\langle1\rangle,\quad E_{yx}\langle2\rangle .
\]
Add $E_{xy}\langle-3\rangle$ and $E_{yy}\langle-2\rangle$ for the other target and the shifted source of the cone. Use $d(b,a)=(db+f(a),-da)$ for $\cone(f)$. Reverse every extra arrow, using the above pair maps and the Hom differential sign. Explicitly, for an extra block $A$ of degree one on tests take the reversed block $\omega$ determined on a homogeneous test $\phi$ by
\[
 A(\phi)=-(-1)^{|\phi|}\phi\circ(\omega\otimes1).
\]
This specifies the block by evaluation on the free input and the identity map, using the usual shift identifications. The internal differentials anticommute with these blocks by closedness. The consecutive products vanish by the two strict zeros above, including $\mathsf v\pi^\dagger=0$ for the cone. Thus $d_{\mathcal Z}^2=0$ and the test is precisely $\Xi$. Writing $B_1,\ldots,B_6$ for the six displayed complexes after induction, filter by
\[
 F_0=E_{yy}^\uparrow\langle-2\rangle,\qquad
 F_i/F_{i-1}=B_i\ (1\le i\le6),\qquad
 \mathcal Z/F_6=E_{xy}^\uparrow\langle-3\rangle .
\]
Each reversed block lands in an earlier term. Refining by the cell filtrations proves finiteness.

The last pair has no incoming block, hence projection $\rho$ onto it is a chain map. With $\lambda=(\zeta\mapsto w)\rho$ we have
\[
 d_{\Diag_{\mathcal C}}\lambda+\lambda d_{\mathcal Z}=0
 \qquad (dw=0).
\]
Every cell goes from second coordinate $x$ to $y$. A tensor of two such cells contains a factor $\mathcal C((b,y),(a,x))=0$, proving the tensor assertion.
\end{proof}

We can now form the free attachment $\mathcal R=\mathcal C\langle\mathcal Z\rangle$. Its morphism bimodule and differential are
\[
 \Diag_{\mathcal C}\oplus\mathcal Z,\qquad
 d_{\mathcal R}=\begin{pmatrix}d_{\Diag_{\mathcal C}}&\lambda\\0&d_{\mathcal Z}\end{pmatrix},
 \qquad d_{\mathcal R}^2=0 .
\]
Thus $d_{\mathcal R}\zeta=d_{\mathcal Z}\zeta+w$. Ordering first by the second coordinate makes $\mathcal R$ finite directed. Since $w$ acts by zero on $Y_n$, write $Y_n^\flat$ for its lift with zero $\mathcal Z$-action. We compute the effect on their mapping complexes.

\begin{proposition}\label{prop:reflected-weights}
For every commutative ring $R$ and all integers $m, n \ge 0$:
\begin{enumerate}[label={\upshape(\alph*)}]
\item there is a natural distinguished triangle
\[
\begin{aligned}
 \RHom_{\mathcal R_R}(Y_m^\flat,Y_n^\flat)&\longrightarrow
 \RHom_{\mathcal C_R}(Y_m,Y_n)\xrightarrow{\partial}\Xi(Y_m,Y_n)\\
 &\longrightarrow\RHom_{\mathcal R_R}(Y_m^\flat,Y_n^\flat)[1],
\end{aligned}
\]
where $\partial$ is the variation of the $\mathcal{R}$-structure and its only nonzero component sends a morphism to the variation of $w$ in $V_{xy}\langle 3 \rangle$.
\item $\RHom_{\mathcal{R}_R}(Y_m^\flat, Y_n^\flat) = 0$ for all $m \ne n$, whereas $H^*\RHom_{\mathcal{R}_R}(Y_n^\flat, Y_n^\flat)$ is free over $R$, of rank one in degrees $0$ and $-1$ and zero in all other degrees.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Suppress base change in the categories. On a fixed $\mathcal C$-module $U$, use the model
\[
 \Xi(U,U)=\Hom^\bullet_{\mathcal C}(\mathcal Z\otimes_{\mathcal C}U,U),
 \qquad
 \lambda_U:
 \mathcal Z\otimes_{\mathcal C}U
 \xrightarrow{\lambda\otimes1}\Diag_{\mathcal C}\otimes_{\mathcal C}U[1]
 \simeq U[1]
\]
with the usual shift identification. Take cofibrant vertex values. Then $\mathcal Z\otimes_{\mathcal C}U$ is homotopically projective, since a free pair from $a$ to $b$ gives $\mathcal C(b,-)\otimes_R U(a)$. Thus the ordinary Hom here computes the derived one. For strict weight models one can use complexes of projectives at the vertices, retaining the zero pins.

An action assigns $a(z\otimes v)=zv$ compatibly with the two $\mathcal C$-actions, exactly a degree-zero cochain in this model. Freeness leaves only compatibility with the differential, namely
\[
 da=\lambda_U,\qquad
 d_U a(z)-(-1)^{|z|}a(z)d_U-a(d_{\mathcal Z}z)=U(\lambda z)
\]
for homogeneous $z$, writing $a(z)$ for its action on the corresponding vertex. On each free cell this asks for a primitive of the boundary already determined by earlier cells. Hence the same model describes actions and homotopies on cofibrant inputs.

For a triangular extension with subobject $Y_n^\flat$ and quotient $Y_m^\flat$ write $a_{12}$ for the upper-right entry of $a$. Both diagonal actions are zero, so changes in the coefficients of $d_{\mathcal Z}$ multiply zero. Writing $\dot w$ for the upper-right entry of the action of $w$, we get
\[
 d a_{12}=\dot\lambda,\qquad \dot\lambda(z)=
 \begin{cases}
  \dot w& z=\zeta,\\
 0&\text{on the other generators}.
 \end{cases}
\]
To identify the whole complex, use the relative presentation
\[
 0\to\mathcal R\otimes_{\mathcal C}\mathcal Z\otimes_{\mathcal C}U
 \xrightarrow{j}\mathcal R\otimes_{\mathcal C}U\to U\to0,\qquad
 j(1\otimes z\otimes v)=z\otimes v-1\otimes a(z)v .
\]
It is exact by the graded decomposition $\mathcal R=\mathcal C\oplus\mathcal Z$ and $\mathcal Z\otimes_{\mathcal C}\mathcal Z=0$. The terms $\lambda z\otimes v$ and $1\otimes U(\lambda z)v$ cancel by balancing, so $j$ is a chain map. The induced terms compute derived induction by the filtration with quotients $\mathcal C,\mathcal Z$. Applying $\RHom_{\mathcal R}(-,Y_n^\flat)$ for $U=Y_m^\flat$ and using adjunction gives the distinguished triangle of (a).

To compute its middle arrow, use the dg functor
\[
 \mathcal R\to\mathcal C\langle\theta\rangle,\qquad
 \zeta\mapsto\theta,\qquad z\mapsto0\text{ on the other generators}.
\]
It is defined by the projection $\rho$ of Lemma~\ref{lem:reflection-kernel} since $d\theta=w$. Restriction preserves the zero actions. The map of relative presentations sends the middle induced terms by this functor and the left terms by the same functor and $\rho$. Thus on applying derived Hom it gives the identity on the common mapping complex and the inclusion induced by $\rho$ on the new term. The single-arrow calculation of Proposition~\ref{prop:two-circles}(c) therefore gives, on the normalized bar,
\[
 \RHom_{\mathcal C_R}(Y_m,Y_n)
 \xrightarrow{\ \phi\mapsto\phi([w])\ } V_{xy}\langle3\rangle
 \lhook\joinrel\longrightarrow \Xi(Y_m,Y_n).
\]
Here $[w]$ has degree $-3$ and boundary $w\otimes1-1\otimes w$. Both end actions vanish. We use the suspension identification in evaluating the bar cochain. With $C_{mn}=\RHom_{\mathcal C}(Y_m,Y_n)$ and $\Xi_{mn}=\Xi(Y_m,Y_n)$, the shifted cone of this map has
\[
 \cone(\partial)[-1]^j=C_{mn}^j\oplus\Xi_{mn}^{j-1},
 \qquad d(\phi,b)=(d\phi,\partial\phi-db).
\]
Thus a cycle is exactly a cycle $\phi$ with a primitive $b$ of its variation, and a boundary changes the pair by $(d\psi,\partial\psi-dc)$. In degree one this recovers the equation for $a_{12}$.

(b) For $U=Y_m$, $W=Y_n$ the identity $X_U(t)=1$ gives a distinguished triangle
\[
 \Xi^\circ\longrightarrow\Xi\longrightarrow
 \cone(R\langle3\rangle\xrightarrow{1}R\langle3\rangle)
 \longrightarrow\Xi^\circ[1].
\]
Write $T_i$ for the $i$th term of $\Xi^\circ$ and $T_{\ge i}$ for the tail beginning there. When $m\ne n$, $\iota_\eta$ and its transpose for the reversed pair are quasi-isomorphisms by Proposition~\ref{prop:mapping-table}. Since $\psi=1$, the filtration
\[
 0\subset T_{\ge5}\subset T_{\ge3}\subset T_{\ge1}
\]
has as quotients the total complexes of
\[
 (T_5\xrightarrow{\iota_\eta^\dagger}T_6),\qquad
 (T_3\xrightarrow{\mathsf v}T_4),\qquad
 (T_1\xrightarrow{\mathsf v}T_2).
\]
Each arrow induces isomorphisms $H^j(T_i)\to H^{j+1}(T_{i+1})$, so all three quotients are acyclic. The old complex vanishes by Proposition~\ref{prop:two-circles}.

When $m=n$, $\pi$ and its transpose are quasi-isomorphisms since the identity evaluates to $1$. In the filtration
\[
 0\subset T_6\subset T_{\ge4}\subset T_{\ge2}\subset T_{\ge1}
\]
the middle quotients $(T_4\to T_5)$ and $(T_2\to T_3)$ cancel by $\mathsf u$. Thus the distinguished triangle
\[
 T_{\ge2}\longrightarrow\Xi^\circ\longrightarrow T_1
 \longrightarrow T_{\ge2}[1],\qquad
 T_{\ge2}\simeq R\langle-2\rangle,\quad T_1\simeq R\langle3\rangle
\]
gives the two surviving degrees. The cone boundary $(l,-\pi^\dagger l)$ identifies the class of $l$ in $V_{xy}\langle3\rangle$ with that of $\pi^\dagger l$ in the first term. Hence inclusion of that slot induces an isomorphism in degree $3$. By Proposition~\ref{prop:two-circles}(c) the same holds for $H^3(\partial)$. The long exact sequence in (a) leaves just
\[
 H^0\REnd_{\mathcal R_R}(Y_n^\flat)\cong R,\qquad
 H^{-1}\REnd_{\mathcal R_R}(Y_n^\flat)\cong H^{-2}\Xi\cong R .
\]
\end{proof}

Because the bimodule $\mathcal{Z}$ is assembled purely from the diagonal, its dual, and the $\eta$-slot flag on a single pinned coordinate, the transport equivalence $\sigma_{\mathcal{C}}$ lifts to $\mathcal{R}$.

\begin{proposition}\label{prop:transport-R}
Let $\mathcal{U}_{\mathcal{R}}$ and $\mathcal{V}_{\mathcal{R}}$ denote the full subcategories of $\Dc(\mathcal{R})$ consisting of modules whose restriction to $\mathcal{C}$ lies in $\mathcal{U}_{\mathcal{C}}$ and $\mathcal{V}_{\mathcal{C}}$, respectively. Then $\sigma_{\mathcal{C}}$ extends to a dg equivalence $\sigma_{\mathcal{R}} \colon \mathcal{U}_{\mathcal{R}} \to \mathcal{V}_{\mathcal{R}}$ satisfying $\sigma_{\mathcal{R}}(Y_n^\flat) \cong Y_{n+1}^\flat$ for all $n \ge 0$.
\end{proposition}

\begin{proof}
We begin with the kernels in the first (horizontal) coordinate before induction to the two slices. For a homological localization $\mathcal E\to\mathcal E'$ put
\[
 I'=\mathcal E'\lotimes_{\mathcal E}I\lotimes_{\mathcal E}\mathcal E'.
\]
Then
\[
 (\Diag_{\mathcal E})'\simeq\mathcal E'\lotimes_{\mathcal E}\mathcal E'
 \simeq\Diag_{\mathcal E'},\qquad
 (I^\sharp)'\simeq(I')^\sharp\quad(I\text{ perfect}).
\]
Indeed on $E_{ab}$ both dual constructions give $E'_{ba}$ and the evaluation comparison extends by cones and retracts. The same proof works for transport by a Morita equivalence. If $P,Q$ are perfect left modules and $Q^*=\RHom_{\mathcal E}(Q,\mathcal E)$, the two operations on a pair are
\[
 (P\boxtimes Q^*)^\sharp\simeq Q\boxtimes P^*,\qquad
 P\boxtimes Q^*\longmapsto \sigma P\boxtimes(\sigma Q)^*
\]
for the equivalence $\sigma$ represented by $K_+$ of Lemma~\ref{lem:successor-props}. The latter formula follows by applying the kernel to an input $M$, which gives $P\lotimes_R\RHom_{\mathcal E}(Q,M)$.

Let $\mathcal{H}_0=\RHom_{\mathcal A_{0,R}}(X_U,Z_W)$. Take $X_U,Z_W$ in $\mathcal U$ and use primes for their successors in $\mathcal V$. The flag of Lemma~\ref{lem:reflection-kernel} gives the diagram
\[
\begin{tikzcd}
 V_{xy}\langle2\rangle\arrow[r,"\iota_\eta"]\arrow[d,equal]&
 \mathcal{H}\arrow[r]\arrow[d,"\sim"]&\mathcal{H}_0\arrow[r]\arrow[d,"\sim"]&V_{yy}\arrow[d,equal]\\
 V_{xy}\langle2\rangle\arrow[r,"\iota_\eta"]&
 \mathcal{H}'\arrow[r]&\mathcal{H}'_0\arrow[r]&V_{yy}
\end{tikzcd}
\]
whose last arrow in each row is evaluation at $y$, induced by $E_{yy}\subset\mathsf B_0$. The preceding arrow forgets the pin. Theorem~\ref{thm:predecessor} gives the comparison for $\mathcal H$. The pin variation and evaluation are unchanged since $\sigma$ fixes the root diagram with its homotopy. Corollary~\ref{cor:common-pinned}(a) now gives the comparison for $\mathcal H_0$.

Here is how to recover the whole flag from these maps. For a kernel $I$ over $D_{\mathcal U}$ put
\[
 \widehat I=K_+\lotimes_{D_{\mathcal U}} I\lotimes_{D_{\mathcal U}}K_- .
\]
Compare $\widehat I$ for each member of the localized source flag with the corresponding target kernel $I'$ over $D_{\mathcal V}$. For horizontal inputs $P,Q$ in the target, the test for $\widehat I$ is
\[
 \RHom_{D_{\mathcal V}}(\widehat I\lotimes_{D_{\mathcal V}}P,Q)
 \simeq\RHom_{D_{\mathcal U}}(I\lotimes_{D_{\mathcal U}}\sigma^{-1}P,\sigma^{-1}Q).
\]
The displayed comparison of rows identifies this with the test for $I'$. Use coefficients in $D_{\mathcal V}^{\op}$ and take $P=\Diag_{D_{\mathcal V}}$, leaving $Q$ an arbitrary bimodule. The comparison then reads
\[
 \RHom_{D_{\mathcal V}^e}(\widehat I,Q)
 \simeq\RHom_{D_{\mathcal V}^e}(I',Q),\qquad
 D_{\mathcal V}^e=D_{\mathcal V}\otimes_R D_{\mathcal V}^{\op}.
\]
Indeed Definition~\ref{def:successor} keeps precisely this right action, and the two inverse identities in Theorem~\ref{thm:predecessor} hold with coefficients. Evaluating at $Q=\widehat I$ on its identity gives $I'\to\widehat I$ by enriched Yoneda. Naturality for evaluation, restriction and pin variation identifies the flag maps and the quotient comparison, including the attaching homotopies.

Write $F$ for the transported source flag and $G$ for the original target flag over $D_{\mathcal V}$. We choose projective cell models so as to keep the two zero composites strict. With $E'_{ab}=D_{\mathcal V}(q_{\mathcal V}b,-)\boxtimes D_{\mathcal V}(-,q_{\mathcal V}a)$ the target flag has the form
\[
 0=G_{-1}\subset G_0\subset G_1\subset G_2,\qquad
 G_0=E'_{yy},\quad G_1=(\mathsf B_0)^{\mathrm{loc}},\quad
 G_2/G_1=E'_{xy}\langle-2\rangle ,
\]
and similarly for $F$, with middle term the transport of the source $\mathsf B_0$ after localization. A pair $E'_{ab}$ tests maps from the value at $q_{\mathcal V}a$ to that at $q_{\mathcal V}b$. Use the fixed root identifications on the two outside pieces. Such models can be built successively from the triangles
\[
 Q_i[-1]\xrightarrow{a_i}F_{i-1}\longrightarrow F_i\longrightarrow Q_i,
 \qquad Q_i=F_i/F_{i-1}.
\]
Take projective cell models of the quotients, the same ones at $i=0,2$ for both flags. Realize the connecting maps by chain maps and take cones. In the graded splitting $F_i=F_{i-1}\oplus Q_i$, write $a_i$ also for the degree-one block. If $b_i$ is the corresponding block for $G$, a comparison on the preceding stage and on the quotient extends by
\[
 d_{F_i}=\begin{pmatrix}d_{F_{i-1}}&a_i\\0&d_{Q_i}\end{pmatrix},
 \qquad
 f_i=\begin{pmatrix}f_{i-1}&s_i\\0&u_i\end{pmatrix},\qquad
 d(s_i)=f_{i-1}a_i-b_i u_i .
\]
The last equation is the attaching homotopy from the comparison of triangles. In particular $f_0=1$ and $u_2=1$ can be used literally. Replacing a quotient comparison by a homotopic one merely changes this attaching homotopy.

For an explicit filtered inverse, the graded pieces of $\cone(f_2)$ are the cones of the quotient comparisons. They are acyclic projective cell complexes, hence contractible. Choose contractions $h$ on their direct sum, using the identity cone contractions at the two ends. If $A$ denotes the strictly filtration-lowering differential block, then
\[
 h'=h(1+Ah)^{-1}=h-hAh+hAhAh,\qquad
 (d+A)h'+h'(d+A)=1 .
\]
Here $d$ is the graded differential, and the identity follows from $dh+hd=1$ and $(d+A)^2=0$. The block $G_2\to F_2[1]$ of this degree-$-1$ contraction gives a filtered homotopy inverse $g$ with the identity on both outside pieces.

Use pullback by $g$ on ordinary tests and pullback by $f_2^\sharp$ on exchanged tests. Since both comparisons are the identity at the ends they intertwine $\pi,\iota_\eta$ and the two transposes strictly. Thus the products $\mathsf u,\mathsf v$ and the cone arrow agree, using the same root maps $t$. To use these maps literally, choose the root diagram once on cofibrant models and use its unchanged copy in Definition~\ref{def:successor} throughout the two comparisons. The filtration by summands now gives an equivalence on $\Xi$ preserving the inclusion of $V_{xy}\langle3\rangle$.

Induction to the slices commutes with transport by the adjunction
\[
 \RHom_{\mathcal C}(I^\uparrow\lotimes_{\mathcal C}U,W)
 \simeq\RHom_{\mathcal A}(I\lotimes_{\mathcal A}X_U,Z_W).
\]
Indeed the successor in the second (vertical) coordinate fixes the first-coordinate diagrams at vertical vertices $x,y$, while the horizontal successor acts on them by $K_+$. The preserved inclusion corresponds to $\rho$ in Lemma~\ref{lem:reflection-kernel}. Since $w$ is fixed by Proposition~\ref{prop:transport-C}, the same Yoneda argument with the right action of the localized square gives a comparison
\[
\begin{tikzcd}
 \mathcal Z_{\mathcal U}\arrow[r,"\lambda"]\arrow[d,"\sim"]&
 \Diag_{\mathcal C_{\mathcal U}}[1]\arrow[d,"\sim"]\\
 \mathcal Z_{\mathcal V}\arrow[r,"\lambda"]&
 \Diag_{\mathcal C_{\mathcal V}}[1]
\end{tikzcd}
\]
after identifying the two categories by transport. Here subscripts denote extension on both sides to the indicated localization of $\mathcal C$.

Write $\Phi=\sigma_{\mathcal C}$. Evaluating the comparison in the direction from source actions to target actions gives an equivalence $c$ and a degree-zero comparison cochain $k$ with
\[
 c\colon\Xi(U,U)\xrightarrow{\sim}\Xi(\Phi U,\Phi U),\quad
 dk=\lambda_{\Phi U}-c(\lambda_U),\qquad
 a\longmapsto c(a)+k .
\]
In particular $d(c(a)+k)=\lambda_{\Phi U}$ if $da=\lambda_U$. This is the specified-homotopy model $\cone(r)[-1]$ of Theorem~\ref{thm:predecessor}, now for $r=c$. Given a target solution $a'$, the pair $(\lambda_U,a'-k)$ is a cycle of degree one since $d(a'-k)=c(\lambda_U)$. A primitive satisfies
\[
 \partial(a,b)=(da,c(a)-db)=(\lambda_U,a'-k).
\]
Thus $a$ is a source action and $b$ compares its image with $a'$. The difference complex is acyclic because $c$ is a quasi-isomorphism. This gives the inverse comparison with its higher homotopies. Concretely, on cell models choose a homotopy inverse $c'$ and $dL=c'c-1$. Then the reverse formula is
\[
 a'\longmapsto c'(a'-k)-L\lambda_U .
\]
Its composite on $a$ differs from $a$ by $d(La)$. The primitive calculation supplies the comparison in the other order. These homotopies compare the actions as modules by the interval construction of Definition~\ref{def:successor}.

For $\mathcal W=\mathcal U,\mathcal V$ write $\mathcal R_{\mathcal W}$ for the localization defined by the slice conditions on restriction to $\mathcal C$. Its diagonal, restricted on the left to $\mathcal R$, has a universal action and retains its right $\mathcal R_{\mathcal W}$-action. Apply $\Phi$ and the forward action formula to this input for $\mathcal W=\mathcal U$, then extend on the left to $\mathcal R_{\mathcal V}$. Call the resulting bimodule $K_{\mathcal R,+}$. Apply $\Phi^{-1}$ and the reverse formula to the restriction of $\Diag_{\mathcal R_{\mathcal V}}$, then extend on the left to $\mathcal R_{\mathcal U}$, obtaining $K_{\mathcal R,-}$.

Tensoring these diagrams with an input recovers the formulas because all comparisons were made on kernels with the right action retained. After restriction to $\mathcal C$ the composites act by $\Phi^{-1}\Phi$ and $\Phi\Phi^{-1}$. The action comparisons just proved identify their actions with the universal ones. Extending back on the left gives
\[
 \begin{aligned}
 K_{\mathcal R,-}\lotimes_{\mathcal R_{\mathcal V}}K_{\mathcal R,+}
 &\simeq\Diag_{\mathcal R_{\mathcal U}},\\
 K_{\mathcal R,+}\lotimes_{\mathcal R_{\mathcal U}}K_{\mathcal R,-}
 &\simeq\Diag_{\mathcal R_{\mathcal V}} .
 \end{aligned}
\]
Thus tensoring with $K_{\mathcal R,+}$ defines the required equivalence $\sigma_{\mathcal R}$. On $Y_{n+1}$ the zero action is a solution. Every other solution differs by a degree-zero cycle in $\Xi(Y_{n+1},Y_{n+1})$, hence by a boundary by Proposition~\ref{prop:reflected-weights}. This proves the assertion about $Y_n^\flat$.
\end{proof}

\subsection{Two-arrow lifting and the finite adjunction}\label{subsec:two-arrow}

So far, $\sigma_{\mathcal{R}}$ is defined only between the localizations $\mathcal{U}_{\mathcal{R}}$ and $\mathcal{V}_{\mathcal{R}}$ of $\Dc(\mathcal{R})$. A partial bimodule equivalence may face a $K_0$-theoretic obstruction to lifting to a global perfect bimodule, whereas taking a direct sum with an odd shift kills that obstruction. Tensoring with a two-arrow dg category $\mathcal{K}_{0,2}$ kills the obstruction uniformly while introducing only a single polynomial generator of degree $2$, whose augmentation module has self-extensions solely in degrees $0$ and $-1$.

\begin{definition}\label{def:two-arrow}
Let $\mathcal{K}_{0,2}$ be the dg category over $\ZZ$ with two objects $0$ and $1$, and two closed generating morphisms $\ell, \xi \colon 0 \to 1$ of degrees $|\ell| = 0$ and $|\xi| = 2$ (and no nonidentity morphisms from $1$ to $0$). Inverting $\ell$ yields a quasi-equivalence $\mathcal{K}_{0,2}[\ell^{-1}] \simeq \ZZ[\xi]$. Let $N_{\mathcal{K}}$ be the dg $\mathcal{K}_{0,2}$-module equal to $\ZZ$ at both objects, with $\ell = 1$ and $\xi = 0$.

Now let $\pi_{\mathrm{s}} \colon \mathcal{B}_{\mathrm{s}} \to \mathcal{B}_{\mathrm{s}}^{\mathrm{loc}}$ and $\pi_{\mathrm{t}} \colon \mathcal{B}_{\mathrm{t}} \to \mathcal{B}_{\mathrm{t}}^{\mathrm{loc}}$ be dg localizations of dg categories over $\ZZ$ whose kernels are compactly generated by perfect modules. Use derived tensor products of dg categories and bimodules here, computed on homotopically flat models over $\ZZ$. For a $\mathcal{B}_{\mathrm{s}}$--$\mathcal{B}_{\mathrm{t}}$-bimodule, write $(-)^{\mathrm{l}}$ and $(-)^{\mathrm{r}}$ for localizing in the left and right variables, respectively. A \emph{local triple} is a datum $P = (P^{\mathrm{l}}, P^{\mathrm{r}}, \varphi)$ consisting of a $\mathcal{B}_{\mathrm{s}}^{\mathrm{loc}}$--$\mathcal{B}_{\mathrm{t}}$-bimodule $P^{\mathrm{l}}$, a $\mathcal{B}_{\mathrm{s}}$--$\mathcal{B}_{\mathrm{t}}^{\mathrm{loc}}$-bimodule $P^{\mathrm{r}}$, and an equivalence $\varphi \colon (P^{\mathrm{l}})^{\mathrm{r}} \xrightarrow{\sim} (P^{\mathrm{r}})^{\mathrm{l}}$, all three assumed perfect.

Put $\mathcal L_i=\mathcal B_i^{\mathrm{loc}}$ for $i=\mathrm s,\mathrm t$. An adjunction represented by an $\mathcal L_{\mathrm s}$--$\mathcal L_{\mathrm t}$-bimodule $J$ has left and right adjoints
\[
 J\lotimes_{\mathcal L_{\mathrm t}}-\ :\Dc(\mathcal L_{\mathrm t})\to\Dc(\mathcal L_{\mathrm s}),
 \qquad \RHom_{\mathcal L_{\mathrm s}}(J,-):\Dc(\mathcal L_{\mathrm s})\to\Dc(\mathcal L_{\mathrm t}).
\]
Its \emph{graph} is the triple, when perfect, with
\[
 P^{\mathrm l}=(1\otimes\pi_{\mathrm t}^{\op})^*J,\qquad
 P^{\mathrm r}=(\pi_{\mathrm s}\otimes1)^*J,\qquad
 \varphi:(P^{\mathrm l})^{\mathrm r}\xrightarrow{\sim}J\xrightarrow{\sim}(P^{\mathrm r})^{\mathrm l}
\]
given by homological localization.
\end{definition}

We first compute the self-extensions of $N_{\mathcal{K}}$ to record the effect of tensoring with $\mathcal{K}_{0,2}$.

\begin{example}\label{ex:two-arrow-even}
Over $\mathcal{K}_{0,2}[\ell^{-1}] \simeq \ZZ[\xi]$ with $|\xi| = 2$, the module $N_{\mathcal{K}}$ corresponds to $\ZZ[\xi]/(\xi) \simeq \cone(\xi \colon \ZZ[\xi][-2] \to \ZZ[\xi])$. Applying $\RHom_{\ZZ[\xi]}(-, \ZZ[\xi]/(\xi))$ shows that $H^*\RHom_{\mathcal{K}_{0,2}}(N_{\mathcal{K}}, N_{\mathcal{K}})$ is free over $\ZZ$ of rank one in degrees $0$ and $-1$ and zero elsewhere. Adjoining the even variable $\xi$ will remove the $K_0$-obstruction at the cost of a single negative self-extension and no positive ones.
\end{example}

The following lifting theorem shows that one-sided lifts, with no compatibility assumed between them, suffice to produce a global perfect lift after tensoring with $\mathcal{K}_{0,2}$.

\begin{theorem}\label{thm:two-arrow-lift}
In the setting of Definition~\ref{def:two-arrow}, suppose there exist perfect $\mathcal{B}_{\mathrm{s}}$--$\mathcal{B}_{\mathrm{t}}$-bimodules $A^{\mathrm{l}}$ and $A^{\mathrm{r}}$ such that $(A^{\mathrm{l}})^{\mathrm{l}} \simeq P^{\mathrm{l}}$ and $(A^{\mathrm{r}})^{\mathrm{r}} \simeq P^{\mathrm{r}}$. Then there exists a perfect $(\mathcal{B}_{\mathrm{s}} \otimes_{\ZZ} \mathcal{K}_{0,2})$--$(\mathcal{B}_{\mathrm{t}} \otimes_{\ZZ} \mathcal{K}_{0,2})$-bimodule whose one-sided localizations (with respect to $\pi_{\mathrm{s}} \otimes \id[\ell^{-1}]$ and $\pi_{\mathrm{t}} \otimes \id[\ell^{-1}]$) and overlap identification agree with those of $P \boxtimes \Diag_{\mathcal{K}_{0,2}}$, where $\Diag_{\mathcal{K}_{0,2}}$ is the diagonal bimodule of $\mathcal{K}_{0,2}$. Moreover, if $P$ is the graph of an adjunction between $\Dc(\mathcal{B}_{\mathrm{s}}^{\mathrm{loc}})$ and $\Dc(\mathcal{B}_{\mathrm{t}}^{\mathrm{loc}})$, then the lifted bimodule induces that adjunction tensored with the identity on $\Dc(\ZZ[\xi])$, including its counit on local objects.
\end{theorem}

\begin{proof}
For the localization argument we allow arbitrary triples $(P^{\mathrm l},P^{\mathrm r},\varphi)$ in the derived homotopy pullback, temporarily dropping the perfectness condition of Definition~\ref{def:two-arrow}. Coproducts are computed componentwise since both extensions of scalars preserve them.

We first explain which cones lift. Regard localized modules as modules on the original category by restriction. Write $L,M$ for the two localization endofunctors on bimodules. They commute by associativity, since they extend scalars on opposite sides. The functor to triples is a localization with kernel $\ker L\cap\ker M$. Indeed its right adjoint takes the homotopy pullback of the two restrictions over the common restriction $P^{\mathrm{lr}}$, using $\varphi$. It is given by the distinguished triangle
\[
 Q\longrightarrow P^{\mathrm l}\oplus P^{\mathrm r}
 \xrightarrow{\text{difference}}P^{\mathrm{lr}}\longrightarrow Q[1].
\]
Mapping into this triangle gives the adjunction, and applying either localization recovers the corresponding term with the given identification, proving full faithfulness of the right adjoint.

The kernel is generated by external products of the two sets of perfect kernel generators. Indeed define $K_L$ by the distinguished triangle $K_L U\to U\to LU\to (K_LU)[1]$, and similarly for $M$. These functors preserve coproducts by the scalar extension description. Every object in the intersection is the image of itself under $K_LK_M$. On a pair of representables this composite gives the external product of the two separate kernel parts. Each part is generated by its own tests, and external product is exact and respects coproducts in both arguments. Since pairs generate, this proves the assertion. The argument applies also to the product categories below.

Inverting the degree-zero morphism $\ell$ identifies the two vertices and leaves the free generator $\xi$ of degree two, since the second arrow is freely attached. The additional kernel generators are $\cone(\ell^*)$ tensored with representables, where $\ell^*$ is the induced map of representables. Right orthogonality to these and the original tests imposes both localization conditions objectwise.

The perfect triples of Definition~\ref{def:two-arrow} are compact in this pullback. Indeed maps out of such a triple are computed by a finite homotopy limit of mapping complexes from its perfect sides and overlap, which commutes with coproducts.

By \cite[Theorem~2.1]{Nee92} every compact triple is a summand of the image of a perfect bimodule, and a map between perfect images has a roof of perfect bimodules with denominator inverted by localization. Since localization preserves perfect bimodules and perfect objects are closed under summands, the compact triples are precisely the perfect ones.

The cone of a map between perfect images therefore lifts by taking the cone of the numerator. In particular for any compact triple $T$, $T\oplus T[1]$ lifts. Take the cone of the endomorphism of a liftable $T\oplus T'$ which is zero on $T$ and the identity on $T'$.

Write $K=\mathcal K_{0,2}$, $h^i=K(i,-)$, $h_i=K(-,i)$, and set
\[
 \mathsf X=h^1\boxtimes h_0,\qquad
 \mathsf V=(h^0\boxtimes h_0)\oplus(h^1\boxtimes h_1).
\]
For an arrow $a$ write $a_{\mathrm l},a_{\mathrm r}$ for placing it in the first and second factors. There is a distinguished triangle
\[
 \mathsf X\oplus\mathsf X[-2]\xrightarrow{\mathsf t}
 \mathsf V\longrightarrow\Diag_K\longrightarrow
 (\mathsf X\oplus\mathsf X[-2])[1],
 \qquad
 \mathsf t=\begin{pmatrix}\ell_{\mathrm l}&\xi_{\mathrm l}\\
 -\ell_{\mathrm r}&-\xi_{\mathrm r}\end{pmatrix}.
\]
Indeed each identity has just the preimage generator $1_i\otimes1_i$ in $\mathsf V$. For an arrow $a$ the two terms $a\otimes1_0$ and $1_1\otimes a$ both multiply to $a$, and their differences freely generate the kernel. Compare $\mathsf s=\operatorname{diag}(\ell_{\mathrm l},\ell_{\mathrm r}):\mathsf X^2\to\mathsf V$. Its cone splits as $C_{\mathrm l}\oplus C_{\mathrm r}$, killed respectively on left and right localization. Thus the triple $P\boxtimes\cone(\mathsf s)$ lifts to
\[
 (A^{\mathrm r}\boxtimes C_{\mathrm l})\oplus
 (A^{\mathrm l}\boxtimes C_{\mathrm r}).
\]
Each summand has zero overlap. Here external product with $P$ always uses the corresponding restrictions of the second factor and the specified $\varphi$ on the overlap.

Set $V=P\boxtimes\mathsf X$, $V_*=P\boxtimes\mathsf V$. These triples are compact. The map
$V[1]\oplus V\to V\oplus V[-1]$ equal to the identity between the two unshifted summands and zero elsewhere has liftable ends. Its cone shifted by $[-1]$ shows that $V[-2]\oplus V[1]$ lifts. Now
\[
 (P\boxtimes\mathsf t)\oplus(P\boxtimes\mathsf s)[1]
\]
has source the sum of this last object and $V\oplus V[1]$, and target $V_*\oplus V_*[1]$. Its cone lifts and is
$(P\boxtimes\Diag_K)\oplus(P\boxtimes\cone(\mathsf s))[1]$.
Taking the cone of the inclusion of the second summand proves the desired lift. All products here are derived over $\ZZ$, and preserve perfectness by the formula on representable pairs.

Finally put $\mathcal L_i=\mathcal B_i^{\mathrm{loc}}$ for $i=\mathrm s,\mathrm t$, including the auxiliary localization when present. Let $J$ be the overlap kernel of the graph and $\widetilde J$ a global lift. For local inputs $X$ and targets $Y$, associativity and extension of scalars give
\[
 \begin{aligned}
 \widetilde J\lotimes_{\mathcal B_{\mathrm t}} \pi_{\mathrm t}^*X
 &\simeq \widetilde J^{\mathrm r}\lotimes_{\mathcal L_{\mathrm t}}X
 \simeq \pi_{\mathrm s}^*(J\lotimes_{\mathcal L_{\mathrm t}} X),\\
 \RHom_{\mathcal B_{\mathrm s}}(\widetilde J,\pi_{\mathrm s}^*Y)
 &\simeq \RHom_{\mathcal L_{\mathrm s}}(\widetilde J^{\mathrm l},Y)
 \simeq \pi_{\mathrm t}^*\RHom_{\mathcal L_{\mathrm s}}(J,Y).
 \end{aligned}
\]
Under these identifications the adjunction on maps is
\[
 \RHom_{\mathcal L_{\mathrm s}}(J\lotimes_{\mathcal L_{\mathrm t}} X,Y)
 \simeq \RHom_{\mathcal L_{\mathrm t}}(X,\RHom_{\mathcal L_{\mathrm s}}(J,Y)).
\]
To check the counit, set $X=\RHom_{\mathcal L_{\mathrm s}}(J,Y)$ and let $u:X\to X$ be an endomorphism. Under tensor--Hom adjunction its transpose is
\[
 J\lotimes_{\mathcal L_{\mathrm t}}X
 \xrightarrow{1\otimes u}J\lotimes_{\mathcal L_{\mathrm t}}X
 \xrightarrow{\ev}Y .
\]
For the global adjunction we first restrict $u$ along $\pi_{\mathrm t}$ and use the left localization to identify the right adjoint value. On the tensor side we use the right localization. Passing between these identifications replaces $(P^{\mathrm l})^{\mathrm r}$ by $(P^{\mathrm r})^{\mathrm l}$ through $\varphi$, which is the identity under the two identifications with $J$. Thus for $u=1_X$ the global counit is precisely
\[
 \widetilde J\lotimes_{\mathcal B_{\mathrm t}}\pi_{\mathrm t}^*X
 \xrightarrow{\sim}\pi_{\mathrm s}^*(J\lotimes_{\mathcal L_{\mathrm t}}X)
 \xrightarrow{\pi_{\mathrm s}^*\ev}\pi_{\mathrm s}^*Y .
\]
The auxiliary diagonal localizes to $\Diag_{\ZZ[\xi]}$, so evaluation retains the coefficient action.
\end{proof}

To apply Theorem~\ref{thm:two-arrow-lift} to the graph of $\sigma_{\mathcal{R}}^{-1} \colon \mathcal{V}_{\mathcal{R}} \to \mathcal{U}_{\mathcal{R}}$, we check the existence of separate one-sided lifts.

\begin{lemma}\label{lem:one-sided-lifts}
Let $\pi_{\mathrm{s}} \colon \mathcal{R} \to \mathcal{R}_{\mathcal{U}}$ and $\pi_{\mathrm{t}} \colon \mathcal{R} \to \mathcal{R}_{\mathcal{V}}$ be the dg localizations corresponding to $\mathcal{U}_{\mathcal{R}}$ and $\mathcal{V}_{\mathcal{R}}$, and let $P$ be the local triple given by the graph of the equivalence $\sigma_{\mathcal{R}}^{-1} \colon \mathcal{V}_{\mathcal{R}} \xrightarrow{\sim} \mathcal{U}_{\mathcal{R}}$ of Proposition~\ref{prop:transport-R}. Then both one-sided restrictions of $P$ and its overlap are perfect, and each one-sided restriction lifts to a perfect $\mathcal{R}$-bimodule over $\ZZ$.
\end{lemma}

\begin{proof}
Write $\mathcal L_{\mathrm s}=\mathcal R_{\mathcal U}$ and $\mathcal L_{\mathrm t}=\mathcal R_{\mathcal V}$. Take $J=K_{\mathcal R,-}$ from Proposition~\ref{prop:transport-R}. Its inverse is $K_{\mathcal R,+}$, so
\[
 J\lotimes_{\mathcal L_{\mathrm t}}K_{\mathcal R,+}\simeq\Diag_{\mathcal L_{\mathrm s}},
 \qquad K_{\mathcal R,+}\lotimes_{\mathcal L_{\mathrm s}}J\simeq\Diag_{\mathcal L_{\mathrm t}} .
\]
The left $\mathcal L_{\mathrm s}$-variable of $J$ is the output, and its right $\mathcal L_{\mathrm t}$-variable pairs with the input by tensor product. Thus $J$ represents $\sigma_{\mathcal R}^{-1}$ and the graph triple is
\[
 P^{\mathrm l}=(1\otimes \pi_{\mathrm t}^{\op})^*J,\qquad
 P^{\mathrm r}=(\pi_{\mathrm s}\otimes1)^*J,\qquad
 (P^{\mathrm l})^{\mathrm r}\simeq J\simeq(P^{\mathrm r})^{\mathrm l}
\]
by homological localization.

In both directions of the equivalence every transported vertex evaluation is obtained from old evaluations by shifts, finite sums and cones. Indeed for $\mathcal P,\mathcal Q$ the operations are twists in either direction, and the sequences
\[
0\to\cO(j-1)\to\cO(j)^2\to\cO(j+1)\to0
\]
express all twisted tests in terms of two adjacent ones. For the transported $\mathcal X'$ use Lemma~\ref{lem:normal-form}(a) with the new $\mathcal Q'$ and unchanged roots to obtain
\[
 \mathcal X'\longrightarrow N_x^2\oplus N_x(1)
 \longrightarrow\mathcal Q'\longrightarrow\mathcal X'[1].
\]
These cones are functorial on the dg models. Compute the two twisted section functors on the restricted localized diagonal, keeping its right action. The maps in the line bundle sequence are given by $X,Y$ and the map defining $\mathcal X'$ is $(q',-\beta'_0)$. They are closed maps of complexes with that action. The predecessor uses the corresponding divided cochains in the shifted cone of restriction. For a closed map $v$ and cofibrant input $M$ we have $\cone(v)\otimes M\cong\cone(v\otimes1_M)$.

Explicitly, if two evaluations are represented by $P,Q$, a closed map between the evaluation functors is represented on cofibrant models by $u:Q\to P$ via dg Yoneda. Then
\[
 \cone\big(\RHom(P,-)\xrightarrow{u^*}\RHom(Q,-)\big)
 \simeq \RHom(\cone(u)[-1],-).
\]
Iteration in both coordinates therefore gives finite cones of localized representables without splitting summands. The extra $\mathcal R$-actions leave vertex evaluations unchanged.

Put $\Phi=\sigma_{\mathcal R}$, $\Psi=\sigma_{\mathcal R}^{-1}$ and $h_i^a=\mathcal L_i(\pi_i a,-)$. For $M\in\Dc(\mathcal L_{\mathrm s})$ the column at $a$ satisfies
\[
 P^{\mathrm l}(-,a)=\Psi h_{\mathrm t}^a,\qquad
 \RHom_{\mathcal L_{\mathrm s}}(\Psi h_{\mathrm t}^a,M)
 \simeq(\Phi M)(\pi_{\mathrm t}a).
\]
For $N\in\Dc(\mathcal L_{\mathrm t})$ the corresponding row calculation is
\[
 \begin{aligned}
 P^{\mathrm r}(a,-)\lotimes_{\mathcal L_{\mathrm t}}N
 &\simeq(\Psi N)(\pi_{\mathrm s}a)
 \simeq\RHom_{\mathcal L_{\mathrm t}}(\Phi h_{\mathrm s}^a,N),\\
 P^{\mathrm r}(a,-)&\simeq\RHom_{\mathcal L_{\mathrm t}}(\Phi h_{\mathrm s}^a,\mathcal L_{\mathrm t}).
 \end{aligned}
\]
The last identity follows by evaluating on the diagonal with its right action. The column and the object dualized in the row are precisely the representing objects computed above. Representables and their projective duals lift, and the perfect roof argument of Theorem~\ref{thm:two-arrow-lift} for a single localization lifts their successive cones.

For the remaining right $\mathcal R$-action the bar filtration of $P^{\mathrm l}$ has length-$r$ quotient
\[
 \bigoplus_{i_0<\cdots<i_r}
 P^{\mathrm l}(-,i_r)\boxtimes\mathcal R(-,i_0)
 \otimes_{\ZZ}\left(\bigotimes_{j=1}^r\mathcal R(i_{j-1},i_j)\right)[r].
\]
For $P^{\mathrm r}$ replace the first two factors by
$\mathcal R(i_r,-)\boxtimes P^{\mathrm r}(i_0,-)$.
Each coefficient complex is bounded and finitely generated free over $\ZZ$. Thus every quotient lifts. For each stage use the distinguished triangle
\[
 \operatorname{gr}_r[-1]\longrightarrow F_{r-1}\longrightarrow F_r
 \longrightarrow\operatorname{gr}_r .
\]
The kernel of one-sided localization is generated by the compact tests paired with representables, so the first arrow has a perfect roof. Its numerator cone lifts $F_r$. The filtrations are finite by directedness, giving perfect lifts of both sides and hence perfectness also on the overlap.
\end{proof}

We now combine Proposition~\ref{prop:reflected-weights}, Theorem~\ref{thm:two-arrow-lift}, and Lemma~\ref{lem:one-sided-lifts} to obtain the finite adjunction required by Section~\ref{sec:orbit-to-module}.

\begin{theorem}\label{thm:finite-adjunction}
Set $\mathcal{B} := \mathcal{R} \otimes_{\ZZ} \mathcal{K}_{0,2}$, a finite directed dg category over $\ZZ$, and put $E_n := Y_n^\flat \boxtimes N_{\mathcal{K}} \in \Dc(\mathcal{B})$ for every integer $n \ge 0$. Then there exists a perfect $\mathcal{B}$-bimodule $\mathcal{G}$, with tensor functor $G := \mathcal{G} \lotimes_{\mathcal{B}} - \colon \Dc(\mathcal{B}) \to \Dc(\mathcal{B})$ and right adjoint $F$, such that:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item for every $n \ge 0$, we have $F(E_n) \simeq E_{n+1}$ and the counit $G F(E_n) \to E_n$ is an isomorphism.
\item for every commutative ring $R$, we have $\RHom_{\mathcal{B}_R}(E_m, E_n) = 0$ for all $m \ne n$, whereas $H^*\RHom_{\mathcal{B}_R}(E_n, E_n)$ is free over $R$ of ranks $1, 2, 1$ in degrees $0, -1, -2$ respectively and zero in all other degrees.
\item each $E_n$ admits a finite cell model over $\ZZ$.
\end{enumerate}
\end{theorem}

\begin{proof}
We check compact generation as required in Definition~\ref{def:two-arrow}. For $\mathcal R_{\mathcal U}$ take the list $\mathcal E$ of test cones defining $\mathcal U_0$ in Definition~\ref{def:open-subcats}. For $\mathcal R_{\mathcal V}$ use the list defining $\mathcal V_0$, including the two additional tests. For each vertex $a$ write $h^a=\mathcal A_0(a,-)$ and use the inclusion $\mathcal A_0\otimes\mathcal A_0\to\mathcal R$. The full list for the corresponding localization of $\mathcal R$ consists of
\[
 \mathcal R\lotimes_{\mathcal A_0\otimes\mathcal A_0}(E\boxtimes h^a),
 \qquad
 \mathcal R\lotimes_{\mathcal A_0\otimes\mathcal A_0}(h^a\boxtimes E)
 \qquad(E\in\mathcal E).
\]
By adjunction these impose precisely the two sets of slice conditions. They generate the localization kernel, and their projective duals give the tests on the opposite side.

Take the lift $\mathcal G$ of Theorem~\ref{thm:two-arrow-lift} for Lemma~\ref{lem:one-sided-lifts}. Its tensor functor on the $\mathcal V_{\mathcal R}$ side with $\ell$ inverted is $\sigma_{\mathcal R}^{-1}$ with the coefficient action retained. Its right adjoint on the $\mathcal U_{\mathcal R}$ side is $\sigma_{\mathcal R}$ with the same coefficients, and the counit there is that of the equivalence. Each $Y_n^\flat$ satisfies the $\mathcal U_{\mathcal R}$ tests and $N_{\mathcal K}$ inverts $\ell$. Proposition~\ref{prop:transport-R} now gives (1).

The values of $L_n$ are perfect over $\ZZ$ by the cohomology of line bundles on $\PP^1$ applied to the two Kronecker tests. Products, restriction and the zero action preserve perfect vertex values, so Lemma~\ref{lem:dg-standard}(a) and its proof give (3). On finite cell resolutions the mapping complex between external products is the tensor product of the two mapping complexes, by checking representables. Proposition~\ref{prop:reflected-weights} and Example~\ref{ex:two-arrow-even} have free cohomology, so the diagonal degrees are the pairwise sums of $0,-1$ with $0,-1$, and unequal weights give zero. The cell computations commute with base change, proving (2).
\end{proof}

Applying Theorem~\ref{thm:orbit-integral} to Theorem~\ref{thm:finite-adjunction}, we obtain our ordinary integral counterexample to the Auslander--Reiten conjecture, with one-dimensional stable endomorphism algebra over every field.

\begin{theorem}\label{thm:integral-witness}
There exist a unital associative $\ZZ$-algebra $\Lambda$, free of finite rank over $\ZZ$, and a right $\Lambda$-module $M$, finitely generated free over $\ZZ$, such that:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item for every nonzero commutative ring $R$, we have $\Ext^i_{\Lambda_R}(M_R, M_R \oplus \Lambda_R) = 0$ for all $i > 0$ and $\pd_{\Lambda_R} M_R = \infty$.
\item for every field $k$, we have $\uEnd_{\Lambda_k}(M_k) \cong k$.
\end{enumerate}
\end{theorem}

\begin{proof}
Replace each covariant representable $h^i$ by $h^i[-ci]$ for a sufficiently large integer $c$. A morphism of degree $r$ from $h^j$ to $h^i$ with $i<j$ now has degree $r-c(j-i)$, so the opposite of this category of generators is normalized. This equivalence transports the adjunction and the objects $E_n$ of Theorem~\ref{thm:finite-adjunction}. By Lemma~\ref{lem:dg-standard} choose integral finite cell models of $E_0$ and of the right adjoint kernel $\mathcal J=\mathcal G^!$ in the normalized category. On every field fiber the orbit and counits are the base changes of those in Theorem~\ref{thm:finite-adjunction}(1). Part (2) of that theorem gives (H1), (H2) and the scalar endomorphism condition. Under adjunction the map in (H3) identifies with precomposition by $GFE_n\to E_n$, hence is invertible. Theorem~\ref{thm:orbit-integral} gives both assertions.
\end{proof}

\section{Upgrading to a rank-one module of infinite grade}\label{sec:wedge}

In this section we upgrade the module $M$ of Theorem~\ref{thm:integral-witness} to a rank-one augmentation module $S$ of infinite grade that remains self-orthogonal and of infinite projective dimension after every nonzero commutative base change. First, we pass to the endomorphism algebra $\Pi := \End_\Lambda(\Lambda \oplus M)$ to turn the rank-one stable endomorphism ring of $M$ into a character $s$ of infinite grade over $\Pi$, meaning $\Ext^i_\Pi(s, \Pi) = 0$ for all $i \ge 0$. Second, we apply a wedge construction that eliminates all positive self-extensions of $s$ while preserving infinite grade, rank one, and freeness of finite rank over $\ZZ$.

\subsection{Stable quotient and infinite grade}\label{subsec:stable-quotient}

We begin with Buchweitz's adjunction for the endomorphism algebra of a self-orthogonal generator.

\begin{lemma}[{\cite[Theorem~2.13]{Buc03}}]\label{lem:endo-self-orth}
Let $A$ be an $R$-algebra and let $M$ be a right $A$-module satisfying $\Ext^i_A(M, M \oplus A) = 0$ for all $i > 0$. Set $V := A \oplus M$ and $\Pi := \End_A(V)$, and let $e \in \Pi$ be the idempotent projecting onto $A$ along $M$. Then
\[
\RHom_\Pi(Y, \Pi) \simeq \RHom_A(Y e, V)
\]
for every $Y \in \Dc(\Pi)$. In particular, if $Y e = 0$, then $\Ext^i_\Pi(Y, \Pi) = 0$ for all $i \ge 0$.
\end{lemma}

\begin{proof}
Evaluation at $1\in A$ identifies $\Pi e$ with $V$ as a $\Pi$--$A$-bimodule. Thus $Y\lotimes_\Pi V=Ye$ since $\Pi e$ is left projective. The action map $\Pi\to\RHom_A(V,V)$ is an isomorphism on degree zero and the higher cohomology vanishes by hypothesis. Applying $\RHom_\Pi(Y,-)$ and tensor--Hom adjunction gives the formula and hence the vanishing.
\end{proof}

Applying Lemma~\ref{lem:endo-self-orth} to Theorem~\ref{thm:integral-witness}, we obtain a $\ZZ$-algebra free of finite rank with a character of infinite grade across all base changes.

\begin{proposition}\label{prop:character}
Let $(\Lambda, M)$ be as in Theorem~\ref{thm:integral-witness}, set $\Pi := \End_\Lambda(\Lambda \oplus M)$, and let $e \in \Pi$ be the idempotent projecting onto $\Lambda$ along $M$. Then:
\begin{enumerate}[label={\upshape(\alph*)}]
\item $\Pi$ is free of finite rank over $\ZZ$, and for every commutative ring $R$ the canonical map $\Pi_R \to \End_{\Lambda_R}(\Lambda_R \oplus M_R)$ is an isomorphism, compatibly with $e$.
\item $\Pi / \Pi e \Pi \cong \ZZ$ as rings, defining an augmentation $\chi \colon \Pi \to \ZZ$ whose right module $s = \ZZ$ satisfies $s e = 0$, and $\Pi_R / \Pi_R e \Pi_R \cong R$ for every commutative ring $R$.
\item $\Ext^i_{\Pi_R}(s_R, \Pi_R) = 0$ for all $i \ge 0$ and every commutative ring $R$.
\end{enumerate}
\end{proposition}

\begin{proof}
The four blocks are $\Lambda$, $M$, $\Hom_\Lambda(M,\Lambda)$ and $\End_\Lambda(M)$. Lemma~\ref{lem:descent} applies to the last two by Theorem~\ref{thm:integral-witness}(1). The resulting maps respect composition and the two projections, proving (a).

Passing to the quotient by $\Pi e\Pi$ kills the first row and column and gives on the remaining block the cokernel
\[
 M\otimes_\Lambda\Hom_\Lambda(M,\Lambda)\longrightarrow
 \End_\Lambda(M)\longrightarrow Q\longrightarrow0,
 \qquad m\otimes f\longmapsto (v\mapsto m f(v)).
\]
Indeed sums of these maps are exactly factorizations through finitely generated free modules, equivalently through finitely generated projectives. By (a) and right exactness the cokernel after any scalar extension is the corresponding quotient. In particular $Q\otimes_{\ZZ}k\cong k$ by Theorem~\ref{thm:integral-witness}(2), with no need to remove projective summands of $M_k$. The finitely generated abelian group $Q$ has rank one by the rational calculation and no $p$-torsion by reduction modulo each prime $p$. Its unit generates it, since the unit is nonzero in every reduction. This proves (b) with the canonical scalar map. Finally $s_Re=0$, so Lemma~\ref{lem:endo-self-orth} over $R$ gives (c).
\end{proof}

\subsection{The wedge construction for augmented algebras}\label{subsec:wedge-construction}

The character $s$ of Proposition~\ref{prop:character} has infinite grade, but its self-extension algebra $\Ext^*_\Pi(s, s)$ is uncontrolled. Before giving the general wedge construction that eliminates all positive self-extensions, we illustrate the underlying algebraic splitting in the case of a polynomial ring.

\begin{example}\label{ex:two-axes}
When $R = k$ is a field and $\mathcal{Y} = k[x]$ with $|x| = 2$, the fiber product $\mathcal{Y} \times_k \mathcal{Y}$ is the coordinate ring $k[x, y]/(xy)$ of two coordinate axes meeting at the origin. Every element of $k[x, y]/(xy)$ can be written as $f(x) - g(y)$, uniquely up to shifting $f$ and $g$ by a common constant. The same splitting holds for any augmented graded algebra $\mathcal{Y}$ inside $\mathcal{Y} \times_R \mathcal{Y}$. In Construction~\ref{con:wedge} we realize this fiber product as the self-extension algebra of a wedge of two copies of $A$, so that gluing along the wedge kills all positive-degree self-extensions.
\end{example}

To realize this splitting uniformly over any base ring $R$, we build an augmented matrix algebra $\Delta(A, \chi)$ from three ingredients. First, the wedge algebra $W_A$ from \cite[\S 2.4]{Ran06} glues two copies of $A$ along $R$ so that the self-extension algebra of its augmentation module becomes $\mathcal{Y} \times_R \mathcal{Y}$, computed by the triangular-extension Mayer--Vietoris mechanism of \cite{Ben04,Ben08}. Second, the two auxiliary triangular extensions $A[s]$ and $A[A^\vee]$ introduce rigid modules $\widehat{s}$ and $\widehat{A^\vee}$ together with the character map $j \colon s \to A^\vee$, giving $\RHom_A(s, A^\vee) \simeq R j$ concentrated in degree $0$ so that the wedge factor is isolated without introducing extra positive extensions. Third, whereas $W_A$ and triangular-algebra homological calculations are standard in \cite{Ran06,Ben04,Ben08}, the new step here is assembling the block-triangular algebra $\Theta$ and the middle extension $X_{12}$ along $\id_{s_W} \boxtimes j$, whose endomorphism triangle forces the difference map $\mathcal{Y} \oplus \mathcal{Y} \to \mathcal{Y} \times_R \mathcal{Y}$ and leaves only scalars in degree $0$.

\begin{construction}\label{con:wedge}
Let $R$ be a commutative ring, let $A$ be an $R$-algebra that is finitely generated projective as an $R$-module, and let $\chi \colon A \to R$ be an $R$-algebra augmentation with right module $s = R$. All unlabeled tensor products below are over $R$. Write $(-)^\vee := \Hom_R(-, R)$, and for an $R$-module $N$ write $N_\chi$ for $N$ viewed as a right $A$-module via $\chi$.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item Form the wedge algebra \cite[\S 2.4]{Ran06}
\[
W_A := \begin{pmatrix} A & 0 & A \\ 0 & A & A \\ 0 & 0 & R \end{pmatrix}.
\]
A right $W_A$-module is a datum $(N_1, N_2, N_0; N_1 \to N_0 \leftarrow N_2)$ consisting of right $A$-modules $N_1, N_2$, an $R$-module $N_0$, and $R$-linear maps $N_1 \to N_0$ and $N_2 \to N_0$. Let $s_W := (s, s, R; \id, \id)$, and define exact functors $\Phi_1, \Phi_2 \colon \Mod A \to \Mod W_A$ by
\[
\Phi_1(N) := (N, N_\chi, N; \id, \id), \qquad \Phi_2(N) := (N_\chi, N, N; \id, \id),
\]
so that $\Phi_1(s) = \Phi_2(s) = s_W$.
\item For a right $A$-module $T$ that is finitely generated projective over $R$, form the triangular algebra
\[
A[T] := \begin{pmatrix} A & T^\vee \\ 0 & R \end{pmatrix},
\]
its right module $\widehat{T} := (T, R; \ev \colon T \otimes_A T^\vee \to R)$, and the restriction functor $\rho \colon \Mod A[T] \to \Mod A$ to the upper-left corner. Apply this to $T_1 := s$ and $T_2 := A^\vee$, where $A^\vee$ is the $R$-dual of the left regular module $A$ viewed as a right $A$-module, and let $j \colon s \to A^\vee$ be the right $A$-module homomorphism sending $1 \mapsto \chi$.
\item Put $\Theta_i := A \otimes A[T_i]$ and $Z_i := s \boxtimes \widehat{T}_i$ for $i = 1, 2$, and put $\Theta_0 := W_A \otimes A$. Let $\Psi_i := \Phi_i \boxtimes \rho \colon \Mod \Theta_i \to \Mod \Theta_0$ be the exact functor given by tensoring with the $\Theta_i$--$\Theta_0$-bimodule $\Psi_i(\Theta_i) = \Phi_i(A) \boxtimes A$, so that $\Psi_1(Z_1) = s_W \boxtimes s$ and $\Psi_2(Z_2) = s_W \boxtimes A^\vee$. Indeed, for $e_1$ the upper-left idempotent, $\rho(A[T_i])=A[T_i]e_1=A$ with left action through projection to $A$. In particular $T_i^\vee$ acts by zero on this column.
\item Form the triangular algebra
\[
\Theta := \begin{pmatrix} \Theta_1 & 0 & \Psi_1(\Theta_1) \\ 0 & \Theta_2 & \Psi_2(\Theta_2) \\ 0 & 0 & \Theta_0 \end{pmatrix},
\]
and define right $\Theta$-modules $X_1 := (Z_1, 0, 0)$, $X_2 := (0, Z_2, \Psi_2(Z_2))$ (induced from $Z_2$ via the identity on $\Psi_2(Z_2)$), and $X_{12} := (Z_1, Z_2, \Psi_2(Z_2))$ with structure maps $\id_{s_W} \boxtimes j \colon \Psi_1(Z_1) \to \Psi_2(Z_2)$ and $\id_{\Psi_2(Z_2)}$, sitting in a short exact sequence $0 \to X_2 \to X_{12} \to X_1 \to 0$.
\item Finally, define the upper-triangular $R$-algebra
\[
\Delta(A, \chi) := \begin{pmatrix} R & X_{12} \\ 0 & \Theta \end{pmatrix},
\]
equipped with the augmentation $\Delta(A, \chi) \to R$ projecting onto the upper-left corner, and let $S := (R, 0)$ be the corresponding augmentation module.
\end{enumerate}
\end{construction}

Construction~\ref{con:wedge} requires no hypothesis whatsoever on $\Ext^*_A(s, s)$: infinite grade of $s$ alone turns $S$ into a self-orthogonal module of infinite grade.

\begin{theorem}\label{thm:wedge}
Let $R$ be a nonzero commutative ring, let $A$ be an $R$-algebra finitely generated projective over $R$, and let $\chi \colon A \to R$ be an augmentation with right module $s = R$. Assume that $\Ext^i_A(s, A) = 0$ for all $i \ge 0$. Then the augmented $R$-algebra $\Delta(A, \chi)$ and module $S$ of Construction~\ref{con:wedge} satisfy:
\begin{enumerate}[label={\upshape(\alph*)}]
\item $\RHom_{\Delta(A, \chi)}(S, S) \simeq R$.
\item $\RHom_{\Delta(A, \chi)}(S, \Delta(A, \chi)) = 0$.
\item $\pd_{\Delta(A, \chi)} S = \infty$.
\item $\Delta(A, \chi)$ is finitely generated projective over $R$ (and free of finite rank over $R$ whenever $A$ is), and for every commutative $R$-algebra $R'$ there is a canonical isomorphism $\Delta(A, \chi) \otimes_R R' \cong \Delta(R' \otimes_R A,\, R' \otimes_R \chi)$ of augmented $R'$-algebras.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $[U, V] := \bigoplus_{i \in \ZZ} H^i \RHom(U, V)$ for the graded derived $\Hom$ module over the indicated algebra, and put $\mathcal{Y} := [s, s]$ over $A$, with $\varepsilon \colon \mathcal{Y} \to R$ the projection to $\End_A(s) = R$. We compute the two restrictions to the arms of $W_A$ first.

Write $\ind_i$ for induction from a diagonal corner, left adjoint to taking that component. For $W_A$ these functors are exact and preserve projectives, since the corresponding rows are projective on the left over their diagonal rings. There is a resolution by induced modules
\[
0\to\ind_0(R)^2\to
\ind_1(s)\oplus\ind_2(s)\oplus\ind_0(R)\to s_W\to0.
\]
At the central vertex its maps are $(a,b)\mapsto(a,b,-a-b)$ and addition. At the arms the surjection is the identity. Put $D=\REnd_A(s)$ and $D_W=\REnd_{W_A}(s_W)$. Applying derived Hom into $s_W$ gives a distinguished triangle
\[
 D_W\longrightarrow D^2\oplus R\longrightarrow R^2\longrightarrow D_W[1].
\]
The second map subtracts the central map from each underlying scalar map. It is onto in degree zero and the target has no other cohomology. Restriction to the arms therefore identifies the graded ring
\[
 [s_W,s_W]=\mathcal Y\times_R\mathcal Y .
\]
On the unchanged arm $\Phi_i$ induces the identity. On the other it factors through forgetting to $R$ and inflating by $\chi$, so kills positive extensions because $s$ is projective over $R$. The two maps are consequently
$\alpha\mapsto(\alpha,\varepsilon\alpha)$ and $\beta\mapsto(\varepsilon\beta,\beta)$.

We detail the use of scalar duality and tensor products over a general base. For an algebra $B$ and module $U$ finitely generated projective over $R$, the relative bar terms $U\otimes B^{\otimes r}\otimes B$ are finitely generated projective over $B$ and the resolution is $R$-split. For the new idempotent $f$ of $A[T]$, we have
\[
 \widehat T\cong (A[T]f)^\vee,\qquad
 \Hom_{A[T]}(N,\widehat T)\cong\Hom_R(Nf,R).
\]
Indeed $(a\varphi)(v)=\varphi(va)$ on $T^\vee$, so dualizing the column gives the evaluation arrow under $T^{\vee\vee}=T$. Applying the formula to the resolution of $\widehat T$, and the same duality to $s$ over $A$, gives
\[
 \REnd_{A[T]}(\widehat T)\simeq R,\qquad
 \RHom_A(s,A^\vee)\simeq Rj.
\]
The first identification uses $\widehat T f=R$, and the second sends the identity scalar functional to $j$. Both computations split as complexes over $R$ by the bar contraction.

External products of these resolutions resolve the external products of the modules. The resulting Hom bicomplexes are tensor products term by term by finite projectivity. Thus the two split calculations give
\[
 [Z_i,Z_i]=\mathcal Y,\qquad
 [\Psi_1 Z_1,\Psi_2 Z_2]=(\mathcal Y\times_R\mathcal Y)\cdot(\id_{s_W}\boxtimes j).
\]
The first identification sends $\alpha$ to its external product with the identity. Precomposition and postcomposition at $\id_{s_W}\boxtimes j$ therefore give precisely the two arm maps above. Also
\[
 [Z_i,\Theta_i]=0,\qquad
 [\Psi_1Z_1,\Theta_0]=[\Psi_1Z_1,\Psi_i\Theta_i]=0 .
\]
Indeed in the K\"unneth splitting of these mapping complexes the tensor factor $\RHom_A(s,A)$ occurs first in the initial calculation and last in the other two. The remaining Hom terms are projective over $R$ since the targets are so. Taking cohomology first in the vanishing direction of the first-quadrant bicomplex proves the assertions without any flatness assumption on $\mathcal Y$.

For $\Theta$ the inductions are again exact and preserve projectives. In fact $\Phi_i(A)$ is $A^3$ on the left through left multiplication on each underlying copy, and restriction $\rho$ uses the projective left column at the old vertex. We have $X_2=\ind_2 Z_2$ and
\[
0\to\ind_0(\Psi_1Z_1)\to\ind_1Z_1\to X_1\to0.
\]
Adjunction gives $[X_i,X_i]=\mathcal Y$, $[X_2,X_1]=0$, and
$[X_1,X_2[1]]=[\Psi_1Z_1,\Psi_2Z_2]$. The connecting identification sends $\id_{s_W}\boxtimes j$ to the extension defining $X_{12}$, by pushout. The regular target has components $\Theta_i$ at the arms and $\Theta_0\oplus\Psi_1\Theta_1\oplus\Psi_2\Theta_2$ at the center. The vanishings just proved give $[X_i,\Theta]=0$, hence $[X_{12},\Theta]=0$.

For the endomorphisms of $X_{12}$ one can use the same induction resolution as for $s_W$, with arm values $Z_i$, central value $U=\Psi_2 Z_2$, and kernel induced from $\Psi_1 Z_1\oplus U$. Explicitly the kernel at the center consists of $(a,b,-ja-b)$, writing $j$ also for $\id_{s_W}\boxtimes j$. On mapping to $X_{12}$ the two comparisons, with a common choice of sign, are
\[
 (f_1,f_2,h)\longmapsto
 (hj-j\Psi_1(f_1),\,h-\Psi_2(f_2)).
\]
The component $h\mapsto h$ cancels the two copies of $\REnd_{\Theta_0}(U)$, leaving the first comparison with $h=\Psi_2(f_2)$. This gives the distinguished triangle
\[
 \REnd_\Theta(X_{12})\longrightarrow
 \bigoplus_{i=1}^2\REnd_{\Theta_i}(Z_i)
 \longrightarrow \RHom_{\Theta_0}(\Psi_1Z_1,U)
 \longrightarrow\REnd_\Theta(X_{12})[1].
\]
The middle arrow, oriented as postcomposition minus precomposition, induces
\[
 (\alpha,\beta)\longmapsto(\varepsilon\beta,\beta)-(\alpha,\varepsilon\alpha).
\]
In each positive degree the two coordinates are independent, and in degree zero this is scalar subtraction onto the diagonal. Its kernel consists exactly of diagonal scalars in degree zero. Thus the unit $R\to\REnd_\Theta(X_{12})$ is a quasi-isomorphism.

Put $\Delta=\Delta(A,\chi)$ and use the projective $P=(R,X_{12})$ in
\[
 0\to(0,X_{12})\to P\to S\to0 .
\]
Maps out of the first term are computed on the $\Theta$ component by exact induction. Mapping into $S$ gives (a). Mapping into $(0,\Theta)$ gives zero for the derived maps from $S$ by the regular vanishing above. Mapping into $P$ gives the distinguished triangle
\[
 \RHom_\Delta(S,P)\longrightarrow R\longrightarrow
 \REnd_\Theta(X_{12})\longrightarrow\RHom_\Delta(S,P)[1],
\]
where the unit is an equivalence. Together these prove (b).

All matrix entries are finite sums of tensor products of finitely generated projective $R$-modules and their duals, with multiplication defined by the given actions, augmentation and evaluation. These commute with scalar extension and the entries are free when $A$ is free of finite rank. This proves (d). In particular the bar resolution of $S$ has finitely generated projective terms. Finite projective dimension would make a sufficiently high syzygy projective, hence $S$ perfect. By biduality on perfect objects (b) would then imply $S=0$, contradicting $R\ne0$. This proves (c).
\end{proof}

\subsection{Proof of Theorem~\ref{mthm:main}}\label{subsec:proof-main}

Applying Construction~\ref{con:wedge} and Theorem~\ref{thm:wedge} once over $\ZZ$ to the pair $(\Pi, \chi)$ of Proposition~\ref{prop:character}, we obtain our main theorem.

\begin{theorem}\label{thm:main}
There exists a unital associative $\ZZ$-algebra $\Delta$, free of finite rank over $\ZZ$, equipped with an algebra augmentation $\Delta \to \ZZ$ and corresponding rank-one right $\Delta$-module $S = \ZZ$, such that for every nonzero commutative ring $R$ the base-changed module $S_R$ satisfies:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item $\Ext^i_{\Delta_R}(S_R, S_R) = 0$ for all $i > 0$.
\item $\Ext^i_{\Delta_R}(S_R, \Delta_R) = 0$ for all $i \ge 0$.
\item $\pd_{\Delta_R} S_R = \infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
Take $\Delta=\Delta(\Pi,\chi)$ and its augmentation module from Construction~\ref{con:wedge}. Proposition~\ref{prop:character}(a) and Theorem~\ref{thm:wedge}(d) give freeness of finite rank and identify the specialization with $\Delta(\Pi_R,\chi_R)$. By Proposition~\ref{prop:character}(c) the hypothesis of Theorem~\ref{thm:wedge} holds over every such $R$. Its parts (a) through (c) give (1) through (3).
\end{proof}

Over fields, the upper-triangular structure of $\Delta$ makes $S_k$ both simple and injective, refuting the Auslander--Reiten, strong Nakayama, and generalized Nakayama conjectures simultaneously.

\begin{corollary}\label{cor:main-fields}
Let $(\Delta, S)$ be as in Theorem~\ref{thm:main}. For every field $k$, in particular for every finite field, $\Delta_k$ is a finite-dimensional $k$-algebra and $S_k$ is a one-dimensional simple injective nonprojective right $\Delta_k$-module satisfying $\Ext^i_{\Delta_k}(S_k, S_k \oplus \Delta_k) = 0$ for all $i > 0$ and $\Hom_{\Delta_k}(S_k, \Delta_k) = 0$. Hence the Auslander--Reiten conjecture, the strong Nakayama conjecture, and the generalized Nakayama conjecture fail for $\Delta_k$.
\end{corollary}

\begin{proof}
Let $e_0$ be the source idempotent in Construction~\ref{con:wedge}(5). The column $\Delta_k e_0$ is the left augmentation line. Thus $S_k=D_k(\Delta_k e_0)$ is simple injective. Theorem~\ref{thm:main} gives nonprojectivity and both vanishings, contradicting the Auslander--Reiten and strong Nakayama assertions. In a minimal injective resolution of the regular module all differentials vanish on socles by essentiality. Thus the vanishing in every degree into the regular module means the injective envelope of $S_k$ never occurs, contradicting generalized Nakayama as well.
\end{proof}

The same integral pair $(\Delta, S)$ refutes the Auslander--Reiten and strong Nakayama conjectures over arbitrary commutative base rings.

\begin{corollary}\label{cor:main-bases}
Let $(\Delta, S)$ be as in Theorem~\ref{thm:main}. For every nonzero commutative ring $R$, the algebra $\Delta_R$ is free of finite rank over $R$ and $S_R$ violates the arbitrary-ring Auslander--Reiten conjecture \cite{DMT} for every $R$, the complete local Auslander--Reiten conjecture \cite{ADS93} when $R$ is complete Noetherian local, and both the Auslander--Reiten conjecture and the strong Nakayama conjecture for Noetherian algebras \cite[\S 3]{Buc03} when $R$ is Noetherian.
\end{corollary}

\begin{proof}
Base change makes $\Delta_R$ free of finite rank over $R$. The relative bar resolution of $S_R$ has terms
\[
 S_R\otimes_R\Delta_R^{\otimes_R j}\otimes_R\Delta_R\qquad(j\ge0),
\]
finitely generated free over $\Delta_R$ since $S_R\cong R$ over $R$. Theorem~\ref{thm:main} gives
\[
 S_R\ne0,\qquad \RHom_{\Delta_R}(S_R,\Delta_R)=0,\qquad
 \Ext_{\Delta_R}^{>0}(S_R,S_R)=0,\qquad \pd_{\Delta_R}S_R=\infty .
\]
The first two assertions contradict strong Nakayama and all four contradict Auslander--Reiten. Here we pass to $\Delta_R^{\op}$ for the left-module conventions of \cite{DMT,ADS93}, and use $\Delta_R \oplus S_R$ as the generator in \cite[\S 3]{Buc03}. Module finiteness over $R$ gives the additional finiteness hypothesis in the Noetherian and complete local cases.
\end{proof}

\section{Consequences}\label{sec:consequences}

From the single augmented $\ZZ$-algebra $(\Delta, S)$ of Theorem~\ref{thm:main}, we derive counterexamples to four further homological conjectures: infinite little finitistic dimension over every nonzero commutative ring, a nonprojective self-orthogonal simple module over a symmetric algebra (Tachikawa's second conjecture), and an algebra of infinite dominant dimension that is not self-injective (Nakayama's conjecture and Tachikawa's first conjecture) over every field. Throughout this section, $(\Delta, S)$ denotes the pair constructed in Theorem~\ref{thm:main}.

\subsection{Infinite little finitistic dimension}\label{subsec:finitistic}

When we dualize a projective resolution of a module of infinite grade, we obtain modules of arbitrarily large finite projective dimension, a classical mechanism of Jans \cite[Theorem~3.1, Corollary~3.2]{Jan61} and Colby--Fuller \cite[Proposition~1]{CF90} (see also \cite[Corollaries~1.2--1.3]{OAI-TC2}). Because $S$ has a $\ZZ$-split resolution over $\Delta$, the resulting modules descend uniformly to every nonzero commutative base ring.

\begin{corollary}\label{cor:finitistic}
For every integer $n \ge 1$, there exists a left $\Delta$-module $N_n$, finitely generated free over $\ZZ$, such that for every nonzero commutative ring $R$ the base-changed left $\Delta_R$-module $(N_n)_R$ satisfies
\[
\pd_{\Delta_R^{\op}} (N_n)_R = n, \qquad
\Ext^i_{\Delta_R^{\op}}\big((N_n)_R, \Delta_R\big) = 0 \quad (0 < i < n), \qquad
\Ext^n_{\Delta_R^{\op}}\big((N_n)_R, \Delta_R\big) \cong S_R.
\]
In particular, the little finitistic dimension of $\Delta_R^{\op}$ is infinite, equivalently $\Delta_R$ has infinite left little finitistic dimension, for every nonzero commutative ring $R$.
\end{corollary}

\begin{proof}
Let $P_\bullet\to S$ be the normalized bar resolution over $\ZZ$ with terms $S\otimes_{\ZZ}(\ker(\Delta\to\ZZ))^{\otimes_{\ZZ}i}\otimes_{\ZZ}\Delta$. It is split over $\ZZ$ and its terms are finitely generated free right $\Delta$-modules. Write $P_i^*=\Hom_\Delta(P_i,\Delta)$. By Theorem~\ref{thm:main}(2) the complex
\[
0\longrightarrow P_0^*\longrightarrow P_1^*\longrightarrow P_2^*\longrightarrow\cdots
\]
is exact, including at the first term. Each image is a subgroup of a finitely generated free abelian group and hence free, so this complex splits over $\ZZ$. Put $N_n=\coker(P_{n-1}^*\to P_n^*)$. It identifies with the next image and is finitely generated free over $\ZZ$. The truncated sequence
\[
 0\to P_0^*\to\cdots\to P_n^*\to N_n\to0
\]
remains a projective resolution of the left module after any base change. Dualizing over $\Delta_R^{\op}$ recovers $P_{n,R}\to\cdots\to P_{0,R}$ in cohomological degrees zero through $n$ by finite projective biduality. Its interior cohomology vanishes and its last cokernel is $S_R\ne0$. This proves both the exact projective dimension and the extension formulas. These resolutions by finitely generated projectives give unbounded finite projective dimensions on the stated side.
\end{proof}

\subsection{The symmetric trivial extension}\label{subsec:symmetric}

We next take the symmetric trivial extension of $\Delta$ once over $\ZZ$ to obtain a symmetric algebra with a nonprojective self-orthogonal rank-one module.

\begin{definition}\label{def:trivial-ext}
Write $\Delta^\vee := \Hom_{\ZZ}(\Delta, \ZZ)$, viewed as a $\Delta$--$\Delta$-bimodule, and define the square-zero trivial extension
\[
\Sigma := \Delta \ltimes \Delta^\vee.
\]
Equip $\Sigma$ with the symmetric nondegenerate $\ZZ$-bilinear form $\langle (a, \varphi), (b, \psi) \rangle := \varphi(b) + \psi(a)$, so that $\Sigma \cong \Sigma^\vee$ as $\Sigma$--$\Sigma$-bimodules. For every commutative ring $R$, the algebra $\Sigma_R \cong \Delta_R \ltimes \Hom_R(\Delta_R, R)$ is a symmetric $R$-algebra, free of finite rank over $R$. We regard $S$ as a right $\Sigma$-module by inflation along the canonical projection $\Sigma \to \Delta$.
\end{definition}

Because $S$ has infinite grade over $\Delta$, derived induction from $\Delta$ to $\Sigma$ fixes $S$, and adjunction immediately transfers self-orthogonality and infinite projective dimension to $\Sigma$.

\begin{proposition}\label{prop:symmetric-prop}
For every nonzero commutative ring $R$, the inflated right $\Sigma_R$-module $S_R$ satisfies:
\begin{enumerate}[label={\upshape(\alph*)}]
\item $S_R \lotimes_{\Delta_R} \Sigma_R \simeq S_R$.
\item $\RHom_{\Sigma_R}(S_R, S_R) \simeq R$ and $\RHom_{\Sigma_R}(S_R, \Sigma_R) \simeq \Hom_R(S_R, R)$ concentrated in degree $0$.
\item $\pd_{\Sigma_R} S_R = \infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
For a finitely generated projective right $\Delta_R$-module $P$, evaluation gives
\[
 P\otimes_{\Delta_R}\Delta_R^\vee
 \xrightarrow{\sim}\Hom_R(\Hom_{\Delta_R}(P,\Delta_R),R),
 \qquad p\otimes\varphi\longmapsto(f\mapsto\varphi(f(p))).
\]
This is an isomorphism on the regular module and hence on all such $P$. Applied to the resolution of Corollary~\ref{cor:finitistic} it identifies the tensor complex with the scalar dual of the split exact complex $(P_\bullet^*)_R$. Thus $S_R\lotimes_{\Delta_R}\Delta_R^\vee\simeq0$. The action map $S_R\lotimes_{\Delta_R}\Sigma_R\to S_R$ is therefore a quasi-isomorphism on underlying complexes and is $\Sigma_R$-linear, proving (a).

Adjunction gives the self-extension assertion from Theorem~\ref{thm:main}(1) and $\End_{\Delta_R}(S_R)=R$. For the regular target, symmetry identifies maps into $\Sigma_R$ with scalar duals by coinduction. The same holds on derived maps since $\Sigma_R$ is projective over $R$, and $S_R$ is free over $R$. This proves (b). Finally, applying $-\lotimes_{\Sigma_R}\Delta_R$ to (a) recovers $S_R$ over $\Delta_R$ by associativity. A bounded projective resolution over $\Sigma_R$ would thus give a bounded projective complex resolving $S_R$ over $\Delta_R$, contrary to Theorem~\ref{thm:main}(3).
\end{proof}

\subsection{Dominant dimension over fields}\label{subsec:domdim}

We now form the endomorphism algebra of the module $\Sigma \oplus S$ once over $\ZZ$, obtaining an integral algebra whose fiber over every field $k$ violates Nakayama's conjecture and Tachikawa's first conjecture. Over every field $k$, the algebra $\Sigma_k$ is symmetric, so $\Sigma_k \oplus S_k$ is a generator-cogenerator, and we apply M\"uller's characterization of dominant dimension \cite{Mul68} (see also \cite[Chapter~8]{Tac73} and \cite[Proposition~2.3, Lemma~2.4]{EM26}).

\begin{definition}\label{def:gamma}
Define the $\ZZ$-algebra
\[
\Gamma := \End_\Sigma(\Sigma \oplus S).
\]
By Proposition~\ref{prop:symmetric-prop}{\upshape(b)} and Lemma~\ref{lem:descent}, its four matrix blocks $\Sigma$, $S$, $\Hom_\Sigma(S, \Sigma) \cong \Hom_{\ZZ}(S, \ZZ)$, and $\End_\Sigma(S) \cong \ZZ$ are all finitely generated free over $\ZZ$, so $\Gamma$ is free of finite rank over $\ZZ$ and satisfies $\Gamma_R \cong \End_{\Sigma_R}(\Sigma_R \oplus S_R)$ canonically for every commutative ring $R$.
\end{definition}

We collect the homological properties of $\Gamma$ over a field $k$.

\begin{proposition}\label{prop:gamma-fields}
Let $k$ be a field, put $V := \Sigma_k \oplus S_k$, write $e \in \Gamma_k = \End_{\Sigma_k}(V)$ for the idempotent projecting onto $\Sigma_k$ along $S_k$, and write $D := D_k$. The following statements hold.
\begin{enumerate}[label={\upshape(\arabic*)}]
\item We have $e \Gamma_k e \cong \Sigma_k$, $\Gamma_k e \cong V$ as a right $\Sigma_k$-module, and $e \Gamma_k \cong D(\Gamma_k e)$ as a $\Sigma_k$--$\Gamma_k$-bimodule. Moreover, $e \Gamma_k$ is a faithful projective-injective right $\Gamma_k$-module, and $D\Gamma_k \cong \Gamma_k e \otimes_{\Sigma_k} e \Gamma_k$.
\item The regular module $(\Gamma_k)_{\Gamma_k}$ admits an injective coresolution whose terms all belong to $\add(e \Gamma_k)$, so $\Gamma_k$ has infinite dominant dimension.
\item We have $\Tor_i^{\Sigma_k}(\Gamma_k e, e \Gamma_k) = 0$ for all $i > 0$, and $\RHom_{\Gamma_k}(D\Gamma_k, \Gamma_k) \simeq \Gamma_k$.
\item The algebra $\Gamma_k$ is not self-injective.
\item The one-dimensional simple right $\Gamma_k$-module $\Gamma_k / \Gamma_k e \Gamma_k \cong k$ has infinite grade.
\end{enumerate}
\end{proposition}

\begin{proof}
Abbreviate $A=\Sigma_k$ and $B=\Gamma_k$. Composition and evaluation at $1$ identify $eBe=A$ and $Be=V$. Symmetry gives
\[
 eB=\Hom_A(V,A)\cong\Hom_A(V,DA)\cong DV
\]
with left $A$-action dual to the right action on $V$ and right $B$-action by precomposition. Thus $eB$ is projective and injective. Symmetry also makes $A\cong DA$ a cogenerator for $V$. If $0\ne b\in B$, choose $v\in V$ with $bv\ne0$ and $\varphi:V\to A$ with $\varphi(bv)\ne0$. Then $\varphi b\ne0$, proving faithfulness of $eB$. The natural pairing $(v\otimes\lambda,b)\mapsto\lambda(bv)$ with $\lambda\in DV$ identifies
\[
 D(V\otimes_A DV)=\Hom_A(V,D^2V)=B.
\]
Dualizing gives the bimodule isomorphism of (1).

By Proposition~\ref{prop:symmetric-prop}(b), $\Ext_A^{>0}(V,V)=0$. Resolve $V$ by finitely generated injectives. They lie in $\add A$ by symmetry. Applying $\Hom_A(V,-)$ gives an exact coresolution of $B$ with terms in $\add(eB)$. Successively taking injective envelopes splits off the minimal coresolution degreewise, proving (2).

Dualizing a projective resolution calculation gives $\Tor_i^A(V,DV)=D\Ext_A^i(V,V)=0$ for $i>0$. Hence (1) and adjunction yield
\[
\begin{aligned}
 \RHom_B(DB,B)
 &\simeq\RHom_A(Be,\RHom_B(eB,B))\\
 &\simeq\RHom_A(V,V)\simeq B,
\end{aligned}
\]
where evaluation at $e$ gives $\Hom_B(eB,B)=Be$. This proves (3).

If $B$ were self-injective the first embedding of (2) would split. Multiplication by $e$ would then give $V\in\add A$, contradicting Proposition~\ref{prop:symmetric-prop}(c). Finally $B/BeB$ is the endomorphism ring of $S_k$ modulo maps through projectives, as in Proposition~\ref{prop:character}. It is $k$ since the scalar identity cannot factor through a projective. For this simple module $T$ we have $\Hom_B(T,eB)=D(Te)=0$, so applying $\Hom_B(T,-)$ to (2) gives (5) in every degree.
\end{proof}

Combining Propositions~\ref{prop:symmetric-prop} and~\ref{prop:gamma-fields}, we obtain the uniform refutation of Tachikawa's conjectures and Nakayama's conjecture.

\begin{theorem}\label{thm:symmetric-domdim}
The $\ZZ$-algebras $\Sigma$ and $\Gamma$ of Definitions~\ref{def:trivial-ext} and~\ref{def:gamma} are both free of finite rank over $\ZZ$ and satisfy:
\begin{enumerate}[label={\upshape(\arabic*)}]
\item for every nonzero commutative ring $R$, the algebra $\Sigma_R$ is a symmetric $R$-algebra and the inflated module $S_R$ satisfies $\Ext^i_{\Sigma_R}(S_R, S_R \oplus \Sigma_R) = 0$ for all $i > 0$ and $\pd_{\Sigma_R} S_R = \infty$, so for every field $k$ the module $S_k$ is a nonprojective self-orthogonal simple module over the finite-dimensional symmetric $k$-algebra $\Sigma_k$ (refuting Tachikawa's second conjecture).
\item for every field $k$, the finite-dimensional $k$-algebra $\Gamma_k$ has infinite dominant dimension, is not self-injective (refuting Nakayama's conjecture), and satisfies $\Ext^i_{\Gamma_k}(D_k \Gamma_k, \Gamma_k) = 0$ for all $i > 0$ (refuting Tachikawa's first conjecture).
\end{enumerate}
\end{theorem}

\begin{proof}
The evaluation form of Definition~\ref{def:trivial-ext} gives symmetry after base change. Proposition~\ref{prop:symmetric-prop} gives (1), since $S_k$ has dimension one. Definition~\ref{def:gamma} identifies the field fibers of the integral endomorphism algebra, so Proposition~\ref{prop:gamma-fields}(2) through (4) give (2).
\end{proof}

Thus the same augmentation module $S$ that gives the modules $N_n$ of Corollary~\ref{cor:finitistic} also gives the self-orthogonal simple module over each symmetric algebra $\Sigma_k$.

\end{document}